\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={Ntalampekos's (2026) topological Schottky problem has a negative answer},pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cbar}{\widehat{\mathbb{C}}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hplane}{\mathbb{H}}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\inter}{int}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\Fill}{Fill}
\DeclareMathOperator{\lca}{lca}
\DeclareMathOperator{\setop}{set}

\title[Ntalampekos's (2026) topological Schottky problem has a negative answer]{Ntalampekos's (2026) topological Schottky problem has a negative answer}
\author{Dave Goel}
\date{First version: December 8, 2026. This version: December 8, 2026.}

\begin{document}

\begin{abstract}
We answer Ntalampekos's (2026) topological Schottky problem in the negative. Three elementary necessary conditions---pairwise closures meet in at most one point, no three closures share a point, and diameters shrink to zero---do not suffice for a sphere homeomorphism to map the complement of disjoint Jordan regions onto a Schottky set (the complement of pairwise disjoint open round disks on the sphere). Counterexamples already occur for infinite null families whose contact components are finite paths of degree at most two (governed by an exact harmonic-series threshold), as well as for infinite binary trees and topological gaskets. We establish universal discrete-modulus obstructions on countably accumulating graphs, characterize finitely-ended planar triangulations and Apollonian gaskets via vertex extremal length, prove a sharp topological divide between countable and Cantor accumulation sets, and extend Whyburn's (1958) theorem to vanishing-diameter finite touching clusters and infinite contact stars. A complete topological characterization of Schottky sets remains open.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

A compact subset $T$ of the Riemann sphere $\Cbar = \C \cup \{\infty\}$ is called a \emph{Schottky set} if its complement $\Cbar \setminus T = \bigcup_{j \in J} D_j$ is a union of pairwise disjoint open geometric (round) disks $D_j \subset \Cbar$ with distinct boundaries. Prominent examples include closures of circle domains, round Sierpi\'nski carpets, and Apollonian gaskets. Understanding when a compact set $S = \Cbar \setminus \bigcup_{i \in I} U_i$, where $\mathcal{U} = \{U_i\}_{i \in I}$ is a collection of pairwise disjoint open Jordan regions with distinct boundaries, can be mapped onto a Schottky set by a homeomorphism of $\Cbar$ is a central theme linking planar uniformization, circle packing, fractal geometry, and geometric group theory \cite{Whyburn1958,HeSchramm1993,BonkKleinerMerenkov2009,Bonk2011,HPW2026,Ntalampekos2026a,Ntalampekos2026b}.

In \cite{Ntalampekos2026a}, Ntalampekos established a complete \emph{quasiconformal} characterization of Schottky sets, proving that $S$ is quasiconformally equivalent to a Schottky set if and only if the complementary regions $\{U_i\}_{i \in I}$ are uniformly pairwise quasiconformally circularizable, thereby removing the uniform relative separation assumption of Bonk's carpet uniformization theorem \cite{Bonk2011} and encompassing gaskets with touching complementary regions \cite{LuoNtalampekos2024,LuoNtalampekos2026}. In the same work \cite[\S1.2, Problem~1.2]{Ntalampekos2026a} and in his companion survey \cite[\S3.5, Problem~3.15]{Ntalampekos2026b}, Ntalampekos isolated three elementary topological consequences of being topologically equivalent to a Schottky set:
\begin{enumerate}[label=\normalfont(\arabic*)]
\item $|\overline{U_i} \cap \overline{U_j}| \le 1$ for all distinct $i, j \in I$;
\item $\overline{U_i} \cap \overline{U_j} \cap \overline{U_k} = \emptyset$ for all pairwise distinct $i, j, k \in I$;
\item \emph{(Null family)} For every $\varepsilon > 0$, at most finitely many $i \in I$ satisfy $\diam_\chi(U_i) > \varepsilon$.
\end{enumerate}
Here $\chi$ denotes the chordal metric on $\Cbar$ (bi-Lipschitz equivalent to the spherical geodesic metric, so condition~(3) is independent of the choice). Ntalampekos posed the following sharp test question \cite[\S3.5, Problem~3.15]{Ntalampekos2026b} (see also \cite[\S1.2, preceding Problem~1.2]{Ntalampekos2026a}):
\begin{quote}
\emph{If the disjoint Jordan regions $\{U_i\}_{i \in I}$ with distinct boundaries satisfy \textnormal{(1)--(3)}, does there necessarily exist a homeomorphism of $\Cbar$ mapping $S = \Cbar \setminus \bigcup_{i \in I} U_i$ onto a Schottky set?}
\end{quote}
More broadly, \cite[Problem~1.2]{Ntalampekos2026a} asks for a purely topological characterization of Schottky sets. Previously, an affirmative answer under purely topological conditions (without parabolicity hypotheses) was known only when $\overline{U_i} \cap \overline{U_j} = \emptyset$ for all $i \neq j$, by Whyburn's (1958) topological characterization of the Sierpi\'nski curve \cite{Whyburn1958} in the empty-interior case (and for general non-dense disjoint-closure families by filling $\inter(S)$ with auxiliary disjoint disks), and when $I$ is finite by Koebe's circle packing theorem \cite{Koebe1936}.

In this paper we answer Ntalampekos's Problem~3.15 in the negative across finite-cluster, tree, and topological-gasket regimes, while the full topological characterization requested in Problem~1.2 remains open. While the single-accumulation-point infinite-graph obstructions (the negative halves of Theorems~\ref{thm:binary_tree} and~\ref{thm:gasket}) follow from He and Schramm's parabolicity criterion for fat circle packings \cite[Theorem~3.1(1)]{HeSchramm1995a} once combined with the component bijection of Lemma~\ref{lem:comp_bij} and collapsing $\partial\D$ to a point, our elementary parallel-chain obstruction (Theorem~\ref{thm:chains}) operates purely on finite degree-$2$ paths completely outside infinite-packing theory. More broadly, we map the exact geometric and combinatorial boundary separating realizable from non-realizable families satisfying (1)--(3): finite-cluster diameter thresholds, universal vertex-modulus obstructions, exact vertex-extremal-length (VEL) parabolicity characterizations for trees and finitely-ended triangulations, a sharp countable-versus-Cantor accumulation dichotomy, and positive uniformization theorems extending Whyburn's theorem. Figure~\ref{fig:before_after} illustrates the geometric landscape before and after this work; Table~\ref{tab:before_after} at the end of Section~\ref{subsec:statements} summarizes the individual regimes.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  x=1cm, y=1cm,
  >=Latex,
  prior/.style={fill=green!10!white, draw=green!45!black, line width=0.7pt, rounded corners=2pt},
  openzone/.style={fill=black!4!white, draw=black!50!white, dashed, line width=0.65pt, rounded corners=2pt},
  yescard/.style={fill=green!12!white, postaction={pattern=north east lines, pattern color=green!38!black!38}, draw=green!48!black, line width=0.9pt, rounded corners=2pt},
  sharpcard/.style={fill=teal!10!white, postaction={pattern=north east lines, pattern color=teal!42!black!34}, draw=teal!52!black, line width=0.9pt, rounded corners=2pt},
  nocard/.style={fill=red!14!white, postaction={pattern=north west lines, pattern color=red!60!black!26}, draw=red!72!black, line width=1.0pt, rounded corners=2pt},
  yesbar/.style={fill=green!46!black, text=white, font=\bfseries\scriptsize, inner sep=1.8pt, rounded corners=1pt},
  sharpbar/.style={fill=teal!55!black, text=white, font=\bfseries\scriptsize, inner sep=1.8pt, rounded corners=1pt},
  nobar/.style={fill=red!74!black, text=white, font=\bfseries\scriptsize, inner sep=1.8pt, rounded corners=1pt},
  tagbox/.style={fill=white, fill opacity=0.93, text opacity=1, inner sep=1.8pt, rounded corners=1pt, align=center}
]

\node[anchor=west] at (0.0, 9.04) {\textbf{\small BEFORE}\;\;{\footnotesize\color{black!75}(Prior to this paper: Problem~3.15 open for infinite touching Jordan families)}};

\filldraw[prior] (0.0, 5.92) rectangle (3.45, 8.74);
\node[font=\scriptsize\bfseries, text=green!38!black] at (1.725, 8.44) {Prior YES};
\begin{scope}[shift={(0.92, 7.46)}]
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (-0.34, 0.16) circle (0.18);
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0.06, -0.14) circle (0.15);
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0.37, 0.16) circle (0.13);
\end{scope}
\begin{scope}[shift={(2.56, 7.46)}]
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0,0) circle (0.16);
  \foreach \ang in {0,90,180,270} {
    \filldraw[fill=white, draw=green!48!black, line width=0.5pt] (\ang:0.285) circle (0.125);
  }
\end{scope}
\node[font=\scriptsize, align=center, text=green!32!black] at (1.725, 6.38) {Disjoint or finite holes\\Whyburn '58; Koebe '36};

\filldraw[openzone] (3.72, 5.92) rectangle (17.20, 8.74);
\node[font=\scriptsize\bfseries, text=black!76] at (10.46, 8.46) {?\;\;OPEN (Problem~3.15): Do these touching rules guarantee rounding into disks?};

\draw[black!18, dashed, line width=0.45pt] (8.25, 6.02) -- (8.25, 8.20);
\draw[black!18, dashed, line width=0.45pt] (12.88, 6.02) -- (12.88, 8.20);

\begin{scope}[shift={(5.14, 7.54)}]
  \draw[black!55, line width=0.75pt] (-0.86, -0.38) -- (0.86, -0.38);
  \foreach \k/\yc/\rx/\ry/\n in {1/0.26/0.43/0.09/2, 2/0.02/0.2867/0.064/3, 3/-0.16/0.215/0.048/4, 4/-0.29/0.172/0.036/5} {
    \pgfmathsetmacro{\xstart}{-0.86 + \rx}
    \pgfmathsetmacro{\nmax}{\n - 1}
    \foreach \j in {0,...,\nmax} {
      \filldraw[fill=white, draw=black!55, line width=0.42pt] (\xstart + 2*\j*\rx, \yc) ellipse (\rx cm and \ry cm);
    }
  }
\end{scope}
\begin{scope}[shift={(7.12, 7.54)}]
  \filldraw[fill=white, draw=black!55, line width=0.46pt] (0,0) circle (0.175);
  \foreach \ang/\rr in {20/0.088, 72/0.078, 132/0.070, 195/0.062, 250/0.054, 296/0.044, 330/0.034} {
    \filldraw[fill=white, draw=black!55, line width=0.38pt] (\ang:{0.175+\rr}) circle (\rr);
  }
\end{scope}
\node[font=\scriptsize, align=center, text=black!75] at (5.985, 6.46) {Finite clusters, parallel chains\\\& infinite contact stars};

\begin{scope}[shift={(10.565, 7.62)}]
  \draw[black!55, line width=0.52pt] (0, -0.32) -- (0, -0.10);
  \draw[black!55, line width=0.52pt] (0, -0.10) -- (-0.23, 0.08) (0, -0.10) -- (0.23, 0.08);
  \draw[black!55, line width=0.46pt] (-0.23, 0.08) -- (-0.36, 0.25) (-0.23, 0.08) -- (-0.10, 0.25);
  \draw[black!55, line width=0.46pt] (0.23, 0.08) -- (0.10, 0.25) (0.23, 0.08) -- (0.36, 0.25);
  \foreach \px/\py/\pr in {0/-0.32/0.062, 0/-0.10/0.056, -0.23/0.08/0.048, 0.23/0.08/0.048, -0.36/0.25/0.038, -0.10/0.25/0.038, 0.10/0.25/0.038, 0.36/0.25/0.038} {
    \filldraw[fill=white, draw=black!55, line width=0.42pt] (\px, \py) circle (\pr);
  }
  \draw[black!35, densely dotted, line width=0.5pt] (0, 0.00) circle (0.52);
\end{scope}
\node[font=\scriptsize, align=center, text=black!75] at (10.565, 6.74) {Countably accumulating graphs};
\node[prior, font=\tiny, text=green!34!black, inner xsep=4.5pt, inner ysep=2.2pt, scale=0.80] at (10.565, 6.23) {Prior: He--Schramm '93/'95; GGNS '17};

\begin{scope}[shift={(15.04, 7.62)}]
  \foreach \ang in {30,150,270} {
    \filldraw[fill=white, draw=black!55, line width=0.46pt] (\ang:0.23) circle (0.16);
  }
  \foreach \ang in {90,210,330} {
    \draw[black!48, densely dashed, line width=0.48pt] (\ang:0.30) circle (0.115);
  }
  \draw[black!45, densely dotted, line width=0.52pt] (0,0) circle (0.52);
\end{scope}
\node[font=\scriptsize, align=center, text=black!75] at (15.04, 6.74) {Uncountable limit sets};
\node[fill=teal!10!white, draw=teal!50!black, line width=0.65pt, rounded corners=2pt, font=\tiny, text=teal!44!black, inner xsep=4.5pt, inner ysep=2.2pt, scale=0.80] at (15.04, 6.23) {Prior examples: Schottky groups};

\draw[-{Latex[length=3.1mm, width=2.4mm]}, line width=1.6pt, black!80] (10.46, 5.79) -- (10.46, 5.14);
\node[font=\bfseries\scriptsize, anchor=east, text=black!85] at (10.16, 5.47) {This paper:};
\node[font=\bfseries\scriptsize, anchor=west, text=red!74!black] at (10.74, 5.47) {Problem~3.15 DISPROVED};

\node[anchor=west] at (0.0, 4.94) {\textbf{\small AFTER}\;\;{\footnotesize\color{black!75}(Geometric landscape: Problem~3.15 disproved, sharp regimes, and open frontiers)}};

\filldraw[prior] (0.0, 0.45) rectangle (3.45, 4.66);
\node[font=\scriptsize\bfseries, text=green!38!black] at (1.725, 4.32) {Prior YES};
\begin{scope}[shift={(0.92, 2.98)}]
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (-0.34, 0.16) circle (0.18);
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0.06, -0.14) circle (0.15);
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0.37, 0.16) circle (0.13);
\end{scope}
\begin{scope}[shift={(2.56, 2.98)}]
  \filldraw[fill=white, draw=green!48!black, line width=0.55pt] (0,0) circle (0.16);
  \foreach \ang in {0,90,180,270} {
    \filldraw[fill=white, draw=green!48!black, line width=0.5pt] (\ang:0.285) circle (0.125);
  }
\end{scope}
\node[font=\scriptsize, align=center, text=green!32!black] at (1.725, 1.50) {Disjoint or finite holes\\Whyburn '58; Koebe '36\\{\tiny(recovered as base cases)}};

\filldraw[nocard] (3.72, 2.82) rectangle (8.25, 4.66);
\node[nobar] at (5.985, 4.41) {DISPROVED (NO)};
\begin{scope}[shift={(5.985, 3.72)}]
  \draw[red!75!black, line width=1.1pt] (-1.00, -0.32) -- (1.00, -0.32);
  \foreach \k/\yc/\rx/\ry/\n in {1/0.23/0.50/0.084/2, 2/0.02/0.3333/0.062/3, 3/-0.13/0.25/0.046/4, 4/-0.25/0.20/0.034/5} {
    \pgfmathsetmacro{\xstart}{-1.00 + \rx}
    \pgfmathsetmacro{\nmax}{\n - 1}
    \foreach \j in {0,...,\nmax} {
      \filldraw[fill=red!24!white, draw=red!72!black, line width=0.42pt] (\xstart + 2*\j*\rx, \yc) ellipse (\rx cm and \ry cm);
    }
  }
\end{scope}
\node[tagbox, font=\fontsize{6.3}{7.3}\selectfont, inner sep=1.6pt, text=red!65!black] at (5.985, 3.07) {Slow-growing chains (divergent)};

\filldraw[yescard] (3.72, 0.45) rectangle (8.25, 2.70);
\node[yesbar] at (5.985, 2.46) {NEW YES (Roundable)};
\begin{scope}[shift={(4.90, 1.66)}]
  \draw[green!45!black, line width=0.9pt] (-0.68, -0.29) -- (0.68, -0.29);
  \foreach \j in {0,1,2,3} {
    \filldraw[fill=white, draw=green!48!black, line width=0.42pt] (-0.465 + 0.31*\j, 0.24) circle (0.155);
  }
  \foreach \j in {0,...,7} {
    \filldraw[fill=white, draw=green!48!black, line width=0.36pt] (-0.5425 + 0.155*\j, -0.04) circle (0.0775);
  }
  \foreach \j in {0,...,15} {
    \filldraw[fill=white, draw=green!48!black, line width=0.30pt] (-0.58125 + 0.0775*\j, -0.21) circle (0.03875);
  }
\end{scope}
\begin{scope}[shift={(7.12, 1.66)}]
  \filldraw[fill=white, draw=green!48!black, line width=0.48pt] (0,0) circle (0.19);
  \foreach \ang/\rr in {20/0.092, 72/0.084, 132/0.074, 195/0.066, 250/0.056, 296/0.046, 330/0.035} {
    \filldraw[fill=white, draw=green!48!black, line width=0.4pt] (\ang:{0.19+\rr}) circle (\rr);
  }
\end{scope}
\node[tagbox, font=\scriptsize, text=green!28!black] at (5.985, 0.88) {Fast chains, vanishing clusters\\\& infinite contact stars};

\filldraw[nocard] (8.52, 2.82) rectangle (12.88, 4.66);
\node[nobar] at (10.70, 4.41) {DISPROVED (NO)};
\begin{scope}[shift={(9.34, 3.74)}]
  \filldraw[fill=white, fill opacity=0.92, draw=red!55!black, densely dotted, line width=0.48pt] (0, 0.00) circle (0.44);
  \draw[red!72!black, line width=0.52pt] (0, -0.25) -- (0, -0.08);
  \draw[red!72!black, line width=0.52pt] (0, -0.08) -- (-0.20, 0.08) (0, -0.08) -- (0.20, 0.08);
  \draw[red!72!black, line width=0.44pt] (-0.20, 0.08) -- (-0.31, 0.21) (-0.20, 0.08) -- (-0.08, 0.21);
  \draw[red!72!black, line width=0.44pt] (0.20, 0.08) -- (0.08, 0.21) (0.20, 0.08) -- (0.31, 0.21);
  \foreach \px/\py/\pr in {0/-0.25/0.054, 0/-0.08/0.049, -0.20/0.08/0.042, 0.20/0.08/0.042, -0.31/0.21/0.033, -0.08/0.21/0.033, 0.08/0.21/0.033, 0.31/0.21/0.033} {
    \filldraw[fill=red!24!white, draw=red!72!black, line width=0.4pt] (\px, \py) circle (\pr);
  }
\end{scope}
\node[tagbox, font=\scriptsize, align=left, text=red!65!black] at (11.34, 3.74) {Hyperbolic graphs:\\binary tree, gasket,\\any countable limit};
\node[tagbox, font=\tiny, inner xsep=3pt, inner ysep=1.5pt, scale=0.75, text=red!62!black] at (10.70, 3.04) {1-pt via HS '95; \textbf{NEW:} any countable limit};

\filldraw[yescard] (8.52, 1.22) rectangle (12.88, 2.70);
\node[yesbar] at (10.70, 2.48) {NEW YES (Parabolic)};
\begin{scope}[shift={(9.15, 1.94)}]
  \filldraw[fill=white, fill opacity=0.94, draw=green!42!black, densely dotted, line width=0.46pt] (0, 0.00) circle (0.33);
  \draw[green!42!black, line width=0.48pt] (0, -0.21) -- (0, 0.22);
  \draw[green!42!black, line width=0.46pt] (0, -0.02) -- (-0.21, 0.16) (0, -0.02) -- (0.21, 0.16);
  \foreach \px/\py/\pr in {0/-0.21/0.040, 0/-0.11/0.033, 0/-0.02/0.036, 0/0.07/0.029, 0/0.15/0.024, 0/0.22/0.019, -0.07/0.05/0.029, -0.14/0.11/0.024, -0.21/0.16/0.020, 0.07/0.05/0.029, 0.14/0.11/0.024, 0.21/0.16/0.020} {
    \filldraw[fill=white, draw=green!44!black, line width=0.36pt] (\px, \py) circle (\pr);
  }
\end{scope}
\node[tagbox, font=\fontsize{6.1}{7.2}\selectfont, inner sep=1.6pt, align=left, text=green!28!black] at (11.18, 1.94) {Parabolic trees \&\\parabolic $m$-ended\\triangulations / gaskets};
\node[prior, font=\tiny, text=green!34!black, inner xsep=4pt, inner ysep=1.6pt, scale=0.72] at (10.70, 1.40) {Prior: He--Schramm '93/'95; GGNS '17};

\filldraw[openzone] (8.52, 0.45) rectangle (12.88, 1.10);
\node[font=\scriptsize, align=center, text=black!72] at (10.70, 0.775) {\textbf{? Open frontier}\\Non-triangulated countable};

\filldraw[sharpcard] (13.15, 1.22) rectangle (17.20, 4.66);
\node[sharpbar] at (15.175, 4.41) {SHARPNESS (Cantor)};
\begin{scope}[shift={(15.175, 3.38)}]
  \filldraw[fill=white, fill opacity=0.92, draw=teal!45!black, densely dotted, line width=0.52pt] (0,0) circle (0.60);
  \foreach \ang in {30,150,270} {
    \filldraw[fill=white, draw=teal!55!black, line width=0.52pt] (\ang:0.26) circle (0.175);
  }
  \foreach \ang in {90,210,330} {
    \begin{scope}[shift={(\ang:0.34)}]
      \draw[teal!65!black, dashed, line width=0.56pt] (0,0) circle (0.15);
      \foreach \sub in {0,120,240} {
        \filldraw[fill=teal!24!white, draw=teal!58!black, line width=0.34pt] ({\ang+\sub}:0.070) circle (0.042);
      }
      \fill[teal!65!black] (0,0) circle (0.7pt);
    \end{scope}
  }
\end{scope}
\node[tagbox, font=\scriptsize, text=teal!48!black] at (15.175, 2.15) {Cantor examples realize\\hyperbolic trees \& $8$-reg.\\triangulations / gaskets};
\node[fill=teal!10!white, draw=teal!50!black, line width=0.65pt, rounded corners=2pt, font=\tiny, text=teal!44!black, inner xsep=4.5pt, inner ysep=1.7pt, scale=0.76] at (15.175, 1.42) {Builds on prior: Schottky groups};

\filldraw[openzone] (13.15, 0.45) rectangle (17.20, 1.10);
\node[font=\scriptsize, align=center, text=black!72] at (15.175, 0.775) {\textbf{? Open frontier}\\General Cantor \& continua};

\begin{scope}[shift={(0.55, -0.35)}]
  \filldraw[prior] (0.0, 0) rectangle (0.42, 0.24);
  \node[font=\scriptsize, anchor=west] at (0.50, 0.12) {Prior YES};

  \filldraw[yescard] (2.65, 0) rectangle (3.07, 0.24);
  \node[font=\scriptsize, anchor=west] at (3.15, 0.12) {\textbf{NEW proved YES}};

  \filldraw[sharpcard] (6.45, 0) rectangle (6.87, 0.24);
  \node[font=\scriptsize, anchor=west] at (6.95, 0.12) {\textbf{Sharpness examples}};

  \filldraw[nocard] (10.55, 0) rectangle (10.97, 0.24);
  \node[font=\scriptsize, anchor=west] at (11.05, 0.12) {\textbf{DISPROVED (NO)}};

  \filldraw[openzone] (14.40, 0) rectangle (14.82, 0.24);
  \node[font=\scriptsize, anchor=west] at (14.90, 0.12) {Open (?)};
\end{scope}

\end{tikzpicture}
}
\caption{Geometric landscape of Ntalampekos's topological Schottky problem (Problem~3.15) before and after this paper. Pale green marks prior positive results (Whyburn~\cite{Whyburn1958}, Koebe~\cite{Koebe1936}, and partial results~\cite{HeSchramm1993,HeSchramm1995a,GGNS2017} carried into \textsc{after}); hatched green marks newly proved positive regimes; hatched teal marks Cantor sharpness constructions extending classical Schottky groups; red-hatched \textsc{disproved} panels mark topological obstructions (new finite-chain and general countable-limit obstructions, plus single-point hyperbolic obstructions following from He--Schramm~\cite{HeSchramm1995a}); dashed gray marks open frontiers of Problem~1.2.}
\label{fig:before_after}
\end{figure}

\subsection{Statement of main results}\label{subsec:statements}

Let $\mathcal{U} = \{U_i\}_{i \in I}$ be a collection of pairwise disjoint open Jordan regions in $\Cbar$ with distinct boundaries, and set $S := \Cbar \setminus \bigcup_{i \in I} U_i$. Its \emph{contact graph} is the simple graph $G(\mathcal{U}) = (I, E)$ with $\{i,j\} \in E$ if and only if $|\overline{U_i} \cap \overline{U_j}| = 1$. Following \cite[Definition~3.11]{Ntalampekos2026b}, $S$ is a \emph{topological gasket} if $I$ is countable, $\inter(S) = \emptyset$, conditions (1)--(3) hold, and $G(\mathcal{U})$ is connected. We say that $S$ is \emph{topologically Schottky} if there exists a homeomorphism $f\colon \Cbar \to \Cbar$ such that $f(S)$ is a Schottky set.

Our first group of results gives counterexamples to Problem~3.15 across finite-path clusters, infinite binary trees, and topological gaskets, opening with an elementary example whose contact components are finite paths of maximum degree~$2$.

\begin{theorem}[Finite parallel chains and exact harmonic-series threshold]\label{thm:chains}
Let $\{N_k\}_{k \ge 2}$ be any sequence of positive integers with $N_k \to \infty$. For each $k \ge 2$, set $y_k := 1/k$, $h_k := \frac{1}{4k(k+1)}$, $a_k := \frac{1}{2N_k}$, and for $1 \le j \le N_k$ define the open ellipse
\[
U_{k,j} \;:=\; \left\{(x,y) \in \R^2 : \frac{\bigl(x - (2j-1)a_k\bigr)^2}{a_k^2} + \frac{(y - y_k)^2}{h_k^2} < 1\right\}.
\]
Then $\mathcal{U} = \{U_{k,j}\}_{k \ge 2,\, 1 \le j \le N_k}$ is a null family of disjoint open Jordan regions in $\Cbar$ satisfying \textnormal{(1)--(3)} whose contact graph $G(\mathcal{U})$ is a disjoint union of finite simple paths $P_{N_k}$ \textnormal{($\max\deg \le 2$, no cycles, no infinite components)}. Moreover, $S = \Cbar \setminus \bigcup_{k,j} U_{k,j}$ is topologically Schottky if and only if
\[
\sum_{k=2}^\infty \frac{1}{N_k} \;<\; \infty.
\]
In particular, taking $N_k = k$ yields a negative answer to Ntalampekos's Problem~\textnormal{3.15} (Figure~\ref{fig:chains_tree}(a)).
\end{theorem}

To state our infinite-graph criteria cleanly, recall informally (see Section~\ref{sec:modulus} for exact definitions) that the \emph{combinatorial vertex $2$-modulus} $\Mod_V(\Gamma)$ of a path or chain family $\Gamma$ is the infimum of $\sum_v m(v)^2$ over nonnegative vertex weights giving every path in $\Gamma$ total weight at least~$1$ (the discrete reciprocal of He and Schramm's vertex extremal length \cite{HeSchramm1995a}); an infinite connected graph $H$ is \emph{VEL-parabolic} if the family $\Gamma_H(v_0,\infty)$ of infinite simple paths from a vertex $v_0$ has modulus $\Mod_{\mathrm{VEL}}(\Gamma_H(v_0,\infty)) = 0$, and \emph{VEL-hyperbolic} otherwise.

Next, we settle infinite binary trees with a single accumulation point. For any sequence of positive integers $\{L_k\}_{k \ge 1}$, let $\mathcal{T}_2^{(L_k)}$ denote the rooted infinite planar tree obtained from the rooted binary tree $\mathcal{T}_2$ (root of degree~$2$, every other vertex of degree~$3$) by subdividing each edge between depth $k-1$ and depth $k$ into a path of $L_k$ edges.

\begin{theorem}[Subdivided binary trees and exact parabolicity threshold]\label{thm:binary_tree}
Let $\{L_k\}_{k \ge 1}$ be any sequence of positive integers, and let $\{U_v\}_{v \in V(\mathcal{T}_2^{(L_k)})}$ be any locally finite null realization of $\mathcal{T}_2^{(L_k)}$ in $\C$ satisfying \textnormal{(1)--(3)} with unique accumulation point $\{\infty\}$ \textnormal{(such realizations exist for every $\{L_k\}$; see Section~\ref{subsec:binary_tree})}. Then $S(\mathcal{T}_2^{(L_k)}) = \Cbar \setminus \bigcup_v U_v$ satisfies
\[
S\bigl(\mathcal{T}_2^{(L_k)}\bigr) \text{ is topologically Schottky} \;\iff\; \sum_{k=1}^\infty \frac{L_k}{2^k} \;=\; \infty \;\iff\; \mathcal{T}_2^{(L_k)} \text{ is VEL-parabolic}.
\]
In particular \textnormal{($L_k \equiv 1$)}, an infinite binary tree $\mathcal{T}_2$ \textnormal{($\max\deg = 3$)} with a single accumulation point satisfies \textnormal{(1)--(3)} yet is not topologically Schottky.
\end{theorem}

Third, collapsing the boundary of the $\{7,3\}$ hyperbolic-incircle packing with its Apollonian interstice fill shows that Problem~3.15 fails even within the class of topological gaskets \cite[Definition~3.11]{Ntalampekos2026b}.

\begin{theorem}[A non-Schottky topological gasket]\label{thm:gasket}
There exists a countable collection $\mathcal{U}_{\mathrm{gasket}} = \{U_i\}_{i \in I}$ of pairwise disjoint open Jordan regions in $\Cbar$ such that $S_{\mathrm{gasket}} = \Cbar \setminus \bigcup_{i \in I} U_i$ is a topological gasket \textnormal{(conditions (1)--(3), empty interior, and connected contact graph)}, yet no homeomorphism of $\Cbar$ maps $S_{\mathrm{gasket}}$ onto a Schottky set.
\end{theorem}

A companion finite-cluster obstruction also arises from high-modulus hexagonal cylinders squeezed into a concentric ring, admitting both a short vertex-modulus proof and a dual conformal-modulus proof (Appendix~\ref{app:ring_lemma}).

\begin{proposition}[High-modulus finite hexagonal cylinders in a ring]\label{prop:hex_cylinders}
Let $U_A := \{|z| < 1\}$, $U_B := \{|z| > 2\} \cup \{\infty\}$, and for each $n \ge 6$ let $H_n$ be the image of the regular unit-diameter hexagonal circle packing of the flat periodic cylinder $(\R/n\Z) \times [-\frac{1}{2}, \frac{\sqrt{3}}{2}(n^2+2)+\frac{1}{2}]$ \textnormal{(circumference $W_n = n$ disks, $L_n = n^2+3$ layers)} mapped radially into the concentric annulus $A_n = \{1 + \frac{1}{2n+1} < |z| < 1 + \frac{1}{2n}\}$. Then $\mathcal{U} = \{U_A, U_B\} \cup \bigcup_{n \ge 6} H_n$ satisfies \textnormal{(1)--(3)} with every contact component finite \textnormal{($\max\deg \le 6$)}, yet $S = \Cbar \setminus \bigcup \mathcal{U}$ is not topologically Schottky.
\end{proposition}

All negative results above stem from two universal combinatorial vertex-modulus obstructions valid for \emph{every} topological Schottky set, without triangulation or uniform degree assumptions (see Section~\ref{sec:modulus} for exact definitions of $\Gamma_{\mathrm{ch}}(E,F)$ and the accumulation set $K_H$).

\begin{theorem}[Universal vertex-modulus obstructions for all Schottky sets]\label{thm:universal_obstructions}
Let $\mathcal{U} = \{U_i\}_{i \in I}$ be any collection of pairwise disjoint open Jordan regions in $\Cbar$ such that $S = \Cbar \setminus \bigcup_{i \in I} U_i$ is mapped by a homeomorphism $f\colon \Cbar \to \Cbar$ onto a Schottky set $T = \Cbar \setminus \bigcup_{i \in I} B_i$. Then:
\begin{enumerate}[label=\normalfont(\alph*)]
\item \emph{(Disjoint-compact finiteness)} For every pair of disjoint compact subsets $E, F \subset \Cbar$,
\[
\Mod_V\bigl(\Gamma_{\mathrm{ch}}(E,F)\bigr) \;\le\; \frac{16}{\dist_\chi(f(E), f(F))^2} \;<\; \infty.
\]
\item \emph{(Universal countable-accumulation VEL-parabolicity)} For every infinite connected subgraph $H \subseteq G(\mathcal{U})$ whose accumulation set $K_H$ is countable and satisfies $\overline{U_v} \cap K_H = \emptyset$ for all $v \in V(H)$, the graph $H$ is VEL-parabolic: $\Mod_{\mathrm{VEL}}(\Gamma_H(v_0,\infty)) = 0$ for any $v_0 \in V(H)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:universal_obstructions}(b) refines classical packing-type obstructions via an elementary, self-contained proof. Whereas He and Schramm \cite[Theorem~3.1(1)]{HeSchramm1995a} prove VEL-parabolicity for connected locally finite contact graphs of $\delta$-fat packings locally finite off a single point (already allowing non-triangulated graphs and unbounded degrees), Theorem~\ref{thm:universal_obstructions}(b) operates on the round-disk image of an arbitrary null Jordan family and extends the accumulation set from a single point to any \emph{countable} compact set $K_H$ (with every vertex of $H$ necessarily of finite, possibly unbounded, degree since $\overline{U_v} \cap K_H = \emptyset$). It also complements Gurel-Gurevich, Nachmias, and Souto \cite{GGNS2017}, which overlaps for bounded-degree triangulations with countable accumulation sets while additionally covering uncountable polar (logarithmic capacity zero) accumulation sets.

For one-ended planar triangulations without separating $3$-cycles, He and Schramm \cite{HeSchramm1995a} proved that a univalent circle packing with carrier $\C$ exists if and only if the triangulation is VEL-parabolic; for countably-ended triangulations without separating $3$-cycles, \cite[Theorems~0.3 and~0.4]{HeSchramm1993} constructs circle-domain packings, which together with \cite{GGNS2017} settles the bounded-degree finitely-ended case without separating $3$-cycles. Extending this theory to all $1 \le m < \infty$ ends, arbitrary unbounded vertex degrees, arbitrary separating $3$-cycles (including infinite ascending chains), and standard Apollonian gaskets (Section~\ref{sec:triangulations}), VEL-parabolicity is both necessary and sufficient.

\begin{theorem}[Exact VEL-parabolicity characterization for finitely-ended triangulations and gaskets]\label{thm:finitely_ended}
Let $\Sigma_m := \Cbar \setminus \{p_1, \dots, p_m\}$ \textnormal{($1 \le m < \infty$)}, and let $T$ be any locally finite simple triangulation of $\Sigma_m$ \textnormal{(allowing arbitrary unbounded vertex degrees and separating $3$-cycles)}, with topological realization $S = \Cbar \setminus \bigcup_{v \in V(T)} U_v$ or standard Apollonian gasket realization $S_{\mathrm{gasket}}$ \textnormal{(defined in Section~\ref{sec:triangulations})}. Then $S$ \textnormal{(respectively, $S_{\mathrm{gasket}}$)} is topologically Schottky if and only if $T$ is VEL-parabolic.
\end{theorem}

Our next theorem shows that countability of the accumulation set $K_H$ in Theorem~\ref{thm:universal_obstructions}(b) is sharp in the topological category: every uncountable compact subset of $\Cbar$ contains a Cantor set, and any two Cantor sets in $\Cbar$ are ambiently homeomorphic by a sphere homeomorphism, so Theorem~\ref{thm:dichotomy}(b) realizes VEL-hyperbolic trees and $8$-regular triangulations on any prescribed Cantor set (by contrast, for a fixed bounded-degree circle packing without ambient deformation, the sharper geometric threshold is polarity \cite{GGNS2017}).

\begin{theorem}[Countable-compact versus Cantor end-space dichotomy]\label{thm:dichotomy}
\leavevmode
\begin{enumerate}[label=\normalfont(\alph*)]
\item \emph{(Universal countable-compact obstruction)} For every nonempty countable compact set $K \subset \Cbar$ \textnormal{(of arbitrarily high Cantor--Bendixson rank)}, there exists a null family $\mathcal{U}_K = \{U_v\}_{v \in V(T_K)}$ of disjoint open Jordan regions in $\Cbar \setminus K$ satisfying \textnormal{(1)--(3)} that realizes a locally finite simple triangulation $T_K$ of $\Cbar \setminus K$ with uniformly bounded vertex degree $\deg_{T_K}(v) \le 17$ and exact accumulation set $K$, together with its Apollonian-filled topological gasket $S_{K,\mathrm{gasket}}$ \textnormal{(containing $\mathcal{U}_K$ as a primary triangulating subfamily)}, such that neither $S_K = \Cbar \setminus \bigcup_{v \in V(T_K)} U_v$ nor $S_{K,\mathrm{gasket}}$ is topologically Schottky.
\item \emph{(Explicit Cantor-ended realizations of VEL-hyperbolic graphs)} By contrast, uncountable Cantor end-spaces admit explicit univalent round circle packings $\{B_v\}$ realizing both:
\begin{enumerate}[label=\normalfont(\roman*)]
\item the VEL-hyperbolic binary tree $\mathcal{T}_2$, accumulating on a middle-$8/10$ Cantor set $C$ disjoint from $\bigcup_v \overline{B_v}$; and
\item a locally finite $8$-regular planar triangulation $T_{\mathrm{Cantor}}$ satisfying the strong linear isoperimetric inequality $|\partial_E A| > 2|A|$ for every finite nonempty $A \subset V(T_{\mathrm{Cantor}})$ \textnormal{(with $|\partial_E A| \ge 2|A| + 12$ for $|A| \ge 3$)}, accumulating on a classical Schottky Cantor set $\Lambda(\Gamma)$, whose Apollonian interstice fill is a round topological gasket.
\end{enumerate}
\end{enumerate}
\end{theorem}

Finally, we establish two positive topological uniformization theorems moving substantially beyond Whyburn's (1958) disjoint-closure theorem \cite{Whyburn1958}.

\begin{theorem}[Generalized Whyburn theorem for null finite contact clusters]\label{thm:gen_whyburn}
Let $\mathcal{U} = \{U_i\}_{i \in I}$ be a collection of pairwise disjoint open Jordan regions in $\Cbar$ with distinct boundaries satisfying \textnormal{(1)--(3)}. Let $\{C_\alpha\}_{\alpha \in A}$ be the connected components of the contact graph $G(\mathcal{U})$, and set $K_\alpha := \bigcup_{i \in C_\alpha} \overline{U_i}$. Assume that:
\begin{enumerate}[label=\normalfont(F\arabic*)]
\item every connected component $C_\alpha$ is finite; and
\item for every $\varepsilon > 0$, at most finitely many $\alpha \in A$ satisfy $\diam_\chi(K_\alpha) > \varepsilon$ \textnormal{(which holds automatically whenever $\sup_{\alpha \in A} |C_\alpha| < \infty$)}.
\end{enumerate}
Then there exists an orientation-preserving homeomorphism $f\colon \Cbar \to \Cbar$ mapping $S = \Cbar \setminus \bigcup_{i \in I} U_i$ onto a Schottky set.
\end{theorem}

Setting $|C_\alpha| \equiv 1$ in Theorem~\ref{thm:gen_whyburn} recovers the disjoint-closure topological Schottky uniformization theorem (Whyburn's characterization \cite{Whyburn1958} in the empty-interior case and its extension to non-dense disjoint-closure families), while Theorem~\ref{thm:chains} demonstrates that hypothesis~(F2) is strictly sharp and cannot be omitted even when every component $C_\alpha$ is a finite simple path.

\begin{theorem}[Infinite contact flowers are always topologically Schottky]\label{thm:flower}
Let $\{U_0\} \cup \{U_n\}_{n \ge 1}$ be a collection of pairwise disjoint open Jordan regions in $\Cbar$ with distinct boundaries satisfying \textnormal{(1)--(3)} whose contact graph is the infinite star $K_{1,\infty}$: $|\overline{U_n} \cap \overline{U_0}| = 1$ for all $n \ge 1$ and $\overline{U_n} \cap \overline{U_m} = \emptyset$ for all distinct $n, m \ge 1$ \textnormal{(allowing the tangency points $\{p_n\} \subset \partial U_0$ to accumulate arbitrarily, including densely on $\partial U_0$)}. Then $S = \Cbar \setminus \bigcup_{n \ge 0} U_n$ is topologically Schottky.
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
\textbf{Regime for null $\{U_i\}$ satisfying (1)--(3)} & \textbf{Before this paper} & \textbf{After this paper} \\
\midrule
Disjoint closures ($|C_\alpha|\equiv 1$) or finite $|I|<\infty$ & Always yes (Whyburn \cite{Whyburn1958}; Koebe \cite{Koebe1936}) & Always yes (recovered at $|C_\alpha|\equiv 1$ in Thm.~\ref{thm:gen_whyburn} and Lemma~\ref{lem:finite_cluster}) \\
Finite clusters with $\diam_\chi(K_\alpha)\to 0$ (incl.\ $\sup |C_\alpha| < \infty$) & Open (Prob.~3.15 \cite{Ntalampekos2026b}) & \textbf{Always yes} (Thm.~\ref{thm:gen_whyburn}, Generalized Whyburn) \\
Parallel finite paths $P_{N_k}$ across $[0,1]\times\{1/k\}$ ($\max\deg\le 2$) & Open (Prob.~3.15 \cite{Ntalampekos2026b}) & \textbf{Yes iff $\sum 1/N_k < \infty$} (Thm.~\ref{thm:chains}; no at $N_k=k$; cf.\ hex cylinders $H_n$ in Prop.~\ref{prop:hex_cylinders}) \\
Infinite contact star $K_{1,\infty}$ (even dense tangencies) & Open (Prob.~3.15 \cite{Ntalampekos2026b}) & \textbf{Always yes} (Thm.~\ref{thm:flower}) \\
Universal obstructions (all graphs, arbitrary deg., non-triangulated) & $1$-pt $\delta$-fat packings \cite{HeSchramm1995a}; bounded-deg.\ polar triang.\ \cite{GGNS2017} & \textbf{Finite disjoint-compact $\Mod_V$ \& countable-$K$ VEL-parabolicity} (Thm.~\ref{thm:universal_obstructions}) \\
Subdivided binary tree $\mathcal{T}_2^{(L_k)}$ at $1$-point end $\{\infty\}$ & Open ($1$-pt necessity via \cite{HeSchramm1995a}) & \textbf{Yes iff $\sum L_k/2^k = \infty$ (VEL-parabolic)} (Thm.~\ref{thm:binary_tree}) \\
$m$-ended ($1\le m<\infty$) arbitrary-degree triangulations \& Apollonian gaskets & $m=1$ (no sep.\ $3$-cycles) iff \cite{HeSchramm1995a}; $m$-ended circle domains \cite{HeSchramm1993}; bounded-deg.\ polar \cite{GGNS2017} & \textbf{Yes iff VEL-parabolic} for all $m$, arbitrary sep.\ $3$-cycles \& gaskets (Thm.~\ref{thm:finitely_ended}; $\{7,3\}$ gasket Thm.~\ref{thm:gasket}, $1$-pt obs.\ via \cite{HeSchramm1995a}) \\
Any nonempty countable compact end-space $K \subset \Cbar$ & $1$-pt / bounded-deg.\ polar obstructions \cite{HeSchramm1995a,GGNS2017} & \textbf{Non-Schottky $\deg\le 17$ triangulations \& gaskets always exist} (Thm.~\ref{thm:dichotomy}(a)) \\
Uncountable Cantor end-space & Classical Schottky groups exist; bounded-deg.\ polarity threshold \cite{GGNS2017} & \textbf{Topological sharpness of countability:} VEL-hyperbolic $\mathcal{T}_2$ \& $8$-regular triangulation + Apollonian gasket realizable (Thm.~\ref{thm:dichotomy}(b)) \\
Full topological characterization (Prob.~1.2 \cite{Ntalampekos2026a}) & Open & \textbf{Open} (two frontiers in Section~\ref{sec:discussion}) \\
\bottomrule
\end{tabular}
\caption{Summary of regimes for null families satisfying (1)--(3) before and after this paper.}
\label{tab:before_after}
\end{table}

\subsection{Organization of the paper}
Section~\ref{sec:disproofs} records the elementary component bijection principle and proves Theorems~\ref{thm:chains}, \ref{thm:binary_tree}, and~\ref{thm:gasket} together with Proposition~\ref{prop:hex_cylinders}. Section~\ref{sec:modulus} develops the universal vertex-modulus obstructions and proves Theorem~\ref{thm:universal_obstructions}. Section~\ref{sec:triangulations} proves the exact characterization for finitely-ended triangulations and Apollonian gaskets (Theorem~\ref{thm:finitely_ended}). Section~\ref{sec:dichotomy} establishes the countable-compact versus Cantor dichotomy (Theorem~\ref{thm:dichotomy}). Section~\ref{sec:positive} proves the positive uniformization results beyond Whyburn's theorem (Theorems~\ref{thm:gen_whyburn} and~\ref{thm:flower}). Section~\ref{sec:discussion} discusses the structural landscape and open frontiers toward Problem~1.2. Appendix~\ref{app:ring_lemma} collects a self-contained elementary proof of the Rodin--Sullivan Ring Lemma together with independent geometric and conformal-modulus proofs of Theorem~\ref{thm:gasket} and Proposition~\ref{prop:hex_cylinders}.

\section{Counterexamples to Problem~3.15}\label{sec:disproofs}

\subsection{Preliminaries and the component bijection principle}\label{subsec:prelim}

Equip $\Cbar = \C \cup \{\infty\}$ with the chordal metric
\[
\chi(z,w) \;=\; \frac{2|z - w|}{\sqrt{1 + |z|^2}\sqrt{1 + |w|^2}} \quad (z, w \in \C), \qquad \chi(z, \infty) \;=\; \frac{2}{\sqrt{1 + |z|^2}}.
\]
Identifying $\Cbar$ with the unit sphere $S^2 \subset \R^3$ via stereographic projection, $\chi$ coincides with Euclidean distance in $\R^3$ and is bi-Lipschitz equivalent to the spherical geodesic metric $\sigma$: $\frac{2}{\pi}\sigma \le \chi \le \sigma$. Hence the null-family condition~(3) is identical under $\chi$ and $\sigma$.

\begin{lemma}[Component bijection principle]\label{lem:comp_bij}
If $f\colon \Cbar \to \Cbar$ is a homeomorphism mapping $S = \Cbar \setminus \bigcup_{i \in I} U_i$ onto a Schottky set $T = \Cbar \setminus \bigcup_{j \in J} B_j$, then $f$ maps $\{U_i\}_{i \in I}$ bijectively onto $\{B_j\}_{j \in J}$, preserving all closure intersections and inducing a graph isomorphism of contact graphs.
\end{lemma}

\begin{proof}
Each $U_i$ is connected and both open and relatively closed in $\Cbar \setminus S = \bigcup_{i \in I} U_i$, so $\{U_i\}_{i \in I}$ are precisely the connected components of $\Cbar \setminus S$. Likewise $\{B_j\}_{j \in J}$ are the connected components of $\Cbar \setminus T$. Since $f|_{\Cbar \setminus S}\colon \Cbar \setminus S \to \Cbar \setminus T$ is a homeomorphism, it permutes connected components bijectively and satisfies $f(\overline{U_i}) = \overline{f(U_i)}$ for every $i \in I$.
\end{proof}

\needspace{5\baselineskip}
\subsection{Parallel finite paths and the harmonic-series threshold}\label{subsec:chains}

\begin{proof}[Proof of Theorem~\ref{thm:chains}]
\emph{Verification of \textnormal{(1)--(3)}.} For every $k \ge 2$,
\[
y_k - y_{k+1} \;=\; \frac{1}{k(k+1)} \;>\; \frac{1}{4k(k+1)} + \frac{1}{4(k+1)(k+2)} \;=\; h_k + h_{k+1},
\]
so the closed horizontal strips $S_k := [0,1] \times [y_k - h_k, y_k + h_k]$ are pairwise disjoint subsets of $[0,1]^2$. Inside $S_k$, we have $\overline{U_{k,j}} \cap \overline{U_{k,j'}} = \emptyset$ whenever $|j - j'| \ge 2$, while $\overline{U_{k,j}} \cap \overline{U_{k,j+1}} = \{(j/N_k, y_k)\}$ for $1 \le j \le N_k - 1$. These $N_k - 1$ contact points are distinct, giving (1) and (2) and showing that $G(\mathcal{U}) = \bigsqcup_{k \ge 2} P_{N_k}$. Each $U_{k,j}$ has Euclidean diameter $\max(1/N_k, 2h_k) \to 0$ as $k \to \infty$ (with $\chi \le 2\,d_{\mathrm{Eucl}}$ on $\C$) and only finitely many ($N_k$) ellipses occur at each index $k$, establishing~(3).

\smallskip
\noindent\emph{Necessity \textnormal{($\Rightarrow$)}.} Suppose $f\colon \Cbar \to \Cbar$ is a homeomorphism mapping $S$ onto a Schottky set $T = \Cbar \setminus \bigcup_{k,j} B_{k,j}$, where $B_{k,j} = f(U_{k,j})$ are pairwise disjoint open round disks by Lemma~\ref{lem:comp_bij}. Since $\infty \in S$, post-composing $f$ with a M\"obius transformation sending $f(\infty) \mapsto \infty$ gives $f(\infty) = \infty$. The compact set $f([0,1]^2) \subset \C$ lies in some Euclidean disk $B(0, R)$ ($R > 0$), so every $B_{k,j} \subset B(0,R)$ is a bounded Euclidean disk of radius $r_{k,j} > 0$, and disjointness gives
\[
\sum_{k=2}^\infty \sum_{j=1}^{N_k} r_{k,j}^2 \;=\; \frac{1}{\pi}\sum_{k=2}^\infty \sum_{j=1}^{N_k} \Area(B_{k,j}) \;\le\; R^2 \;<\; \infty.
\]
Put $p_0 := (0,0)$ and $p_1 := (1,0)$; by injectivity of $f$, $d_0 := |f(p_1) - f(p_0)| > 0$. Since $u_k := (0, y_k) \in \overline{U_{k,1}} \to p_0$ and $v_k := (1, y_k) \in \overline{U_{k,N_k}} \to p_1$, continuity of $f$ yields $k_0 \ge 2$ such that $|f(v_k) - f(u_k)| \ge d_0/2$ for all $k \ge k_0$. Setting $z_{k,0} := f(u_k)$, $z_{k,N_k} := f(v_k)$, and $z_{k,j} := f((j/N_k, y_k)) \in \overline{B_{k,j}} \cap \overline{B_{k,j+1}}$ for $1 \le j \le N_k - 1$, we have $|z_{k,j} - z_{k,j-1}| \le \diam(\overline{B_{k,j}}) = 2r_{k,j}$. By the triangle inequality and Cauchy--Schwarz,
\[
\frac{d_0}{2} \;\le\; |z_{k,N_k} - z_{k,0}| \;\le\; \sum_{j=1}^{N_k} 2r_{k,j} \;\le\; \sqrt{N_k}\left(\sum_{j=1}^{N_k} 4r_{k,j}^2\right)^{1/2} \;\implies\; \sum_{j=1}^{N_k} r_{k,j}^2 \;\ge\; \frac{d_0^2}{16 N_k}.
\]
Summing over $k \ge k_0$ gives $\frac{d_0^2}{16}\sum_{k=k_0}^\infty \frac{1}{N_k} \le R^2 < \infty$, whence $\sum_{k=2}^\infty \frac{1}{N_k} < \infty$.

\smallskip
\noindent\emph{Sufficiency \textnormal{($\Leftarrow$)}.} Assume $\sum_{k=2}^\infty \frac{1}{N_k} < \infty$, so $\sum_{k=2}^\infty a_k < \infty$. Define strictly decreasing heights $\tilde{y}_k := 3\sum_{m=k}^\infty (a_m + a_{m+1}) \downarrow 0$ ($k \ge 2$). Then $\tilde{y}_k - \tilde{y}_{k+1} = 3(a_k + a_{k+1}) > a_k + a_{k+1}$, so the closed intervals $[\tilde{y}_k - a_k, \tilde{y}_k + a_k]$ ($k \ge 2$) are pairwise disjoint and shrink monotonically to~$0$. Define a strictly increasing piecewise-affine homeomorphism $\psi\colon \R \to \R$ by $\psi(y) = y$ for $y \le 0$, $\psi(y_k + t h_k) = \tilde{y}_k + t a_k$ for $t \in [-1,1]$ ($k \ge 2$), affine interpolation mapping each open gap $(y_{k+1}+h_{k+1}, y_k - h_k)$ onto $(\tilde{y}_{k+1}+a_{k+1}, \tilde{y}_k - a_k)$, and $\psi(y) = y + (\tilde{y}_2 + a_2 - y_2 - h_2)$ for $y \ge y_2 + h_2$. Continuity at $y = 0$ holds because $y_k \pm h_k \downarrow 0$ and $\tilde{y}_k \pm a_k \downarrow 0$. Setting $f(x,y) := (x, \psi(y))$ on $\C$ and $f(\infty) := \infty$ yields a homeomorphism of $\Cbar$ carrying each ellipse $U_{k,j}$ onto the open round disk $B(((2j-1)a_k, \tilde{y}_k), a_k)$. Thus $f(S)$ is a Schottky set.
\end{proof}

\subsection{Subdivided binary trees and the parabolicity threshold}\label{subsec:binary_tree}

Let us first record the explicit topological realization of $\mathcal{T}_2^{(L_k)}$ with unique accumulation point $\{\infty\}$. For $L_k \equiv 1$ (the binary tree $\mathcal{T}_2$), index vertices by binary words $w \in \bigcup_{n=0}^\infty \{0,1\}^n$ (root $\emptyset$ at $n=0$ of degree~$2$) and take the open dyadic disks $D_w = B(x_w + i y_n, r_n) \subset \Hplane$ with
\[
x_w \;=\; \sum_{j=1}^n w_j 2^{-j} + 2^{-(n+1)}, \qquad y_n \;=\; 2^{-n}, \qquad r_n \;=\; \frac{\sqrt{5}}{6}\,2^{-n} \qquad (w \in \{0,1\}^n).
\]
One checks directly that parent-child center distances equal $\sqrt{2^{-2(n+2)} + 2^{-2(n+1)}} = \frac{\sqrt{5}}{4}\,2^{-n} = r_n + r_{n+1}$, while all non-adjacent disks have disjoint closures. Pulling back via a M\"obius equivalence $\Phi\colon \D \xrightarrow{\sim} \Hplane$ and applying the quotient map $\pi(re^{i\theta}) = \frac{r}{1-r}e^{i\theta}$ ($0 \le r < 1$), $\pi(e^{i\theta}) = \infty$ collapses $\partial\D \to \infty$ and yields a locally finite null family $\{U_w\}$ in $\C$ satisfying (1)--(3) with contact graph $\mathcal{T}_2$ and unique accumulation point $\{\infty\}$. For general positive integers $\{L_k\}_{k \ge 1}$, subdividing each parent-child tangency of the $L_k \equiv 1$ dyadic packing into a chain of $L_k - 1$ tiny externally tangent disks (or placing $L_k$-disk chains along dyadic rays escaping to $\infty$) yields a locally finite null family $\{U_v\}$ in $\C$ satisfying (1)--(3) with contact graph $\mathcal{T}_2^{(L_k)}$ and unique accumulation point $\{\infty\}$.

\begin{proof}[Proof of Theorem~\ref{thm:binary_tree}]
\emph{Step 1: VEL-parabolicity criterion.} Write $T := \mathcal{T}_2^{(L_k)}$ and let $\Gamma_T(v_0,\infty)$ denote the family of infinite simple rays from the root $v_0$ (Section~\ref{sec:modulus}); we show that $T$ is VEL-parabolic if and only if $\sum_{k=1}^\infty L_k/2^k = \infty$.
\begin{itemize}[leftmargin=1.5em]
\item If $\sum_{k=1}^\infty L_k/2^k < \infty$, let $\nu$ be the uniform Bernoulli probability measure on rays $\gamma \in \{0,1\}^{\N}$, so each of the $2^k L_k$ vertices on level-$k$ chains satisfies $\nu(\{\gamma : v \in \gamma\}) = 2^{-k}$. For any admissible weight $m\colon V \to [0,\infty)$ (meaning $\sum_{v \in \gamma} m(v) \ge 1$ for every ray $\gamma$), Tonelli's theorem and Cauchy--Schwarz give
\[
1 \;\le\; \int \left(\sum_{v \in \gamma} m(v)\right) d\nu(\gamma) \;=\; m(v_0) + \sum_{k=1}^\infty 2^{-k}\sum_{v \in \text{level } k} m(v) \;\le\; \left(1 + \sum_{k=1}^\infty 2^k L_k \cdot 4^{-k}\right)^{1/2} \|m\|_{\ell^2},
\]
so $\Mod_{\mathrm{VEL}}(\Gamma_T(v_0,\infty)) \ge \bigl(1 + \sum_{k=1}^\infty L_k/2^k\bigr)^{-1} > 0$ (in particular, $\ge 1/2$ when $L_k \equiv 1$).
\item If $\sum_{k=1}^\infty L_k/2^k = \infty$, put $x_k := L_k/2^k$, $S_k := 1 + \sum_{j=1}^k x_j$, $m(v_0) := 0$, and $m(v) := (2^k S_k)^{-1}$ on all $2^k L_k$ vertices of level~$k$. By Abel--Dini, $\|m\|_{\ell^2}^2 = \sum_{k=1}^\infty x_k/S_k^2 \le \sum_{k=1}^\infty (S_{k-1}^{-1} - S_k^{-1}) \le 1 < \infty$, whereas every ray $\gamma$ has $\sum_{v \in \gamma} m(v) = \sum_{k=1}^\infty x_k/S_k = \infty$. Hence $\mathcal{T}_2^{(L_k)}$ is VEL-parabolic.
\end{itemize}

\smallskip
\noindent\emph{Step 2: Necessity \textnormal{($\Rightarrow$)}.} Immediate from Theorem~\ref{thm:universal_obstructions}(b) applied to $H = \mathcal{T}_2^{(L_k)}$ with $K_H = \{\infty\}$.

\smallskip
\noindent\emph{Step 3: Sufficiency \textnormal{($\Leftarrow$, explicit radial circle packing)}.} Assume $\sum_{k=1}^\infty L_k/2^k = \infty$. Inductively partition $\C \setminus \{0\}$ into $2^k$ open angular sectors $S_{k,j}$ ($1 \le j \le 2^k$) of equal angular width $\omega_k := 2\pi / 2^k$ and bisector rays $\theta_{k,j}$, starting with $S_{1,1} = \{\arg z \in (0,\pi)\}$ and $S_{1,2} = \{\arg z \in (-\pi,0)\}$. Set $s_k := \frac{3}{4}\sin(\omega_k/2) = \frac{3}{4}\sin(\pi/2^k) \in (0, \frac{3}{4}]$.

\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=1.6em]
\item \emph{Root and level~$1$.} Put $B_{v_0} := B(0,1)$, and place the first disk of each of the two level-$1$ chains at $d_{1,1} e^{\pm i\pi/2}$ with radius $r_{1,1} = s_1 d_{1,1}$ externally tangent to $B(0,1)$, so $d_{1,1} = (1-s_1)^{-1} = 4$ and $r_{1,1} = 3$. Since $s_1 = 3/4 < 1 = \sin(\omega_1/2)$, both disks lie strictly inside $S_{1,j}$.
\item \emph{Radial chain of length $L_k$.} Starting from the first disk $D_1$ of a level-$k$ chain in $S_{k,j}$, centered at $d^{(1)} e^{i\theta_{k,j}}$ with radius $s_k d^{(1)}$, place $L_k$ externally tangent disks $D_1, \dots, D_{L_k}$ along ray $\theta_{k,j}$ with centers $d^{(m)} e^{i\theta_{k,j}}$ and radii $r^{(m)} = s_k d^{(m)}$, where $d^{(m+1)}/d^{(m)} = (1+s_k)/(1-s_k)$. Every $D_m$ lies strictly inside $S_{k,j}$ because $s_k < \sin(\omega_k/2)$.
\item \emph{Strict-convexity branching step \textnormal{(valid for all $L_k \ge 1$)}.} From the last disk $D_{L_k}$ of a level-$k$ chain ($k \ge 1$, center $d_v e^{i\theta_{k,j}}$, radius $r_v = s_k d_v$), we seek centers $t_* e^{i(\theta_{k,j} \pm \alpha)}$, where $\alpha := \omega_k/4 = \pi/2^{k+1} \in (0, \pi/4]$, of its two level-$(k+1)$ children $C_\pm$ of radius $s_{k+1} t_*$ externally tangent to $D_{L_k}$. Rescaling by $d_v$, consider
\[
g(t) \;:=\; |t e^{i\alpha} - 1| - s_{k+1} t - s_k \qquad (t > 0).
\]
Differentiating twice yields $g''(t) = \sin^2\alpha / |t e^{i\alpha} - 1|^3 > 0$, so $g$ is strictly convex with $g(t) \to +\infty$ as $t \to +\infty$ (since $1 - s_{k+1} \ge 1/4$). For $\alpha \in (0,\pi/4]$ we have $\sin(2\alpha) = 2\sin\alpha\cos\alpha \ge \sqrt{2}\sin\alpha$ and
\[
\begin{aligned}
4\sin^2(\alpha/2) &= \frac{\sin^2\alpha}{\cos^2(\alpha/2)} \le \frac{\sin^2\alpha}{\cos^2(\pi/8)} = (4 - 2\sqrt{2})\sin^2\alpha \\
&< \frac{9\sqrt{2}}{8}\sin^2\alpha \le \frac{9}{8}\sin\alpha\sin(2\alpha) = 2s_k s_{k+1},
\end{aligned}
\]
where $4 - 2\sqrt{2} < \frac{9\sqrt{2}}{8}$ holds because $32 < 25\sqrt{2}$ ($1024 < 1250$). Consequently:
\begin{itemize}
\item at $t_1 := 1 + s_k$, $|t_1 e^{i\alpha} - 1|^2 - (s_k + s_{k+1} t_1)^2 = t_1\bigl(4\sin^2(\alpha/2) - 2s_k s_{k+1} - s_{k+1}^2 t_1\bigr) < 0$, so $g(1+s_k) < 0$;
\item at $t_2 := (1-s_{k+1})^{-1}$, $|t_2 e^{i\alpha} - 1|^2 - (s_k + s_{k+1} t_2)^2 = \frac{4\sin^2(\alpha/2) - 2s_k s_{k+1}}{1-s_{k+1}} - s_k^2 < 0$, so $g(t_2) < 0$.
\end{itemize}
By strict convexity and the intermediate value theorem, there exists a unique $t_* > d_v \max(1+s_k, (1-s_{k+1})^{-1})$ with $g(t_*/d_v) = 0$, placing $C_\pm := B(t_* e^{i(\theta_{k,j}\pm\alpha)}, s_{k+1}t_*)$ externally tangent to $D_{L_k}$. The disks $C_\pm$ lie strictly in the disjoint open half-sectors $S_{k+1,\pm}$, so $\overline{C_+} \cap \overline{C_-} = \emptyset$ and distinct subtrees remain strictly disjoint. Moreover, $t_* > d_v + r_v$ applied to the branching step into level~$k$ gives $d^{(1)}_k > d^{(L_{k-1})}_{k-1} + r^{(L_{k-1})}_{k-1}$ (and $d^{(1)}_1 = 4 > 1 = r_{v_0}$ at $k=1$), while $t_*(1 - s_{k+1}) > d_v$ applied to the branching step out of level~$k$ gives $t_*(1-s_{k+1}) > d^{(L_k)}_k \ge d^{(1)}_k > d^{(L_{k-1})}_{k-1} + r^{(L_{k-1})}_{k-1}$ (and $d^{(L_k)}_k > d^{(L_k-1)}_k + r^{(L_k-1)}_k$ when $L_k \ge 2$). Hence $C_\pm$ are strictly disjoint from all earlier disks in the tree, even when $L_k = 1$ (Figure~\ref{fig:chains_tree}(b)).
\item \emph{Uniform escape to $\infty$.} Using $d^{(L_k)}_k / d^{(1)}_k = \bigl(\frac{1+s_k}{1-s_k}\bigr)^{L_k-1}$, $d^{(1)}_{k+1} > d^{(L_k)}_k$, $d^{(1)}_1 = 4$, and $1 - s_N \ge 1/4$ (so $d^{(1)}_1(1-s_N) \ge 1$), the inner radius of every level-$N$ disk ($N \ge 2$) satisfies
\[
\begin{aligned}
\log\bigl(d^{(1)}_N(1-s_N)\bigr) &> \sum_{k=1}^{N-1}(L_k-1)\log\frac{1+s_k}{1-s_k} \\
&\ge \sum_{k=1}^{N-1}(L_k-1)\cdot\frac{3}{2}\sin\frac{\pi}{2^k} \ge 3\sum_{k=1}^{N-1}\frac{L_k-1}{2^k} \longrightarrow +\infty,
\end{aligned}
\]
since $\sin(\pi/2^k) \ge \frac{2}{\pi}\cdot\frac{\pi}{2^k} = 2^{1-k}$ and $\sum_{k=1}^\infty 2^{-k} = 1 < \infty$. Thus $\{B_v\}$ is locally finite in $\C$ with unique accumulation point $\{\infty\}$.
\end{enumerate}

\smallskip
\noindent\emph{Step 4: Global sphere homeomorphism via boundary-contour face extension.} Equip $\C$ with the standard counterclockwise orientation for both locally finite realizations $\{U_v\}$ and $\{B_v\}$ of $T = \mathcal{T}_2^{(L_k)}$. Because the two child subtrees at every degree-$3$ vertex are isomorphic rooted trees, re-indexing $\{U_v\}$ level by level via a rooted automorphism $\sigma \in \Aut(T)$ ensures that at every degree-$3$ vertex $v$ the counterclockwise cyclic order of its three contact points on $\partial U_v$ matches that on $\partial B_v$ (at degree-$2$ vertices there is only one cyclic order).

Set $X := \bigcup_{v \in V} \overline{U_v}$ (closed in $\C$ by local finiteness). The $\deg_T(v) \in \{2,3\}$ contact points split each $\partial U_v$ into $\deg_T(v)$ open \emph{boundary arcs}, oriented counterclockwise around $\partial U_v$ (with $U_v$ on the left and the exterior on the right). Following an oriented boundary arc $\alpha \subset \partial U_v$ to its terminal contact point $p_{v,w} = \overline{U_v} \cap \overline{U_w}$ and continuing counterclockwise along the unique boundary arc $\alpha_{\mathrm{next}} \subset \partial U_w$ leaving $p_{v,w}$ keeps the same local exterior sector on the right; since $\deg_T(u) \ge 2$ for every $u \in V$, the transition bijection never backtracks. Because $T$ is a tree, each orbit traces an injective bi-infinite walk $(v_n)_{n \in \Z}$ in $T$ with $v_m \sim v_n \iff |m-n| = 1$. By local finiteness in $\C$, each orbit contour $\Lambda := \bigcup_{n \in \Z} \overline{\alpha_n}$ is a proper simple line in $\C$, so $J_\Lambda := \Lambda \cup \{\infty\}$ is a Jordan curve in $\Cbar$ bounding two open Jordan domains $D_\Lambda^L$ (left) and $D_\Lambda^R$ (right). Every $U_{v_n}$ lies in $D_\Lambda^L$, and at any degree-$3$ vertex $v_{n_0}$ on $\Lambda$, its third contact point lies in $\overline{U_{v_{n_0}}} \setminus \overline{\alpha_{n_0}} \subset D_\Lambda^L$, forcing the entire connected off-contour subtree attached there into $D_\Lambda^L$. Thus $X \setminus \Lambda \subset D_\Lambda^L$, so $F_\Lambda := D_\Lambda^R$ is a connected component (\emph{complementary face}) of $\C \setminus X$ with $\partial_{\Cbar} F_\Lambda = \Lambda \cup \{\infty\}$.

Conversely, let $F$ be any connected component of $\C \setminus X$. Because the set $P$ of contact points is closed and countable (discrete) in $\C$, $\C \setminus P$ is connected, so $\partial_{\C} F \not\subset P$ (else $F$ would be clopen in $\C \setminus P$, contradicting $F \cap U_{v_0} = \emptyset$). Hence $\partial_{\C} F$ contains a point $y$ of some open boundary arc $\alpha \subset \partial U_v$. Choosing $\rho > 0$ so $B(y,\rho)$ meets only $\overline{U_v}$ and avoids $P$, and picking $x \in F \cap B(y,\rho)$, the first intersection $y'$ of $[x,y]$ with $X$ lies in $\alpha$, so $[x,y') \subset F$ approaches $\alpha$ from its right side and meets $F_\Lambda = D_\Lambda^R$ for the contour $\Lambda$ containing $\alpha$; hence $F = F_\Lambda$.

Because the arc-transition bijection is purely combinatorial and preserved by $\sigma$, the faces $\{F_\Lambda\}$ of $\C \setminus X$ correspond bijectively to the faces $\{F'_{\Lambda'}\}$ of $\C \setminus X'$ ($X' := \bigcup_v \overline{B_v}$). Choose orientation-preserving homeomorphisms $f_v\colon \overline{U_v} \xrightarrow{\sim} \overline{B_v}$ matching all contact points; by local finiteness these paste to a homeomorphism $f_X\colon X \xrightarrow{\sim} X'$. For each matching face pair $(F_\Lambda, F'_{\Lambda'})$, extend $f_X|_{\Lambda}$ by $\infty \mapsto \infty$ to $J_\Lambda \xrightarrow{\sim} J'_{\Lambda'}$ and apply the Sch\"onflies theorem to obtain a homeomorphism $f_\Lambda\colon \overline{F_\Lambda} \cup \{\infty\} \xrightarrow{\sim} \overline{F'_{\Lambda'}} \cup \{\infty\}$ sending $F_\Lambda \xrightarrow{\sim} F'_{\Lambda'}$. Define the bijection $f\colon \C \to \C$ by $f|_X := f_X$ and $f|_{F_\Lambda} := f_\Lambda|_{F_\Lambda}$. Continuity is clear on every $U_v$ and every $F_\Lambda$. At any $z \in \partial U_v$, choose $\rho > 0$ so $B(z,\rho)$ meets only the at most $2$ disk closures containing $z$ and avoids all closed boundary arcs of those disks not containing $z$. For any $x \in B(z,\rho) \setminus X$ lying in a face $F_x$, the first hit $y$ of $[x,z]$ on $X$ belongs to $\overline{F_x} \cap X = \Lambda_{F_x}$: either $y$ lies on one of the at most $4$ open boundary arcs incident to $z$, or $y = z$ (in which case $[x,z) \subset F_x \implies z \in \partial F_x = \Lambda_{F_x}$). In either case $F_x$ is one of the at most $2$ faces whose contours pass through $z$. Thus $B(z,\rho)$ is covered by at most $4$ closed sets ($\le 2$ disk closures and $\le 2$ face closures) on which $f$ is continuous, so $f\colon \C \to \C$ is continuous everywhere by the finite pasting lemma. By symmetry $f^{-1}\colon \C \to \C$ is also continuous; setting $f(\infty) := \infty$ yields a sphere homeomorphism mapping $S(\mathcal{T}_2^{(L_k)})$ onto the Schottky set $\Cbar \setminus \bigcup_v B_v$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, >=Latex]
\begin{scope}[shift={(0,0)}]
  \node[font=\bfseries\small, anchor=west] at (-0.15, 5.20) {(a) Parallel ellipse chains ($N_k = k$, Thm.~\ref{thm:chains})};
  \draw[black!70, line width=0.6pt] (0,0) rectangle (5.40, 4.76);
  \draw[red!72!black, line width=1.6pt] (0,0) -- (5.40, 0);
  \fill[red!72!black] (0,0) circle (2.2pt) node[below left, font=\scriptsize] {$p_0=(0,0)$};
  \fill[red!72!black] (5.40,0) circle (2.2pt) node[below right, font=\scriptsize] {$p_1=(1,0)$};
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (1.350,3.550) ellipse (1.350 and 0.296);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (4.050,3.550) ellipse (1.350 and 0.296);
  \node[font=\scriptsize, anchor=west, text=black!80] at (5.52, 3.550) {$k=2$ ($P_{2}$)};
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (0.900,2.367) ellipse (0.900 and 0.148);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (2.700,2.367) ellipse (0.900 and 0.148);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (4.500,2.367) ellipse (0.900 and 0.148);
  \node[font=\scriptsize, anchor=west, text=black!80] at (5.52, 2.367) {$k=3$ ($P_{3}$)};
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (0.675,1.775) ellipse (0.675 and 0.089);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (2.025,1.775) ellipse (0.675 and 0.089);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (3.375,1.775) ellipse (0.675 and 0.089);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (4.725,1.775) ellipse (0.675 and 0.089);
  \node[font=\scriptsize, anchor=west, text=black!80] at (5.52, 1.775) {$k=4$ ($P_{4}$)};
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (0.540,1.420) ellipse (0.540 and 0.059);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (1.620,1.420) ellipse (0.540 and 0.059);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (2.700,1.420) ellipse (0.540 and 0.059);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (3.780,1.420) ellipse (0.540 and 0.059);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (4.860,1.420) ellipse (0.540 and 0.059);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (0.450,1.183) ellipse (0.450 and 0.042);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (1.350,1.183) ellipse (0.450 and 0.042);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (2.250,1.183) ellipse (0.450 and 0.042);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (3.150,1.183) ellipse (0.450 and 0.042);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (4.050,1.183) ellipse (0.450 and 0.042);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (4.950,1.183) ellipse (0.450 and 0.042);
  \node[font=\scriptsize, anchor=west, text=black!80] at (5.52, 1.183) {$k=6$ ($P_{6}$)};
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (0.386,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (1.157,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (1.929,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (2.700,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (3.471,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (4.243,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (5.014,1.014) ellipse (0.386 and 0.032);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (0.338,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (1.013,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (1.688,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (2.363,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (3.038,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (3.713,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (4.388,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=red!18!white, draw=red!65!black, line width=0.45pt] (5.062,0.887) ellipse (0.338 and 0.025);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (0.300,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (0.900,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (1.500,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (2.100,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (2.700,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (3.300,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (3.900,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (4.500,0.789) ellipse (0.300 and 0.020);
  \filldraw[fill=orange!18!white, draw=red!65!black, line width=0.45pt] (5.100,0.789) ellipse (0.300 and 0.020);
  \node[font=\scriptsize, anchor=west, text=red!72!black] at (5.52, 0.22) {$y_k=1/k\downarrow 0$};
  \node[font=\scriptsize, align=center, fill=white, fill opacity=0.96, text opacity=1, draw=red!55!black, rounded corners=1.5pt, inner sep=2.2pt] at (2.70, 4.36) {${\scriptstyle\sum} 1/N_k = \infty \;\Longrightarrow\; \textbf{Not Schottky}$};
\end{scope}
\begin{scope}[shift={(11.20,2.38)}]
  \node[font=\bfseries\small, anchor=west] at (-3.05, 2.82) {(b) Radial packing of $\mathcal{T}_2^{(L_k)}$ (Thm.~\ref{thm:binary_tree})};
  \draw[black!45, dashed, line width=0.45pt] (0,0) -- (2.620,0.000);
  \draw[black!45, dashed, line width=0.45pt] (0,0) -- (-2.620,0.000);
  \draw[black!25, densely dotted, line width=0.45pt] (0,0) -- (0.000,2.620);
  \draw[black!25, densely dotted, line width=0.45pt] (0,0) -- (-0.000,-2.620);
  \draw[black!18, dotted, line width=0.45pt] (0,0) -- (1.853,1.853);
  \draw[black!18, dotted, line width=0.45pt] (0,0) -- (-1.853,1.853);
  \draw[black!18, dotted, line width=0.45pt] (0,0) -- (-1.853,-1.853);
  \draw[black!18, dotted, line width=0.45pt] (0,0) -- (1.853,-1.853);
  \filldraw[fill=blue!18!white, draw=blue!55!black, line width=0.5pt] (0.0000,0.0000) circle (0.0846);
  \filldraw[fill=green!22!white, draw=green!48!black, line width=0.5pt] (0.0000,0.3383) circle (0.2538);
  \filldraw[fill=green!22!white, draw=green!48!black, line width=0.5pt] (0.0000,-0.3383) circle (0.2538);
  \filldraw[fill=teal!18!white, draw=teal!55!black, line width=0.5pt] (-0.6846,0.6846) circle (0.5135);
  \filldraw[fill=teal!18!white, draw=teal!55!black, line width=0.5pt] (0.6846,0.6846) circle (0.5135);
  \filldraw[fill=teal!18!white, draw=teal!55!black, line width=0.5pt] (0.6846,-0.6846) circle (0.5135);
  \filldraw[fill=teal!18!white, draw=teal!55!black, line width=0.5pt] (-0.6846,-0.6846) circle (0.5135);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (-1.7372,0.7196) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (-0.7196,1.7372) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (0.7196,1.7372) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (1.7372,0.7196) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (1.7372,-0.7196) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (0.7196,-1.7372) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (-0.7196,-1.7372) circle (0.5397);
  \filldraw[fill=orange!22!white, draw=orange!60!black, line width=0.5pt] (-1.7372,-0.7196) circle (0.5397);
  \node[font=\tiny\bfseries, text=blue!55!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.8pt] at (0.28, -0.02) {$v_0$};
  \node[font=\scriptsize, text=green!42!black, align=center] at (0, -2.72) {Exact radial packing when $\sum L_k/2^k = \infty$ (escapes to $\infty$)};
\end{scope}
\end{tikzpicture}
}
\caption{(a)~Parallel horizontal chains of $N_k = k$ pairwise tangent ellipses across $[0,1] \times \{1/k\}$ (Theorem~\ref{thm:chains}): every contact component is a finite path $P_k$, yet $\sum 1/N_k = \infty$ obstructs any sphere homeomorphism onto a Schottky set. (b)~First three layers ($L_1=L_2=L_3=1$ shown) of the exact radial sector circle packing of $\mathcal{T}_2^{(L_k)}$ in $\C$ (Theorem~\ref{thm:binary_tree}); the full packing escapes uniformly to $\infty$ whenever $\sum L_k/2^k = \infty$.}
\label{fig:chains_tree}
\end{figure}

\subsection{A non-Schottky topological gasket via \texorpdfstring{$\{7,3\}$}{\{7,3\}} hyperbolic incircles}\label{subsec:gasket}

\begin{proof}[Proof of Theorem~\ref{thm:gasket}]
\emph{Step 1: Explicit $\{7,3\}$ hyperbolic-incircle packing in $\D$.} In the Poincar\'e disk $(\D, \frac{2|dw|}{1-|w|^2})$, since $\frac{1}{2} + \frac{1}{3} + \frac{1}{7} < 1$, there exists a right-angled hyperbolic triangle $\tau_0$ with angles $(\frac{\pi}{2}, \frac{\pi}{7}, \frac{\pi}{3})$, vertex $\frac{\pi}{7}$ at $0$, leg $a$ opposite $\frac{\pi}{3}$ satisfying $\cosh a = \frac{1}{2\sin(\pi/7)} > 1$, and hypotenuse $c$ satisfying $\cosh c = \frac{\cot(\pi/7)}{\sqrt{3}} > \cosh a$. Reflecting $\tau_0$ about $0$ generates a regular hyperbolic heptagon $P_0$ of interior angles $2\pi/3$, inradius $a$, and circumradius $c$; its reflection group $\Gamma$ yields a locally finite tiling $\{P_v\}_{v \in V}$ of $\D$ whose dual graph is the $7$-regular simple planar triangulation $T_7 = (V,E,F)$. The open hyperbolic incircles $D_v := B_{\mathrm{hyp}}(g_v(0), a) \subset \inter(P_v)$ are Euclidean open round disks in $\D$ meeting $\partial P_v$ strictly at the $7$ edge midpoints. Hence $\overline{D_u} \cap \overline{D_v}$ is a singleton if and only if $u \sim v$ in $T_7$, and $\D = \bigcup_{v \in V} \overline{D_v} \cup \bigcup_{(u,v,w) \in F} \Delta_{uvw}$, where each $\Delta_{uvw}$ is an open curvilinear triangular interstice.

\smallskip
\noindent\emph{Step 2: Apollonian interstice fill and empty interior.} Inside each interstice $\Delta_{uvw}$, insert the classical Apollonian circle packing $\{D_\alpha\}_{\alpha \in A_{uvw}}$ obtained by recursively inscribing the Soddy circle tangent to the three bounding circles of every curvilinear sub-triangle. To verify that the residual set has empty interior, apply a M\"obius transformation carrying $\Delta_{uvw}$ onto the standard triangle $\Delta_0$ bounded by three mutually tangent circles of curvature~$1$. By Descartes' circle theorem, a curvilinear triangle with bounding curvatures $1 \le a \le b \le c$ receives an inscribed Soddy circle of curvature $d = a + b + c + 2\sqrt{ab + bc + ca} > c + 2$. If an open ball $B(\zeta_0, \delta) \subset \Delta_0$ missed all Apollonian disks, it would lie inside a nested chain of sub-triangles $\Delta_n$ with bounding curvatures $1 \le a_n \le b_n \le c_n$, $\diam(\Delta_n) \ge 2\delta$, and $c_n \to \infty$. Since the inward-curving circular arcs of $\Delta_n$ lie inside the convex hull of its three tangency points $p_{ab}, p_{ac}, p_{bc}$, we have $\diam(\Delta_n) \le 2/b_n + 2/c_n$, which tends to~$0$ whenever $b_n \to \infty$. Otherwise $a_n = a$ and $b_n = b$ are eventually constant, and every $\Delta_n$ is bounded by the same two tangent circles $A, B$ together with a sequence of tangent circles $C_n$ of curvature $c_n \to \infty$. Inverting the tangency point $p_{ab} \mapsto \infty$ sends $\partial A$ and $\partial B$ to two parallel lines and maps $\{C_n\}$ to a sequence of congruent disks marching to $\infty$ between them; pulling back to $\C$ forces $\Delta_n$ into arbitrarily small neighborhoods of $p_{ab}$, contradicting $\diam(\Delta_n) \ge 2\delta$.

\smallskip
\noindent\emph{Step 3: Quotient $\pi\colon \overline{\D} \to \Cbar$ and verification of gasket axioms.} Define $\pi(re^{i\theta}) := \frac{r}{1-r}e^{i\theta}$ for $0 \le r < 1$ and $\pi(e^{i\theta}) := \infty$. Then $\pi$ is continuous on $\overline{\D}$ and restricts to a homeomorphism $\D \xrightarrow{\sim} \C$. Set
\[
\mathcal{U}_{\mathrm{gasket}} \;:=\; \{\pi(D_v) : v \in V\} \;\cup\; \bigcup_{(u,v,w) \in F} \{\pi(D_\alpha) : \alpha \in A_{uvw}\}.
\]
Every $\overline{D_i} \subset \D$ is compact, so $\overline{U_i} = \pi(\overline{D_i}) \subset \C$. Pairwise disjoint open round disks satisfy (1) and (2) (three mutually touching circles at one point share a common tangent line, forcing two of their open disks onto the same side to overlap). For~(3), given $\varepsilon > 0$, choose $R > 0$ so $\diam_\chi(\{|z| \ge R\} \cup \{\infty\}) < \varepsilon$. The compact disk $\{|w| \le \frac{R}{R+1}\} \subset \D$ meets only finitely many tiles $P_v$ and interstices $\Delta_{uvw}$; on their compact union $M_R \subset \D$ the map $\pi|_{M_R}$ is uniformly continuous, while $\sum_{\alpha \in A_{uvw}} \Area(D_\alpha) \le \Area(\Delta_{uvw}) < \infty$. Hence only finitely many $U_i$ have $\diam_\chi(U_i) > \varepsilon$. Because $T_7$ is connected and every Apollonian disk is recursively tangent to the bounding disks of its interstice, the contact graph $G(\mathcal{U}_{\mathrm{gasket}})$ is connected; thus $S_{\mathrm{gasket}}$ is a topological gasket.

\smallskip
\noindent\emph{Step 4: VEL-hyperbolicity of $T_7$ and obstruction.} The subgraph $H = T_7 \subseteq G(\mathcal{U}_{\mathrm{gasket}})$ has accumulation set $K_H = \{\infty\}$ disjoint from every $\overline{U_v}$ ($v \in V(T_7)$). For every finite nonempty $A \subset V(T_7)$, since $T_7$ is $7$-regular and simple planar, Euler's bound $E_A \le 3|A| - 6$ ($|A| \ge 3$), together with $|\partial_E A| = 7$ for $|A| = 1$ and $|\partial_E A| \ge 12$ for $|A| = 2$, yields
\[
|\partial_E A| \;=\; 7|A| - 2E_A \;\ge\; |A| + 12 \;>\; |A| \quad (|A| \ge 3), \qquad |\partial_E A| \;>\; |A| \quad \text{for all finite } A \neq \emptyset.
\]
For any finitely supported $h\colon V(T_7) \to [0,1]$ with $h(v_0) > 0$, writing $A_t := \{v \in V(T_7) : h(v)^2 > t\}$ ($t \in [0,1)$), the discrete coarea formula and Cauchy--Schwarz give
\begin{align*}
\sum_{v \in V} h(v)^2 \;=\; \int_0^1 |A_t|\,dt &\;\le\; \int_0^1 |\partial_E A_t|\,dt \;=\; \sum_{\{u,v\} \in E(T_7)} |h(u)^2 - h(v)^2| \\
&\;\le\; \left(\sum_{\{u,v\} \in E(T_7)} (h(u) + h(v))^2\right)^{1/2} \left(\sum_{\{u,v\} \in E(T_7)} (h(u) - h(v))^2\right)^{1/2} \\
&\;\le\; \left(14\sum_{v \in V} h(v)^2\right)^{1/2} \left(\sum_{\{u,v\} \in E(T_7)} (h(u) - h(v))^2\right)^{1/2},
\end{align*}
using $(h(u)+h(v))^2 \le 2h(u)^2 + 2h(v)^2$ and $7$-regularity. Thus
\begin{equation}\label{eq:T7_coarea}
\sum_{\{u,v\} \in E(T_7)} (h(u) - h(v))^2 \;\ge\; \frac{1}{14}\sum_{v \in V} h(v)^2 \;\ge\; \frac{1}{14}\,h(v_0)^2.
\end{equation}

Now let $m\colon V(T_7) \to [0,\infty)$ be any admissible vertex weight for $\Gamma_{T_7}(v_0,\infty)$. If $m(v_0) \ge 1/4$, then $\|m\|_{\ell^2}^2 \ge 1/16 > 1/392$. Otherwise $m(v_0) < 1/4$; define $d_m(v)$ as the infimum of $\sum_{u \in \pi} m(u)$ over all finite simple paths $\pi$ in $T_7$ from $v_0$ to $v$, so $d_m(v_0) = m(v_0) < 1/4$ and $|d_m(u) - d_m(v)| \le \max(m(u), m(v))$ for every edge $\{u,v\}$. The sublevel set $B := \{v \in V(T_7) : d_m(v) < 3/4\}$ is finite: if $B$ were infinite, selecting a simple path $\pi_v$ from $v_0$ to each $v \in B$ of weight $< 3/4$ and applying K\"onig's lemma to the locally finite rooted tree of prefixes of $\{\pi_v : v \in B\}$ would yield an infinite simple path $\gamma = (x_0, x_1, \dots) \in \Gamma_{T_7}(v_0,\infty)$ with $\sum_{j=0}^k m(x_j) < 3/4$ for every $k$, hence $\sum_{j=0}^\infty m(x_j) \le 3/4 < 1$, contradicting admissibility. Putting $h(v) := \max(0, 1 - \frac{4}{3}d_m(v))$ (supported on finite $B$, with $h(v_0) > 2/3$ and $(h(u) - h(v))^2 \le \frac{16}{9}(m(u)^2 + m(v)^2)$), inequality~\eqref{eq:T7_coarea} gives
\[
\frac{2}{63} \;=\; \frac{1}{14}\left(\frac{2}{3}\right)^2 \;<\; \frac{1}{14}\,h(v_0)^2 \;\le\; \sum_{\{u,v\} \in E(T_7)} (h(u) - h(v))^2 \;\le\; \frac{16}{9}\cdot 7\sum_{v \in V(T_7)} m(v)^2 \;=\; \frac{112}{9}\|m\|_{\ell^2}^2,
\]
whence $\|m\|_{\ell^2}^2 > \frac{18}{63 \cdot 112} = \frac{1}{392}$. Therefore $\Mod_{\mathrm{VEL}}(\Gamma_{T_7}(v_0,\infty)) \ge \frac{1}{392} > 0$, so Theorem~\ref{thm:universal_obstructions}(b) implies that $S_{\mathrm{gasket}}$ is not topologically Schottky.
\end{proof}

An independent geometric proof of Theorem~\ref{thm:gasket} directly from the Rodin--Sullivan Ring Lemma and~\eqref{eq:T7_coarea} is recorded in Appendix~\ref{app:ring_lemma} (see Figure~\ref{fig:gasket_shells}(a)).

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, >=Latex]
\begin{scope}[shift={(3.0, 2.75)}]
  \node[font=\bfseries\small, anchor=center] at (0.0, 3.05) {(a) $\{7,3\}$ hyperbolic gasket (Thm.~\ref{thm:gasket})};
  \fill[black!4!white] (0,0) circle (2.600);
  \draw[black!22, line width=0.35pt] (0.7045,0.3393) -- (0.1740,0.7623) -- (-0.4875,0.6113) -- (-0.7819,0.0000) -- (-0.4875,-0.6113) -- (0.1740,-0.7623) -- (0.7045,-0.3393) -- cycle;
  \draw[black!22, line width=0.35pt] (0.7045,0.3393) -- (0.1740,0.7623) -- (0.3080,1.3495) -- (0.7426,1.5421) -- (1.1250,1.4107) -- (1.3382,1.0671) -- (1.2471,0.6006) -- cycle;
  \draw[black!22, line width=0.35pt] (0.3080,1.3495) -- (0.1740,0.7623) -- (-0.4875,0.6113) -- (-0.8630,1.0822) -- (-0.7426,1.5421) -- (-0.4015,1.7591) -- (0.0000,1.7116) -- cycle;
  \draw[black!22, line width=0.35pt] (-1.3382,1.0671) -- (-0.8630,1.0822) -- (-0.4875,0.6113) -- (-0.7819,-0.0000) -- (-1.3842,-0.0000) -- (-1.6687,0.3809) -- (-1.6257,0.7829) -- cycle;
  \draw[black!22, line width=0.35pt] (-1.6257,-0.7829) -- (-1.6687,-0.3809) -- (-1.3842,0.0000) -- (-0.7819,0.0000) -- (-0.4875,-0.6113) -- (-0.8630,-1.0822) -- (-1.3382,-1.0671) -- cycle;
  \draw[black!22, line width=0.35pt] (0.0000,-1.7116) -- (-0.4015,-1.7591) -- (-0.7426,-1.5421) -- (-0.8630,-1.0822) -- (-0.4875,-0.6113) -- (0.1740,-0.7623) -- (0.3080,-1.3495) -- cycle;
  \draw[black!22, line width=0.35pt] (1.2471,-0.6006) -- (1.3382,-1.0671) -- (1.1250,-1.4107) -- (0.7426,-1.5421) -- (0.3080,-1.3495) -- (0.1740,-0.7623) -- (0.7045,-0.3393) -- cycle;
  \draw[black!22, line width=0.35pt] (0.7045,0.3393) -- (1.2471,0.6006) -- (1.6687,0.3809) -- (1.8044,-0.0000) -- (1.6687,-0.3809) -- (1.2471,-0.6006) -- (0.7045,-0.3393) -- cycle;
  \filldraw[fill=red!28!white, draw=red!68!black, line width=0.45pt] (0.0000,0.0000) circle (0.6918);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (0.7619,0.9554) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (-0.2719,1.1914) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (-1.1010,0.5302) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (-1.1010,-0.5302) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (-0.2719,-1.1914) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (0.7619,-0.9554) circle (0.5302);
  \filldraw[fill=red!16!white, draw=red!62!black, line width=0.45pt] (1.2220,-0.0000) circle (0.5302);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (0.4007,1.7556) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.0196,1.7156) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.4457,1.3758) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.6224,0.7813) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.1227,1.4079) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-0.7056,1.8668) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-0.1743,1.9881) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.8007,-0.0000) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.8995,0.6123) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.6630,1.1033) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.8995,-0.6123) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.1227,-1.4079) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-1.6630,-1.1033) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-0.1743,-1.9881) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (-0.7056,-1.8668) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (0.4007,-1.7556) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.6224,-0.7813) circle (0.3477);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.4457,-1.3758) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.0196,-1.7156) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.9771,0.2725) circle (0.2725);
  \filldraw[fill=orange!14!white, draw=red!52!black, line width=0.45pt] (1.9771,-0.2725) circle (0.2725);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.3371,-1.0663) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.3371,-1.0663) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.2458,-0.6000) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.4012,1.7578) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.6673,0.3806) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.3077,-1.3481) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.7420,-1.5408) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.3077,1.3481) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.3371,1.0663) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.1242,-1.4097) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.6673,0.3806) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.8622,1.0811) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.1242,1.4097) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.1738,-0.7613) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.7036,-0.3388) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.0000,1.7102) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.0000,-1.7102) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.6245,-0.7823) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.1738,0.7613) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.6245,0.7823) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.3371,1.0663) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.7420,-1.5408) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.7420,1.5408) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.6673,-0.3806) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-1.3828,-0.0000) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.4869,0.6105) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.8030,-0.0000) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.4012,-1.7578) circle (0.0508);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.2458,0.6000) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (0.7036,0.3388) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.7809,0.0000) circle (0.0891);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.8622,-1.0811) circle (0.0702);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (1.6673,-0.3806) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.7420,1.5408) circle (0.0555);
  \filldraw[fill=blue!22!white, draw=blue!55!black, line width=0.32pt] (-0.4869,-0.6105) circle (0.0891);
  \draw[black!85, line width=1.1pt] (0,0) circle (2.600);
  \node[font=\tiny\bfseries, text=red!65!black] at (0,0) {$D_{v_0}$};
  \node[font=\scriptsize, text=black!80] at (0, -2.95) {$\partial\mathbb{D} \xrightarrow{\pi} \infty$ (VEL-hyperbolic: $\operatorname{Mod}_{\mathrm{VEL}} \ge 1/392$)};
\end{scope}
\begin{scope}[shift={(11.75, 2.75)}]
  \node[font=\bfseries\small, anchor=center] at (0.0, 3.05) {(b) Nested annular shells (Thm.~\ref{thm:universal_obstructions}(b))};
  \fill[teal!12!white, even odd rule] (0,0) circle (2.45) circle (1.55);
  \draw[teal!60!black, line width=0.55pt] (0,0) circle (2.45);
  \draw[teal!70!black, dashed, line width=0.6pt] (0,0) circle (1.55);
  \fill[teal!18!white, even odd rule] (0,0) circle (1.22) circle (0.76);
  \draw[teal!60!black, line width=0.55pt] (0,0) circle (1.22);
  \draw[teal!70!black, dashed, line width=0.6pt] (0,0) circle (0.76);
  \fill[teal!26!white, even odd rule] (0,0) circle (0.52) circle (0.32);
  \draw[teal!60!black, line width=0.55pt] (0,0) circle (0.52);
  \draw[teal!70!black, dashed, line width=0.6pt] (0,0) circle (0.32);
  \fill[red!65!black] (1.130,0.792) circle (1.4pt);
  \fill[red!65!black] (-1.689,0.975) circle (1.4pt);
  \fill[red!65!black] (-0.320,-0.554) circle (1.4pt);
  \fill[red!65!black] (0.868,-1.034) circle (1.4pt);
  \fill[red!65!black] (0.136,0.970) circle (1.4pt);
  \fill[red!65!black] (-0.191,-0.110) circle (1.4pt);
  \filldraw[fill=blue!18!white, draw=blue!60!black, line width=0.45pt] (1.921,0.624) circle (0.21);
  \filldraw[fill=blue!18!white, draw=blue!60!black, line width=0.45pt] (1.207,1.545) circle (0.20);
  \filldraw[fill=blue!18!white, draw=blue!60!black, line width=0.45pt] (0.179,2.042) circle (0.18);
  \filldraw[fill=blue!18!white, draw=blue!60!black, line width=0.45pt] (-0.901,1.695) circle (0.21);
  \filldraw[fill=orange!22!white, draw=orange!65!black, line width=0.55pt] (-2.12, -1.25) circle (0.85);
  \node[font=\tiny, text=orange!65!black, align=center] at (-2.12, -1.25) {large\\$r_v > a_1/2$};
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (2.6393,-0.4654) circle (0.2200);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (2.2257,-0.3924) circle (0.2000);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (1.8514,-0.3265) circle (0.1800);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (1.5166,-0.2674) circle (0.1600);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (1.2212,-0.2153) circle (0.1400);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (0.9651,-0.1702) circle (0.1200);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (0.7485,-0.1320) circle (0.1000);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (0.5712,-0.1007) circle (0.0800);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (0.4284,-0.0755) circle (0.0650);
  \filldraw[fill=green!22!white, draw=green!45!black, line width=0.48pt] (0.3102,-0.0547) circle (0.0550);
  \fill[red!75!black] (0,0) circle (2.1pt);
  \draw[-{Latex[length=1.8mm]}, red!75!black, line width=0.55pt] (-1.82, 1.88) -- (-0.08, 0.08);
  \node[font=\scriptsize\bfseries, text=red!75!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt, anchor=east] at (-1.80, 1.98) {$0=\tau_k(z_k)$};
  \node[font=\tiny\bfseries, text=red!65!black, anchor=west] at (1.22, 0.88) {$\widetilde{K}_k$};
  \node[font=\tiny\bfseries, text=green!38!black] at (2.75, -0.88) {path $\gamma$};
  \node[font=\tiny, text=teal!65!black] at (-0.18, 2.05) {$A_1^{(k)}$};
  \node[font=\tiny, text=teal!65!black] at (-0.18, 0.98) {$A_2^{(k)}$};
  \node[font=\scriptsize, text=blue!55!black] at (2.05, 2.38) {small $r_v \le a_1/2$};
  \node[font=\scriptsize, text=black!80] at (0, -2.95) {Disjoint shell supports $\implies \sum_v w_j^{(k)}(v)^2 \le 128$};
\end{scope}
\end{tikzpicture}
}
\caption{(a)~Exact Poincar\'e-disk realization of the $\{7,3\}$ regular hyperbolic heptagon tiling, hyperbolic incircles $D_v$ (red/orange), and first-generation Apollonian Soddy disks (blue); collapsing $\partial\D \to \infty$ produces the non-Schottky topological gasket of Theorem~\ref{thm:gasket}. (b)~Nested annular shells $A_j^{(k)} = \{a_j < |w| < b_j\}$ avoiding the countable accumulation set $\widetilde{K}_k$ in the proof of Theorem~\ref{thm:universal_obstructions}(b), with disjoint shell supports yielding $\sum_v w_j^{(k)}(v)^2 \le 128$.}
\label{fig:gasket_shells}
\end{figure}

\subsection{Companion obstruction: finite hexagonal cylinders}\label{subsec:hex_cylinders}

\begin{proof}[Proof of Proposition~\ref{prop:hex_cylinders}]
Explicitly, map the cylinder $(\R/n\Z) \times [-\frac{1}{2}, \frac{\sqrt{3}}{2}(L_n-1)+\frac{1}{2}]$ into $A_n = \{1+\frac{1}{2n+1} < |z| < 1+\frac{1}{2n}\}$ via
\[
(x, y) \;\longmapsto\; \left(1 + \frac{1}{2n+1} + \frac{y + \frac{1}{2}}{\frac{\sqrt{3}}{2}(L_n - 1) + 1}\cdot\frac{1}{2n(2n+1)}\right)e^{2\pi i x / W_n},
\]
where $W_n = n$ and $L_n = n^2 + 3$. Since the annuli $A_n$ are pairwise disjoint in $\{1 < |z| < 2\}$ with radial width $\frac{1}{2n(2n+1)} \to 0$ and each transformed disk has angular span $2\pi/n \to 0$, the family $\mathcal{U} = \{U_A, U_B\} \cup \bigcup_{n \ge 6} H_n$ satisfies (1)--(3) with finite contact components and maximum degree~$6$.

Consider the disjoint compact radial segments $E := [1,2]$ and $F := [-2,-1]$ in $\C$ (the boundary disks $U_A, U_B$ are not needed in this vertex-modulus proof and enter the dual conformal-modulus argument in Appendix~\ref{app:ring_lemma}). Each hexagonal cylinder $H_n$ contains $L_n = n^2 + 3$ vertex-disjoint circumferential cycles, each meeting both $E$ and $F$ and therefore containing a subchain in $\Gamma_{\mathrm{ch}}(E,F)$ of at most $\lceil W_n/2\rceil + 1 \le n$ vertices. For any admissible weight $m$ on $\Gamma_{\mathrm{ch}}(E,F)$, Cauchy--Schwarz on each cycle gives $\sum_{v \in H_n} m(v)^2 \ge L_n / n > n$. Summing over $n \ge 6$ yields $\Mod_V(\Gamma_{\mathrm{ch}}(E,F)) \ge \sum_{n=6}^\infty n = \infty$, contradicting Theorem~\ref{thm:universal_obstructions}(a).
\end{proof}

A dual conformal-modulus proof of Proposition~\ref{prop:hex_cylinders} via the Ring Lemma and cotangent formula is given in Appendix~\ref{app:ring_lemma}.

\section{Universal vertex-modulus obstructions for all Schottky sets}\label{sec:modulus}

Let $\mathcal{U} = \{U_i\}_{i \in I}$ be a collection of pairwise disjoint open Jordan regions in $\Cbar$ with contact graph $G = G(\mathcal{U})$.
\begin{itemize}[leftmargin=1.5em]
\item A \emph{contact chain} is a finite sequence $\gamma = (i_1, \dots, i_m)$ or infinite sequence $\gamma = (i_1, i_2, \dots)$ in $I$ with $\overline{U_{i_k}} \cap \overline{U_{i_{k+1}}} \neq \emptyset$ for all consecutive terms. For disjoint compact sets $E, F \subset \Cbar$, let $\Gamma_{\mathrm{ch}}(E,F)$ denote the family of finite contact chains with $\overline{U_{i_1}} \cap E \neq \emptyset$ and $\overline{U_{i_m}} \cap F \neq \emptyset$.
\item For any infinite connected subgraph $H = (V(H), E(H)) \subseteq G$ and base vertex $v_0 \in V(H)$, let $\Gamma_H(v_0, \infty)$ be the family of infinite simple paths $(v_0, v_1, v_2, \dots)$ in $H$ (with all $v_n$ pairwise distinct), and define the \emph{accumulation set} of $H$ by
\[
K_H \;:=\; \bigcap_{\substack{F \subset V(H) \\ F \text{ finite}}} \overline{\bigcup_{v \in V(H) \setminus F} U_v} \;\subset\; \Cbar,
\]
where $F$ ranges over all finite subsets of $V(H)$. Because $V(H)$ is infinite and $\Cbar$ is compact, $K_H$ is nonempty and compact.
\item For any family $\Gamma$ of chains or paths in $I$ (or $V(H)$), its \emph{combinatorial vertex $2$-modulus} (the reciprocal of He--Schramm's vertex extremal length \cite{HeSchramm1995a}) is
\[
\Mod_V(\Gamma) \;:=\; \inf\left\{\sum_i m(i)^2 \;\middle|\; m \ge 0,\; \sum_{i \in \setop(\gamma)} m(i) \ge 1 \text{ for all } \gamma \in \Gamma\right\}.
\]
We write $\Mod_{\mathrm{VEL}}(\Gamma_H(v_0,\infty)) := \Mod_V(\Gamma_H(v_0,\infty))$. An infinite connected graph $H$ is \emph{VEL-parabolic} if $\Mod_{\mathrm{VEL}}(\Gamma_H(v_0,\infty)) = 0$ (equivalently, there exists $m \in \ell^2(V(H))$ with $\sum_{v \in \gamma} m(v) = \infty$ for every $\gamma \in \Gamma_H(v_0,\infty)$; this property is independent of $v_0$), and \emph{VEL-hyperbolic} otherwise.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:universal_obstructions}]
Identify $\Cbar$ with the unit sphere $S^2 \subset \R^3$, on which $\chi(z,w) = \|z-w\|_{\R^3}$ and spherical area is denoted $\Area_{S^2}$. By Lemma~\ref{lem:comp_bij}, the images $B_i := f(U_i)$ are pairwise disjoint open spherical caps.

\smallskip
\noindent\emph{Proof of \textnormal{(a)}.} For any open spherical cap $B_i$ of geodesic radius $r_i \in (0,\pi)$:
\begin{itemize}[leftmargin=1.5em]
\item if $r_i \le \pi/2$, then $\diam_\chi(B_i) = 2\sin r_i$, while $\Area_{S^2}(B_i) = 2\pi(1-\cos r_i) = \frac{\pi\sin^2 r_i}{\cos^2(r_i/2)} \ge \pi\sin^2 r_i = \frac{\pi}{4}\diam_\chi(B_i)^2$;
\item if $r_i > \pi/2$, then $\diam_\chi(B_i) = 2$, while $\Area_{S^2}(B_i) = 2\pi(1-\cos r_i) > 2\pi > \pi = \frac{\pi}{4}\diam_\chi(B_i)^2$.
\end{itemize}
Summing over the pairwise disjoint caps $\{B_i\}_{i \in I}$ gives $\sum_{i \in I} \diam_\chi(B_i)^2 \le \frac{4}{\pi}\Area_{S^2}(S^2) = 16$. Put $d := \dist_\chi(f(E), f(F)) > 0$ and define $m(i) := \diam_\chi(B_i)/d$. Any chain $\gamma \in \Gamma_{\mathrm{ch}}(E,F)$ may be loop-erased to a simple subchain $\gamma' \in \Gamma_{\mathrm{ch}}(E,F)$ with $\setop(\gamma') \subseteq \setop(\gamma)$, and the triangle inequality yields $\sum_{i \in \setop(\gamma)} m(i) \ge \sum_{i \in \gamma'} \diam_\chi(B_i)/d \ge 1$. Hence $\Mod_V(\Gamma_{\mathrm{ch}}(E,F)) \le \sum_{i \in I} m(i)^2 \le 16/d^2$.

\smallskip
\noindent\emph{Proof of \textnormal{(b)}.} Set $K'_H := f(K_H)$ and $\Omega' := \Cbar \setminus K'_H$. Then $K'_H$ is a nonempty countable compact set, $\overline{B_v} \subset \Omega'$ for every $v \in V(H)$, and $\{B_v\}_{v \in V(H)}$ is locally finite in $\Omega'$ (for any $x \in \Omega'$, $f^{-1}(x) \notin K_H$ yields a finite subset $F \subset V(H)$ with $f^{-1}(x) \notin \overline{\bigcup_{v \notin F} U_v}$, providing a neighborhood of $x$ disjoint from $\overline{B_v}$ for all $v \in V(H) \setminus F$).

Fix $v_0 \in V(H)$ and $\varepsilon > 0$. Enumerate $K'_H = \{z_k\}_{k \in \mathcal{K}}$ ($\mathcal{K} = \{1,\dots,N_0\}$ or $\N$). Pick an interior point $c_0 \in B_{v_0}$. For each $k \in \mathcal{K}$, choose a M\"obius transformation $\tau_k \in \Aut(\Cbar)$ with $\tau_k(z_k) = 0$ and $\tau_k(c_0) = \infty$, and set $\widetilde{B}_v^{(k)} := \tau_k(B_v)$ and $\widetilde{K}_k := \tau_k(K'_H)$. Since $c_0 \in B_{v_0}$ and $B_v \cap B_{v_0} = \emptyset$ for all $v \neq v_0$, every $\widetilde{B}_v^{(k)}$ ($v \neq v_0$) is a bounded open Euclidean disk $B(c_v^{(k)}, r_v^{(k)}) \subset \C$ with $0 \notin \overline{\widetilde{B}_v^{(k)}}$, while $\tau_k(\overline{B_{v_0}}) \subset \Cbar \setminus B(0,\delta_k)$ for some $\delta_k > 0$.

Choose an integer $M_k \ge 1$ with $128/M_k < \varepsilon/2^k$, and construct $M_k$ nested open annuli $A_j^{(k)} := \{a_j < |w| < b_j\} \subset B(0,\delta_k)$ ($1 \le j \le M_k$) with $2a_j < b_j < 3a_j$ as follows:
\begin{itemize}[leftmargin=1.5em]
\item Pick $b_1 \in (0,\delta_k)$ and $a_1 \in (b_1/3, b_1/2)$ such that the circle $C(0,a_1) := \{|w| = a_1\}$ misses $\widetilde{K}_k$ (possible since $\{|w| : w \in \widetilde{K}_k\}$ is countable while $(b_1/3, b_1/2)$ is uncountable).
\item Given $a_j$ with $C(0,a_j) \cap \widetilde{K}_k = \emptyset$, the compact circle $C(0,a_j)$ lies in $\tau_k(\Omega')$. By local finiteness of $\{\widetilde{B}_v^{(k)}\}$ in $\tau_k(\Omega')$, the set $F_j^{(k)} := \{v \in V(H) \setminus \{v_0\} : \widetilde{B}_v^{(k)} \cap C(0,a_j) \neq \emptyset\}$ is finite, so $\rho_j := \min(\{a_j\} \cup \{\dist(0, \overline{\widetilde{B}_v^{(k)}}) : v \in F_j^{(k)}\}) > 0$. Pick $b_{j+1} \in (0,\rho_j)$ and $a_{j+1} \in (b_{j+1}/3, b_{j+1}/2)$ with $C(0,a_{j+1}) \cap \widetilde{K}_k = \emptyset$.
\end{itemize}

\emph{Disjoint shell supports.} No disk $\widetilde{B}_v^{(k)}$ ($v \neq v_0$) meets two distinct annuli $A_j^{(k)}$ and $A_{j'}^{(k)}$ ($j < j'$): since $b_{j'} < \rho_j \le a_j$, connectedness of $\widetilde{B}_v^{(k)}$ would force $\widetilde{B}_v^{(k)} \cap C(0,a_j) \neq \emptyset$, giving $v \in F_j^{(k)}$ and hence $\dist(0, \overline{\widetilde{B}_v^{(k)}}) \ge \rho_j > b_{j'}$, a contradiction.

\emph{Universal single-shell $\ell^2$-bound.} Set $w_j^{(k)}(v_0) := 0$ and, for $v \neq v_0$,
\[
w_j^{(k)}(v) \;:=\; \begin{cases} \min\!\left(1,\; \dfrac{2r_v^{(k)}}{a_j}\right) & \text{if } \widetilde{B}_v^{(k)} \cap A_j^{(k)} \neq \emptyset, \\[6pt] 0 & \text{otherwise.} \end{cases}
\]
We split the disks meeting $A_j^{(k)}$ into two classes:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Small disks \textnormal{($r_v^{(k)} \le a_j/2$)}.} Every $w \in \widetilde{B}_v^{(k)}$ satisfies $|w| < b_j + 2r_v^{(k)} < 4a_j$, so $\widetilde{B}_v^{(k)} \subset B(0,4a_j)$. By pairwise disjointness,
\[
\sum_{\text{small}} w_j^{(k)}(v)^2 \;=\; \frac{4}{\pi a_j^2}\sum_{\text{small}} \pi\bigl(r_v^{(k)}\bigr)^2 \;\le\; \frac{4}{\pi a_j^2}\cdot \pi(4a_j)^2 \;=\; 64.
\]
\item \emph{Large disks \textnormal{($r_v^{(k)} > a_j/2$)}.} Pick $q \in \widetilde{B}_v^{(k)} \cap A_j^{(k)}$ ($|q| < 3a_j$). Set $p_v := q$ if $|q - c_v^{(k)}| \le r_v^{(k)} - a_j/2$, and otherwise $p_v := c_v^{(k)} + \frac{r_v^{(k)} - a_j/2}{|q - c_v^{(k)}|}(q - c_v^{(k)})$. Then $|p_v - q| < a_j/2$ and $B(p_v, a_j/2) \subset \widetilde{B}_v^{(k)} \cap B(0,4a_j)$. Pairwise disjointness bounds the number of large disks by $(4a_j)^2 / (a_j/2)^2 = 64$, contributing at most $64$.
\end{itemize}
Therefore $\sum_{v \in V(H)} w_j^{(k)}(v)^2 \le 128$ (Figure~\ref{fig:gasket_shells}(b)). Defining $m^{(k)}(v) := \frac{1}{M_k}\sum_{j=1}^{M_k} w_j^{(k)}(v)$, disjointness of shell supports yields $\sum_{v \in V(H)} m^{(k)}(v)^2 \le 128/M_k < \varepsilon/2^k$.

\emph{Finite subcover and admissibility.} The open sets $W_k := \tau_k^{-1}(B(0, a_{M_k}^{(k)})) \ni z_k$ cover compact $K'_H$, so $K'_H \subset \bigcup_{k \in \mathcal{K}_0} W_k$ for a finite subset $\mathcal{K}_0 \subset \mathcal{K}$. Define $m(v) := \max_{k \in \mathcal{K}_0} m^{(k)}(v)$. Then
\[
\sum_{v \in V(H)} m(v)^2 \;\le\; \sum_{k \in \mathcal{K}_0} \sum_{v \in V(H)} m^{(k)}(v)^2 \;<\; \sum_{k=1}^\infty \frac{\varepsilon}{2^k} \;=\; \varepsilon.
\]
Now let $\gamma = (v_0, v_1, v_2, \dots) \in \Gamma_H(v_0,\infty)$ be any infinite simple path, and pick $q_n \in B_{v_n}$. Because all $v_n$ are distinct, every accumulation point of $(q_n)$ lies in $K'_H$, hence in $W_k$ for some $k \in \mathcal{K}_0$. Choose $N \ge 1$ with $q_N \in W_k$. Because $c_0 \in B_{v_0}$ is an interior point, the tangency point in $\overline{B_{v_1}} \cap \overline{B_{v_0}}$ avoids $c_0$, so its image under $\tau_k$ is a finite point of $\overline{\widetilde{B}_{v_1}^{(k)}} \cap \{|w| \ge \delta_k\}$. Thus the compact connected set $E := \bigcup_{n=1}^N \overline{\widetilde{B}_{v_n}^{(k)}} \subset \C$ meets both $\{|w| \ge \delta_k\}$ and $B(0, a_{M_k}^{(k)})$, so $\phi(w) := |w|$ maps $E$ onto an interval containing $[a_j, b_j]$ for every $1 \le j \le M_k$. Each $r \in (a_j, b_j)$ belongs to $\phi(\overline{\widetilde{B}_{v_n}^{(k)}})$ for some $1 \le n \le N$ with $\widetilde{B}_{v_n}^{(k)} \cap A_j^{(k)} \neq \emptyset$ (as $A_j^{(k)}$ is open), so subadditivity of one-dimensional Lebesgue measure gives
\[
a_j \;<\; b_j - a_j \;\le\; \sum_{\substack{1 \le n \le N \\ \widetilde{B}_{v_n}^{(k)} \cap A_j^{(k)} \neq \emptyset}} 2r_{v_n}^{(k)}.
\]
Either some summand has $r_{v_n}^{(k)} > a_j/2$ (giving $w_j^{(k)}(v_n) = 1$), or else $\sum_{n=1}^N w_j^{(k)}(v_n) = \sum 2r_{v_n}^{(k)}/a_j > 1$. In both cases $\sum_{v \in \gamma} w_j^{(k)}(v) \ge 1$ for every $1 \le j \le M_k$, whence $\sum_{v \in \gamma} m(v) \ge \sum_{v \in \gamma} m^{(k)}(v) \ge 1$. Since $\varepsilon > 0$ was arbitrary, $\Mod_{\mathrm{VEL}}(\Gamma_H(v_0,\infty)) = 0$.
\end{proof}

\section{Exact characterization for finitely-ended planar triangulations and gaskets}\label{sec:triangulations}

Let $\Sigma_m := \Cbar \setminus \{p_1, \dots, p_m\}$ ($1 \le m < \infty$) be the $m$-punctured sphere, and let $T = (V, E, F)$ be a locally finite simple triangulation of $\Sigma_m$ (allowing arbitrary unbounded vertex degrees and arbitrary separating $3$-cycles). A \emph{topological realization} of $T$ on $\Sigma_m$ is a collection $\{U_v\}_{v \in V}$ of pairwise disjoint open Jordan regions with $\overline{U_v} \subset \Sigma_m$ satisfying \textnormal{(1)--(2)}, contact graph $T$, and carrier $\bigcup_{v \in V} \overline{U_v} \cup \bigcup_{(u,v,w) \in F} \Delta_{uvw} = \Sigma_m$ (since this cover is locally finite in $\Sigma_m$ and $\{p_1,\dots,p_m\}$ is finite, $\{U_v\}$ is automatically a null family satisfying \textnormal{(3)}). Its \emph{standard Apollonian gasket realization} $S_{\mathrm{gasket}}$ fills every open curvilinear triangle $\Delta_{uvw}$ via a homeomorphism $\psi_{uvw}^{-1}\colon \overline{\Delta_0} \xrightarrow{\sim} \overline{\Delta_{uvw}}$ carrying the standard Apollonian packing on the unit-curvature curvilinear triangle $\Delta_0$ (as in Section~\ref{subsec:gasket}).

For a finite subset $V_0 \subset V(T)$ and an end $p_j$ of $\Sigma_m$, let $\Gamma_T(V_0, p_j)$ denote the family of infinite simple paths in $T$ starting in $V_0$ and converging to $p_j$. We begin with two elementary lemmas handling arbitrary unbounded vertex degrees and nested separating $3$-cycles.

\begin{lemma}[Radial-ray hyperbolicity for arbitrary degrees]\label{lem:radial_ray}
Let $T$ be a locally finite simple triangulation of $\Sigma_m$, and let $\{B_v\}_{v \in V}$ be a univalent circle packing of $T$ whose carrier is a circle domain $\Omega = \Cbar \setminus (K_1 \cup \cdots \cup K_m)$, where each complementary component $K_j$ corresponds to the end $p_j$ and is either a single point or a closed round disk. If $K_j$ is a non-degenerate closed round disk, then there exists a finite set $V_0 \subset V(T)$ such that $\Mod_{\mathrm{VEL}}(\Gamma_T(V_0, p_j)) > 0$; in particular, $T$ is VEL-hyperbolic.
\end{lemma}

\begin{proof}
Normalize by a M\"obius transformation so that $K_j = \overline{\D}$ and $\infty \in \Omega$. Set $\delta := 1$ if $m = 1$, and $\delta := \min\bigl(1, \dist(\overline{\D}, \bigcup_{i \neq j} K_i)\bigr) > 0$ if $m \ge 2$, so the open collar $\{1 < |z| < 1+\delta\}$ lies in $\Omega$ and the circle $C_{\delta/2} := \{|z| = 1 + \delta/2\} \subset \Omega$. By compactness of $C_{\delta/2}$ and local finiteness of $\{\overline{B_v}\}_{v \in V} \cup \{\overline{\Delta'_{uvw}}\}_{(u,v,w) \in F}$ in $\Omega$, the set
\[
V_0 \;:=\; \bigl\{v \in V : \overline{B_v} \cap C_{\delta/2} \neq \emptyset\bigr\} \;\cup\; \bigcup_{\overline{\Delta'_{uvw}} \cap C_{\delta/2} \neq \emptyset} \{u,v,w\}
\]
is finite, with $r_* := \inf_{v \in V_0} \dist(0, \overline{B_v}) > 1$. Put $W := \{v \in V \setminus V_0 : B_v \subset \{1 < |z| < 1 + \delta/2\}\}$. Because there are only countably many tangency points and countably many circles $\partial B_v$ (each with at most two radial tangent directions), the set $\Theta_0 \subset [0,2\pi)$ of angles $\theta$ for which the radial segment $\gamma_\theta := \{r e^{i\theta} : 1 < r < 1 + \delta/2\} \subset \Omega$ avoids all tangency points and meets every $\partial B_v$ transversely has full Lebesgue measure~$2\pi$.

For each $\theta \in \Theta_0$, parameterizing $\gamma_\theta$ inward from $r = 1+\delta/2$ down to $1^+$, every compact subinterval $[r_1, 1+\delta/2]$ meets only finitely many disks and interstices transversely. At $r = 1+\delta/2$, the initial point lies either in some $\overline{B_v}$ ($v \in V_0$) or inside an interstice $\Delta'_{uvw}$ with $u,v,w \in V_0$ (so the first disk entered inward lies in $V_0$). Whenever $\gamma_\theta$ crosses an interstice $\Delta'_{uvw} \subset \Omega$, it enters and exits transversely across two of its three mutually tangent bounding circles. Deleting consecutive repeats yields a locally finite infinite walk in $T$ starting in $V_0$ and escaping to $p_j$ ($r \to 1^+$). Since $\gamma_\theta$ avoids $V_0$ for $1 < r < r_*$, the walk has a last visit to $V_0$; loop-erasing its tail produces an infinite simple path $P_\theta \in \Gamma_T(V_0, p_j)$ whose vertices beyond $V_0$ all satisfy $v \notin V_0$ and $B_v \cap \gamma_\theta \neq \emptyset$, hence $B_v \subset \{1 < |z| < 1+\delta/2\}$ (as $B_v$ is connected and misses $C_{\delta/2}$), i.e., $v \in W$. Every $v \in W$ has angular shadow $I_v := \{\theta \in [0,2\pi) : \overline{B_v} \cap \gamma_\theta \neq \emptyset\}$ of measure $|I_v| = 2\arcsin(r_v/|z_v|) \le \pi r_v / |z_v| < \pi r_v$. For any $m \in \ell^2(V)$ with $m \ge 0$, Tonelli's theorem and Cauchy--Schwarz yield
\[
\int_{\Theta_0}\left(\sum_{v \in P_\theta \cap W} m(v)\right)d\theta \;\le\; \sum_{v \in W} m(v)\,|I_v| \;\le\; \pi\|m\|_{\ell^2}\left(\frac{1}{\pi}\Area\bigl(\{1 < |z| < 1+\delta/2\}\bigr)\right)^{1/2} \;<\; \infty.
\]
Hence $\sum_{v \in P_\theta} m(v) < \infty$ for almost every $\theta \in [0,2\pi)$, so $\Mod_{\mathrm{VEL}}(\Gamma_T(V_0, p_j)) > 0$. Prepending a finite simple path in $T$ from any fixed base vertex $v_0 \in V(T)$ to the start of $P_\theta$ and loop-erasing produces an infinite simple path in $\Gamma_T(v_0,\infty)$ with finite $m$-sum; since $m \in \ell^2(V)$ was arbitrary, $T$ is VEL-hyperbolic.
\end{proof}

\begin{lemma}[Heron area-decay for nested separating $3$-cycles]\label{lem:heron_decay}
Let $\Delta \subset \C$ be a bounded open curvilinear triangle bounded by three mutually tangent circles, and let $B_1, B_2, B_3 \subset \Delta$ be three pairwise tangent open Euclidean disks of radii $r_1 \ge r_2 \ge r_3 > 0$ enclosing an inner open curvilinear triangle $\Delta' \subset \Delta$. Then
\[
\Area(\Delta') \;\le\; \frac{\sqrt{3}}{\sqrt{3} + 2\pi}\,\Area(\Delta) \;<\; \frac{1}{4}\,\Area(\Delta), \qquad \diam(\Delta')^2 \;\le\; \frac{2}{\pi}\,\Area(\Delta).
\]
\end{lemma}

\begin{proof}
The inner interstice $\Delta'$ lies inside the Euclidean triangle $\tau$ formed by the centers of $B_1, B_2, B_3$ (with side lengths $r_1+r_2, r_2+r_3, r_3+r_1$). By Heron's formula,
\[
\Area(\tau)^2 \;=\; r_1 r_2 r_3 (r_1 + r_2 + r_3) \;\le\; 3r_1^2 r_2^2 \;\le\; \frac{3}{4}(r_1^2 + r_2^2 + r_3^2)^2,
\]
so $\Area(\Delta') \le \Area(\tau) \le \frac{\sqrt{3}}{2\pi}\Area(B_1 \cup B_2 \cup B_3)$. Disjointness of $\Delta'$ and $B_1 \cup B_2 \cup B_3$ inside $\Delta$ gives $\Area(\Delta) \ge (1 + \frac{2\pi}{\sqrt{3}})\Area(\Delta')$, and $\frac{\sqrt{3}}{\sqrt{3}+2\pi} < \frac{1}{4}$ holds because $3\sqrt{3} < 2\pi$ ($27 < 4\pi^2$). Moreover, $\diam(\Delta') \le r_1 + r_2$, so $\diam(\Delta')^2 \le 2(r_1^2 + r_2^2) \le \frac{2}{\pi}\Area(\Delta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finitely_ended}]
\emph{Necessity \textnormal{($\Rightarrow$)}.} If $f\colon \Cbar \to \Cbar$ maps $S$ (or $S_{\mathrm{gasket}}$) onto a Schottky set, then $T$ is an infinite connected subgraph of the contact graph with countable accumulation set $K_T = \{p_1, \dots, p_m\}$ disjoint from every $\overline{U_v}$ ($v \in V(T)$). By Theorem~\ref{thm:universal_obstructions}(b), $T$ is VEL-parabolic.

\smallskip
\noindent\emph{Sufficiency \textnormal{($\Leftarrow$)}.} Assume $T$ is VEL-parabolic. Observe first that any ordered triple of distinct points $(p_{uv}, p_{vw}, p_{wu})$ on $\Cbar$ uniquely determines a triple of mutually tangent open round disks $(B_u, B_v, B_w)$ with those tangency points (inverting $p_{uv} \mapsto \infty$ sends $\partial B_u$ and $\partial B_v$ to parallel lines perpendicular to $[p_{vw}, p_{wu}]$, uniquely fixing $B_w$ and the two half-planes $B_u, B_v$), together with two complementary open curvilinear triangular interstices $\Delta^+, \Delta^-$. When two univalent circle packings sharing a separating $3$-cycle $C = (u,v,w)$ are both oriented consistently with the ambient surface $\Sigma_m$, their induced cyclic orders on $(p_{uv}, p_{vw}, p_{wu})$ viewed from their respective sides of $C$ are opposite; consequently, the unique orientation-preserving M\"obius transformation matching the three tangency points automatically carries the second piece into the opposite interstice $\Delta^-$ while preserving the oriented cyclic order of $T$ across $C$.

We prove by strong induction on $m \ge 1$ that $T$ admits an orientation-preserving univalent circle packing $\{B_v\}_{v \in V}$ with carrier $\Cbar \setminus \{q_1, \dots, q_m\}$ ($m$ distinct points).

\begin{enumerate}[label=\normalfont\emph{Step \arabic*:},leftmargin=1.8em]
\item \emph{Ordered separating $3$-cycle reduction.}
\begin{itemize}[leftmargin=1.2em]
\item \emph{End-splitting $3$-cycles ($m \ge 2$).} If $T$ contains a separating $3$-cycle $C = (u,v,w)$ separating the $m$ ends into $m_1 \ge 1$ and $m_2 \ge 1$ ends ($m_1 + m_2 = m$), cap $C$ on each side with a single triangular face $\tau_C$ to form locally finite simple triangulations $\widehat{T}_1$ of $\Sigma_{m_1}$ and $\widehat{T}_2$ of $\Sigma_{m_2}$. Every infinite simple path in $\widehat{T}_1$ or $\widehat{T}_2$ is an infinite simple path in $T$, so both are VEL-parabolic. By the induction hypothesis, $\widehat{T}_1$ and $\widehat{T}_2$ admit univalent circle packings with $m_1$ and $m_2$ point ends, which glue along $C$ into the opposite interstice to yield a univalent circle packing of $T$ with $m$ point ends.
\item \emph{No end-splitting $3$-cycles.} Suppose henceforth that every separating $3$-cycle $C$ bounds a unique finite complementary subtriangulation $\inter_{\mathrm{fin}}(C)$ (containing $0$ ends) on one side and all $m$ ends on the other.
  \begin{itemize}
  \item If $m = 1$ and $T$ admits an infinite strictly ascending chain $\inter_{\mathrm{fin}}(C_1) \subsetneq \inter_{\mathrm{fin}}(C_2) \subsetneq \cdots$, local finiteness and finite vertex degrees imply that only finitely many $3$-cycles meet each finite region $\overline{\inter_{\mathrm{fin}}(C_j)}$. Extracting a pairwise vertex-disjoint subsequence $C'_1, C'_2, \dots$ whose finite interiors exhaust $T$ (by connectedness of $T$, any finite path from a vertex of $\inter_{\mathrm{fin}}(C'_1)$ to a vertex outside $\bigcup_j \inter_{\mathrm{fin}}(C'_j)$ would have to cross infinitely many pairwise disjoint $3$-cycles $C'_j$, which is impossible), pack $\overline{\inter_{\mathrm{fin}}(C'_1)}$ and each finite annular slab between $C'_j$ and $C'_{j+1}$ by the Koebe--Andreev--Thurston theorem \cite{Koebe1936,Andreev1970,Thurston1980} (capping $C'_j, C'_{j+1}$ with dummy faces), normalize the complementary triangle $\Delta_1 \subset \C$ of $C'_1$ containing $p_1$ to be bounded, and glue sequentially into the nested open interstices $\Delta_1 \supset \Delta_2 \supset \cdots$. By Lemma~\ref{lem:heron_decay}, $\Area(\Delta_j) < 4^{-(j-1)}\Area(\Delta_1) \to 0$ and $\diam(\Delta_j) \to 0$, so $\bigcap_{j=1}^\infty \overline{\Delta_j} = \{q_1\}$ is automatically a single point.
  \item If $m \ge 2$, no such strictly ascending chain can exist: choosing pairwise disjoint open disk neighborhoods $N_1, \dots, N_m \subset \Cbar$ of $p_1, \dots, p_m$ disjoint from $\overline{\inter_{\mathrm{fin}}(C_1)}$, local finiteness and finite vertex degrees imply that all but finitely many $3$-cycles lie wholly inside $\bigcup_{k=1}^m N_k$; hence for large $j$ the connected $3$-cycle $C_j$ lies in a single disk $N_{k_0}$, so its $0$-end side $\inter_{\mathrm{fin}}(C_j)$ lies in $N_{k_0}$ (the opposite side contains the remaining $m-1 \ge 1$ ends), contradicting $\inter_{\mathrm{fin}}(C_1) \subset \inter_{\mathrm{fin}}(C_j)$.
  \end{itemize}
\item \emph{Laminar maximal finite-interior $3$-cycles.} In every remaining case, every finite-interior separating $3$-cycle lies inside an inclusion-maximal one. Because edges of a planar triangulation cannot cross, distinct elements of the family $\mathcal{C}_{\max}$ of maximal finite-interior separating $3$-cycles have pairwise disjoint finite interiors. Collapsing each $C \in \mathcal{C}_{\max}$ to a single triangular face $\tau_C$ produces a locally finite simple triangulation $T'$ of $\Sigma_m$ that remains VEL-parabolic and has no separating $3$-cycles.
\end{itemize}

\item \emph{He--Schramm circle-domain packing and reinsertion.} By He--Schramm \cite[Theorems~0.3 and~0.4]{HeSchramm1993} (reflecting once globally if necessary so that the orientation matches $\Sigma_m$), $T'$ admits an orientation-preserving univalent circle packing $\{B_v\}_{v \in V(T')}$ whose carrier is a circle domain $\Omega = \Cbar \setminus (K_1 \cup \cdots \cup K_m)$, where each $K_k$ is a single point $\{q_k\}$ or a closed round disk. By Lemma~\ref{lem:radial_ray}, VEL-parabolicity of $T'$ excludes every non-degenerate closed disk $K_k$, so $K_k = \{q_k\}$ for all $1 \le k \le m$. For each $C = (u,v,w) \in \mathcal{C}_{\max}$, pack the finite triangulation $\overline{\inter_{\mathrm{fin}}(C)}$ orientation-preservingly via Koebe--Andreev--Thurston and glue it uniquely by a M\"obius map into the open interstice $\Delta'_{uvw}$ of $\{B_v\}_{v \in V(T')}$. As $(u,v,w) \to p_k$, the disks $B_u, B_v, B_w$ shrink toward $q_k$ and eventually lie inside a small spherical cap around $q_k$ disjoint from a fixed reference disk $B_{v_0}$; hence the interstice $\Delta'_{uvw}$ avoiding $B_{v_0}$ lies inside that cap and satisfies $\diam_\chi(\Delta'_{uvw}) \to 0$, so the reinserted disks accumulate cleanly at $\{q_1, \dots, q_m\}$, producing a univalent circle packing $\{B_v\}_{v \in V}$ of $T$ with carrier $\Cbar \setminus \{q_1, \dots, q_m\}$.

\item \emph{Global sphere homeomorphism.} Post-composing with a reflection if necessary so that orientations match, map each tangency point $p_{uv} \mapsto p'_{uv}$. For each face $(u,v,w) \in F$: in the standard Apollonian gasket case, set $f|_{\overline{\Delta_{uvw}}} := M_{uvw} \circ \psi_{uvw}$, where $M_{uvw}\colon \overline{\Delta_0} \xrightarrow{\sim} \overline{\Delta'_{uvw}}$ is the unique M\"obius or anti-M\"obius map matching the three tangency vertices and sending $\Delta_0$ onto $\Delta'_{uvw}$ (carrying the standard Apollonian disks onto the round Apollonian disks in $\Delta'_{uvw}$); in the raw triangulation case, first extend homeomorphically along each open boundary arc of $\partial U_v$ between consecutive tangencies and then extend across each $\overline{\Delta_{uvw}}$ by the Sch\"onflies theorem. In both cases, extending the resulting boundary homeomorphism $\partial U_v \xrightarrow{\sim} \partial B_v$ to $\overline{U_v} \xrightarrow{\sim} \overline{B_v}$ via Sch\"onflies agrees on every shared boundary arc. Since $\{\overline{U_v}, \overline{\Delta_{uvw}}\}$ is a locally finite closed cover of $\Sigma_m$, the pasting lemma yields a homeomorphism $f\colon \Sigma_m \xrightarrow{\sim} \Cbar \setminus \{q_1, \dots, q_m\}$, which extends uniquely via $f(p_k) := q_k$ (matching the $m$-point end compactifications) to a homeomorphism of $\Cbar$ carrying $S$ (respectively, $S_{\mathrm{gasket}}$) onto a Schottky set. \qedhere
\end{enumerate}
\end{proof}

\section{Countable-compact versus Cantor end-space dichotomy}\label{sec:dichotomy}

\subsection{Universal countable-compact obstruction}\label{subsec:countable_K}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}\textnormal{(a)}]
\emph{Step 1: Isolated-point normalization.} By the Baire category theorem, every nonempty countable compact Hausdorff space $K$ contains an isolated point $p_0 \in K$ (otherwise $K$ would be nonempty and perfect, hence uncountable). Applying a M\"obius transformation sending $p_0 \mapsto \infty$, we write $K = K_0 \cup \{\infty\}$ with $K_0 := K \setminus \{\infty\} \subset \C$ compact. If $K_0 = \emptyset$, Theorem~\ref{thm:gasket} already proves the claim with $\deg_{T_7} \equiv 7$. Assume $K_0 \neq \emptyset$, and choose a dyadic scale $L = 2^m$ ($m \in \Z$) with $K_0 \subset (-L/4, L/4)^2$.

\smallskip
\noindent\emph{Step 2: Unified bounded-degree simple triangulation $T_K$ of $\Cbar \setminus K$ \textnormal{($\deg \le 17$)}.}
\begin{itemize}[leftmargin=1.5em]
\item \emph{Inner Whitney triangulation $T_{\mathrm{in}}$ of $[-L,L]^2 \setminus K_0$.} Let $\mathcal{W}$ be a standard Whitney dyadic square decomposition of $\C \setminus K_0$ \cite[Ch.~VI, Theorem~1]{Stein1970}: pairwise interior-disjoint closed dyadic squares $Q$ covering $\C \setminus K_0$ with $\diam(Q) \le \dist(Q, K_0) \le 4\diam(Q)$ and adjacent side-length ratios in $\{1/2, 1, 2\}$. For any $Q \in \mathcal{W}$ meeting the open square $(-L,L)^2$, picking $z \in Q \cap (-L,L)^2$ and $p \in K_0 \subset (-L/4, L/4)^2$ yields $\sqrt{2}\,\ell(Q) = \diam(Q) \le \dist(Q, K_0) \le |z - p| < \frac{5\sqrt{2}}{4}L$, so $\ell(Q) < \frac{5}{4}L$; since $\ell(Q)$ and $L = 2^m$ are powers of~$2$, we have $\ell(Q) \le L$. Because $[-L,L]^2$ is the union of four dyadic squares of side~$L$, no square $Q \in \mathcal{W}$ crosses $\partial([-L,L]^2)$, and the subfamily $\mathcal{W}_{\mathrm{in}} := \{Q \in \mathcal{W} : Q \cap (-L,L)^2 \neq \emptyset\}$ partitions $[-L,L]^2 \setminus K_0$ exactly.

For every $Q \in \mathcal{W}_{\mathrm{in}}$ meeting $\partial([-L,L]^2)$ and $z \in Q \cap \partial([-L,L]^2)$, we have $\frac{3}{4}L \le \dist(z, K_0) \le \dist(Q, K_0) + \diam(Q) \le 5\sqrt{2}\,\ell(Q)$, so $\ell(Q) \ge \frac{3}{20\sqrt{2}}L > L/10$, hence $\ell(Q) \in \{L/8, L/4, L/2, L\}$. Since each boundary segment on $\partial([-L,L]^2)$ belongs to a single square of $\mathcal{W}_{\mathrm{in}}$ (no hanging midpoints on $\partial([-L,L]^2)$) and the perimeter is $8L$, the boundary $\partial([-L,L]^2)$ is a simple cycle of $M$ vertices $u_0, u_1, \dots, u_{M-1}$ with $8 \le M \le 64$. Subdivide every $Q \in \mathcal{W}_{\mathrm{in}}$ by inserting its center $c_Q$ and connecting $c_Q$ to its four corners and to any hanging midpoint on an interior edge shared with two half-size squares of $\mathcal{W}_{\mathrm{in}}$ (at most one per edge). This yields a locally finite simple triangulation $T_{\mathrm{in}}$ of $[-L,L]^2 \setminus K_0$ with exact accumulation set $K_0$, interior degrees $\deg_{T_{\mathrm{in}}}(v) \le 8$, and boundary degrees $\deg_{T_{\mathrm{in}}}(u_r) \le 5$ (at most two boundary edges, one interior grid edge, and two center edges).

\item \emph{Outer $T_7$ triangulation $T_{\mathrm{out}}$ on $\C \setminus (-2L,2L)^2$.} In the geodesic center-triangulation $T_7$ of the $\{7,3\}$ hyperbolic packing in $\D$ (Section~\ref{subsec:gasket}), the root $v_0$ sits at $0$ and its $7$ neighbors $w_1, \dots, w_7$ lie at hyperbolic distance $2a$ from $0$ (Euclidean radius $\tanh(a) \in (0,1)$). Their $7$ hyperbolic geodesic edges bound a regular hyperbolic heptagon $H_0 \subset \D$ strictly star-shaped about~$0$, whose boundary $\partial H_0 = \{\rho(\theta)e^{i\theta} : \theta \in [0,2\pi)\}$ has continuous $2\pi/7$-periodic polar radius $0 < \rho_{\min} \le \rho(\theta) \le \tanh(a) < 1$. Letting $s(\theta) := \frac{2L}{\max(|\cos\theta|, |\sin\theta|)}$ be the polar radius of $\partial([-2L,2L]^2)$, define the radial homeomorphism
\[
\Phi\colon \D \setminus \inter(H_0) \xrightarrow{\;\sim\;} \C \setminus (-2L,2L)^2, \qquad \Phi(re^{i\theta}) \;:=\; s(\theta)\,\frac{1 - \rho(\theta)}{1 - r}\,e^{i\theta} \quad (\rho(\theta) \le r < 1).
\]
Then $\Phi$ maps $\partial H_0$ homeomorphically onto $\partial([-2L,2L]^2)$ and sends $\partial\D$ continuously to $\infty$, yielding a locally finite simple triangulation $T_{\mathrm{out}} := \Phi(T_7 \setminus \{v_0\})$ of $\C \setminus (-2L,2L)^2$ with exact accumulation set $\{\infty\}$, interior degrees~$7$, and boundary degrees $\deg_{T_{\mathrm{out}}}(w_j) = 6$.

\item \emph{Conforming collar on $[-2L,2L]^2 \setminus (-L,L)^2$.} Partition the $M$ cyclically ordered inner vertices $u_0, \dots, u_{M-1}$ ($8 \le M \le 64$) into $7$ consecutive nonempty blocks of sizes $b_1, \dots, b_7 \ge 1$ with $\sum_{j=1}^7 b_j = M$ and $\max_j b_j = \lceil M/7 \rceil \le 10$ (so $1 \le b_j \le M - 6 < M$). Inside the open annulus $(-2L,2L)^2 \setminus [-L,L]^2$, join each outer vertex $w_j$ by pairwise interior-disjoint simple arcs to all $b_j$ vertices of the $j$-th block plus the first vertex $u_{s_{j+1}}$ of block $j+1$ (indices modulo~$7$), forming $b_j$ inner-base triangles and one outer-base triangle $(w_j, w_{j+1}, u_{s_{j+1}})$---in total $M + 7$ triangles with no parallel edges and no loops. Gluing $T_{\mathrm{in}}$, the collar, and $T_{\mathrm{out}}$ produces a unified locally finite simple triangulation $T_K$ (Figure~\ref{fig:dichotomy}(a)) of $\Cbar \setminus K$ with exact accumulation set $K$ and uniform degree bound
\[
\sup_{v \in V(T_K)} \deg_{T_K}(v) \;\le\; \max\bigl(8,\; 7,\; 5+2,\; 6 + (10+1)\bigr) \;=\; 17.
\]
\end{itemize}

\smallskip
\noindent\emph{Step 3: Medial-triangle corner-star realization and Apollonian gasket.} Identify each triangle $\tau = (x,y,z) \in F(T_K)$ homeomorphically with a Euclidean triangle having edge midpoints $m_{xy}, m_{yz}, m_{zx}$, and remove its open central medial triangle $\Delta_\tau := \inter(\conv(m_{xy}, m_{yz}, m_{zx}))$, leaving three closed corner sub-triangles $\tau_x, \tau_y, \tau_z$. For each $v \in V(T_K)$, set $U_v := \inter\bigl(\bigcup_{\tau \ni v} \tau_v\bigr)$. Then $\mathcal{U}_K = \{U_v\}_{v \in V(T_K)}$ consists of pairwise disjoint open Jordan regions in $\Cbar \setminus K$ with $\overline{U_u} \cap \overline{U_v} = \{m_{uv}\}$ iff $u \sim v$ in $T_K$ (condition~(1)), no triple tangencies (condition~(2), separated by $\Delta_\tau$), and $\diam_\chi(U_v) \to 0$ both toward $K_0$ (by the Whitney diameter bound) and toward $\infty$ (condition~(3)), with exact accumulation set~$K$. Pulling back the canonical Apollonian circle packing onto every $\overline{\Delta_\tau}$ produces the topological gasket $S_{K,\mathrm{gasket}}$ containing $\mathcal{U}_K$ as a primary triangulating subfamily (which remains a null family since $\diam_\chi(\Delta_\tau) \to 0$ toward $K$, while the filled Apollonian disks also accumulate on every non-contact point of each $\partial U_v$).

\smallskip
\noindent\emph{Step 4: Obstruction.} The subgraph $H := T_7 \setminus \{v_0\} \subseteq G(\mathcal{U}_K) \subseteq G(\mathcal{U}_{K,\mathrm{gasket}})$ is infinite, connected, and has exact accumulation set $K_H = \{\infty\}$ disjoint from every $\overline{U_v}$. Moreover, $H$ is VEL-hyperbolic: if there existed $m \in \ell^2(V(H))$ with $\sum_{v \in \gamma} m(v) = \infty$ for every $\gamma \in \Gamma_H(w_1,\infty)$, extending by $m(v_0) := 0$ would give $\sum_{v \in \gamma} m(v) = \infty$ for every $\gamma \in \Gamma_{T_7}(w_1,\infty)$ (any simple path visiting $v_0$ does so once, and its tail in $H$ differs in finitely many vertices from a path in $\Gamma_H(w_1,\infty)$), contradicting the VEL-hyperbolicity of $T_7$ proved in Section~\ref{subsec:gasket}. By Theorem~\ref{thm:universal_obstructions}(b), neither $S_K$ nor $S_{K,\mathrm{gasket}}$ is topologically Schottky.
\end{proof}

\subsection{Explicit Cantor-ended realizations of VEL-hyperbolic graphs}\label{subsec:cantor}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}\textnormal{(b)}]
\emph{Part \textnormal{(i)}: Binary tree $\mathcal{T}_2$ accumulating on a Cantor set.} Index $V(\mathcal{T}_2) = \bigcup_{n=0}^\infty \{-1,+1\}^n$. Set $B_\emptyset := B((0,0), 1)$, and inductively define $r_{v\sigma} := 10^{-(n+1)}$ and $c_{v\sigma} := c_v + (r_v + r_{v\sigma})(\frac{\sqrt{3}}{2}, \frac{\sigma}{2})$ for $|v| = n$ and $\sigma \in \{-1,+1\}$. Clearly $|c_{v\sigma} - c_v| = r_v + r_{v\sigma}$, giving exact external tangency along edges of $\mathcal{T}_2$. For any descendant $w$ of $u$ at depth $|u| + m$ ($m \ge 2$),
\[
x_w - r_w \;\ge\; x_u + \left(\frac{11\sqrt{3}}{20}\left(1 + \frac{1}{10}\right) - \frac{1}{100}\right)r_u \;=\; x_u + \frac{121\sqrt{3} - 2}{200}\,r_u \;>\; x_u + r_u,
\]
since $121^2 \cdot 3 = 43{,}923 > 40{,}804 = 202^2$; hence $\overline{B_w} \cap \overline{B_u} = \emptyset$. For incomparable vertices $u \in T_{v,+1}$ and $w \in T_{v,-1}$ with $v = \lca(u,w)$,
\[
y_u - r_u \;\ge\; y_v + \left(\frac{11}{20} - \frac{11}{180} - \frac{1}{10}\right)r_v \;=\; y_v + \frac{7}{18}r_v \;>\; y_v \;>\; y_v - \frac{7}{18}r_v \;\ge\; y_w + r_w,
\]
so $\overline{B_u} \cap \overline{B_w} = \emptyset$. Finally, since $\frac{11\sqrt{3}}{18} > 1$ ($363 > 324$), every vertex $v$ satisfies
\[
x_v + r_v \;=\; \frac{11\sqrt{3}}{18} - \left(\frac{11\sqrt{3}}{18} - 1\right)10^{-|v|} \;<\; \frac{11\sqrt{3}}{18}.
\]
Thus the accumulation set is precisely the middle-$8/10$ Cantor set
\[
C \;=\; \left\{\left(\frac{11\sqrt{3}}{18},\; \frac{11}{20}\sum_{n=0}^\infty \sigma_{n+1} 10^{-n}\right) : \sigma_k \in \{-1,+1\}\right\} \;\subset\; \C \setminus \bigcup_{v \in V(\mathcal{T}_2)} \overline{B_v},
\]
and $\{B_v\}$ is a Schottky circle packing with exact contact graph $\mathcal{T}_2$.

\smallskip
\noindent\emph{Part \textnormal{(ii)}: $8$-regular strongly transient icosahedron Schottky reflection triangulation and gasket.} Let $\phi = \frac{1+\sqrt{5}}{2}$ (so $\phi^2 = \phi + 1$ and $\phi^2 + \phi^{-2} = 3$). Place the $12$ unit vertices of a regular icosahedron on $S^2 \subset \R^3$ at $\frac{1}{\sqrt{1+\phi^2}}(0,\pm 1,\pm\phi)$ and cyclic permutations, and partition them into the $4$ pairwise vertex-disjoint alternating-octant triangular faces
\[
F_j \;=\; \frac{1}{\sqrt{1+\phi^2}}\Bigl\{(0, s_y, s_z\phi),\; (s_x\phi, 0, s_z),\; (s_x, s_y\phi, 0)\Bigr\}
\]
indexed by $(s_x, s_y, s_z) \in \{(1,1,1), (1,-1,-1), (-1,1,-1), (-1,-1,1)\}$ ($j = 1,2,3,4$). Adjacent icosahedral vertices have inner product $1/\sqrt{5}$, and the unit face centers $n_j = \frac{1}{\sqrt{3}}(s_x, s_y, s_z)$ satisfy $n_j \cdot n_k = -1/3$ for $j \neq k$ (tetrahedral angle $\theta_{\mathrm{tet}} = \arccos(-1/3)$).

Centered at the $12$ icosahedral vertices, take open spherical caps $B_1, \dots, B_{12} \subset S^2$ of spherical radius $r_0 = \frac{1}{2}\arccos(1/\sqrt{5})$, so $\cos^2 r_0 = \frac{5+\sqrt{5}}{10}$ and $\sin^2 r_0 = \frac{5-\sqrt{5}}{10}$; these $12$ caps are pairwise disjoint with the $5$-regular icosahedral tangency graph. For each $j \in \{1,2,3,4\}$, let $C_j \subset S^2$ be the dual circle centered at $n_j$ passing through the three edge midpoints $m_{uv} = \frac{u+v}{|u+v|}$ of $F_j = (u,v,w)$, bounding the open spherical cap $D_j$ of spherical radius $\rho$. Using $|u+v|^2 = 2(1 + 1/\sqrt{5})$, $|u+v+w|^2 = 3(1 + 2/\sqrt{5})$, and $(u+v+w)\cdot(u+v) = 2(1 + 2/\sqrt{5})$, we obtain the exact identities
\[
\cos\rho \;=\; \sqrt{\frac{2(\sqrt{5}+2)}{3(\sqrt{5}+1)}} \;=\; \sqrt{\frac{3+\sqrt{5}}{6}} \;=\; \frac{\phi}{\sqrt{3}}, \qquad \sin\rho \;=\; \frac{\phi^{-1}}{\sqrt{3}}.
\]
Three exact algebraic inequalities verify the Schottky reflection geometry without numerical approximation:
\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=1.6em]
\item \emph{Disjoint reflection caps $\overline{D_1}, \dots, \overline{D_4}$:}
\[
\cos(2\rho) \;=\; 2\cos^2\rho - 1 \;=\; \frac{\sqrt{5}}{3} \;>\; 0 \;>\; -\frac{1}{3} \;=\; \cos\theta_{\mathrm{tet}} \;\implies\; 2\rho \;<\; \frac{\pi}{2} \;<\; \theta_{\mathrm{tet}}.
\]
\item \emph{Exact orthogonality $C_j \perp \partial B_v$ for $v \in F_j$:} Spherical Pythagoras holds identically:
\[
\cos^2 r_0 \cdot \cos^2\rho \;=\; \frac{5+\sqrt{5}}{10}\cdot\frac{3+\sqrt{5}}{6} \;=\; \frac{5+2\sqrt{5}}{15} \;=\; \frac{(1 + 2/\sqrt{5})^2}{3(1 + 2/\sqrt{5})} \;=\; (v \cdot n_j)^2.
\]
\item \emph{Strict separation $\overline{B_v} \cap \overline{D_k} = \emptyset$ for $v \in F_j$, $k \neq j$:} The five icosahedral neighbors of $v$ form a $5$-cycle containing two vertices of $F_j$, so $v$ cannot be adjacent to all three vertices of $F_k$ (which form a $3$-cycle). Hence at least one vertex of $F_k$ is non-adjacent to $v$ (dot product $\le -1/\sqrt{5}$), giving $v \cdot (u_1 + u_2 + u_3) \le 1/\sqrt{5}$ and
\[
\max(0,\, v \cdot n_k)^2 \;\le\; \frac{1/5}{3(1 + 2/\sqrt{5})} \;=\; \frac{5 - 2\sqrt{5}}{15}.
\]
Meanwhile, $\cos(r_0 + \rho) = \cos r_0\cos\rho - \sin r_0\sin\rho = \frac{\sqrt{5+2\sqrt{5}} - \sqrt{5-2\sqrt{5}}}{\sqrt{15}} > 0$ has square
\[
\cos^2(r_0 + \rho) \;=\; \frac{10 - 2\sqrt{5}}{15} \;>\; \frac{5 - 2\sqrt{5}}{15} \;\ge\; \max(0,\, v \cdot n_k)^2,
\]
so $v \cdot n_k < \cos(r_0 + \rho)$, i.e., $\angle(v, n_k) > r_0 + \rho$ strictly, giving $\overline{B_v} \cap \overline{D_k} = \emptyset$.
\end{enumerate}

Let $\Gamma := \langle R_1, R_2, R_3, R_4 \rangle \cong (\Z/2\Z)^{*4}$ be the classical Schottky reflection group generated by circle inversions $R_j$ in $C_j$, with fundamental domain $\overline{P_0} := S^2 \setminus \bigcup_{j=1}^4 D_j$, domain of discontinuity $\Omega = \bigcup_{g \in \Gamma} g(\overline{P_0})$, and Cantor limit set $\Lambda(\Gamma) = S^2 \setminus \Omega$. Set $\mathcal{P}_{\mathrm{Cantor}} := \Gamma \cdot \{B_1, \dots, B_{12}\}$. Because $R_j(B_v) = B_v$ for $v \in F_j$ and $\overline{B_v} \cap \overline{D_k} = \emptyset$ for $k \neq j$, the stabilizer of $B_v$ is $\{1, R_j\}$. Thus $\mathcal{P}_{\mathrm{Cantor}}$ is a univalent packing of pairwise disjoint open round disks in $\Omega$ with $\diam_\chi \to 0$ (by Schottky contraction). Each $B_v$ ($v \in F_j$) is tangent to $2$ neighbors in $F_j$ (along $C_j$), $3$ neighbors in $P_0 \setminus F_j$, and their $3$ mirror images under $R_j$ in $D_j$, yielding exact degree $2 + 3 + 3 = 8$. The $\Gamma$-orbits of the $16$ remaining icosahedral faces tile all curvilinear triangular interstices of $\Omega$, so the contact graph $T_{\mathrm{Cantor}}$ is an $8$-regular locally finite simple triangulation of $\Omega = S^2 \setminus \Lambda(\Gamma)$. For every finite nonempty $A \subset V(T_{\mathrm{Cantor}})$, Euler's bound $E_A \le 3|A| - 6$ ($|A| \ge 3$) together with $|\partial_E A| = 8$ ($|A|=1$) and $|\partial_E A| \ge 14$ ($|A|=2$) gives $|\partial_E A| \ge 2|A| + 12$ for $|A| \ge 3$ and $|\partial_E A| > 2|A|$ for all finite $A \neq \emptyset$ (strongly transient and VEL-hyperbolic). Filling each interstice with its Apollonian packing yields the desired round topological gasket (Figure~\ref{fig:dichotomy}(b)).
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, >=Latex]
\begin{scope}[shift={(3.15, 2.75)}]
  \node[font=\bfseries\small, anchor=center] at (0.0, 3.05) {(a) Countable $K$: Whitney + $T_7$ (Thm.~\ref{thm:dichotomy}(a))};
  \fill[red!7!white] (-2.70,-2.55) rectangle (2.70,2.55);
  \fill[orange!12!white] (-2.00,-2.00) rectangle (2.00,2.00);
  \fill[blue!8!white] (-1.20,-1.20) rectangle (1.20,1.20);
  \draw[blue!50!black, line width=0.4pt] (-1.200,-1.200) rectangle (-0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.900) -- (-1.200,-1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.900) -- (-0.600,-1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.900) -- (-0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.900) -- (-1.200,-0.600);
  \draw[blue!50!black, line width=0.4pt] (-1.200,-0.600) rectangle (-0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.300) -- (-1.200,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.300) -- (-0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.300) -- (-0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.900,-0.300) -- (-1.200,0.000);
  \draw[blue!50!black, line width=0.4pt] (-1.200,0.000) rectangle (-0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.300) -- (-1.200,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.300) -- (-0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.300) -- (-0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.300) -- (-1.200,0.600);
  \draw[blue!50!black, line width=0.4pt] (-1.200,0.600) rectangle (-0.600,1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.900) -- (-1.200,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.900) -- (-0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.900) -- (-0.600,1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.900,0.900) -- (-1.200,1.200);
  \draw[blue!50!black, line width=0.4pt] (-0.600,-1.200) rectangle (0.000,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.300,-0.900) -- (-0.600,-1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.300,-0.900) -- (0.000,-1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.300,-0.900) -- (0.000,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.300,-0.900) -- (-0.600,-0.600);
  \draw[blue!50!black, line width=0.4pt] (-0.600,-0.600) rectangle (-0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.450) -- (-0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.450) -- (-0.300,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.450) -- (-0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.450) -- (-0.600,-0.300);
  \draw[blue!50!black, line width=0.4pt] (-0.600,-0.300) rectangle (-0.300,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.150) -- (-0.600,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.150) -- (-0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.150) -- (-0.300,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.450,-0.150) -- (-0.600,0.000);
  \draw[blue!50!black, line width=0.4pt] (-0.300,-0.600) rectangle (0.000,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.150,-0.450) -- (-0.300,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.150,-0.450) -- (0.000,-0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.150,-0.450) -- (0.000,-0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.150,-0.450) -- (-0.300,-0.300);
  \draw[blue!50!black, line width=0.4pt] (-0.300,-0.300) rectangle (-0.150,-0.150);
  \draw[blue!50!black, line width=0.4pt] (-0.300,-0.150) rectangle (-0.150,0.000);
  \draw[blue!50!black, line width=0.4pt] (-0.150,-0.300) rectangle (0.000,-0.150);
  \draw[blue!50!black, line width=0.4pt] (-0.150,-0.150) rectangle (0.000,0.000);
  \draw[blue!50!black, line width=0.4pt] (-0.600,0.000) rectangle (-0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.150) -- (-0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.150) -- (-0.300,0.000);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.150) -- (-0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.150) -- (-0.600,0.300);
  \draw[blue!50!black, line width=0.4pt] (-0.600,0.300) rectangle (-0.300,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.450) -- (-0.600,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.450) -- (-0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.450) -- (-0.300,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.450,0.450) -- (-0.600,0.600);
  \draw[blue!50!black, line width=0.4pt] (-0.300,0.000) rectangle (-0.150,0.150);
  \draw[blue!50!black, line width=0.4pt] (-0.300,0.150) rectangle (-0.150,0.300);
  \draw[blue!50!black, line width=0.4pt] (-0.150,0.000) rectangle (0.000,0.150);
  \draw[blue!50!black, line width=0.4pt] (-0.150,0.150) rectangle (0.000,0.300);
  \draw[blue!50!black, line width=0.4pt] (-0.300,0.300) rectangle (0.000,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.150,0.450) -- (-0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.150,0.450) -- (0.000,0.300);
  \draw[blue!28!white, line width=0.28pt] (-0.150,0.450) -- (0.000,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.150,0.450) -- (-0.300,0.600);
  \draw[blue!50!black, line width=0.4pt] (-0.600,0.600) rectangle (0.000,1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.300,0.900) -- (-0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.300,0.900) -- (0.000,0.600);
  \draw[blue!28!white, line width=0.28pt] (-0.300,0.900) -- (0.000,1.200);
  \draw[blue!28!white, line width=0.28pt] (-0.300,0.900) -- (-0.600,1.200);
  \draw[blue!50!black, line width=0.4pt] (0.000,-1.200) rectangle (0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.300,-0.900) -- (0.000,-1.200);
  \draw[blue!28!white, line width=0.28pt] (0.300,-0.900) -- (0.600,-1.200);
  \draw[blue!28!white, line width=0.28pt] (0.300,-0.900) -- (0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.300,-0.900) -- (0.000,-0.600);
  \draw[blue!50!black, line width=0.4pt] (0.000,-0.600) rectangle (0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.150,-0.450) -- (0.000,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.150,-0.450) -- (0.300,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.150,-0.450) -- (0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.150,-0.450) -- (0.000,-0.300);
  \draw[blue!50!black, line width=0.4pt] (0.000,-0.300) rectangle (0.150,-0.150);
  \draw[blue!50!black, line width=0.4pt] (0.000,-0.150) rectangle (0.150,0.000);
  \draw[blue!50!black, line width=0.4pt] (0.150,-0.300) rectangle (0.300,-0.150);
  \draw[blue!50!black, line width=0.4pt] (0.150,-0.150) rectangle (0.300,0.000);
  \draw[blue!50!black, line width=0.4pt] (0.300,-0.600) rectangle (0.600,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.450) -- (0.300,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.450) -- (0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.450) -- (0.600,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.450) -- (0.300,-0.300);
  \draw[blue!50!black, line width=0.4pt] (0.300,-0.300) rectangle (0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.150) -- (0.300,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.150) -- (0.600,-0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.150) -- (0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.450,-0.150) -- (0.300,0.000);
  \draw[blue!50!black, line width=0.4pt] (0.000,0.000) rectangle (0.150,0.150);
  \draw[blue!50!black, line width=0.4pt] (0.000,0.150) rectangle (0.150,0.300);
  \draw[blue!50!black, line width=0.4pt] (0.150,0.000) rectangle (0.300,0.150);
  \draw[blue!50!black, line width=0.4pt] (0.150,0.150) rectangle (0.300,0.300);
  \draw[blue!50!black, line width=0.4pt] (0.000,0.300) rectangle (0.300,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.150,0.450) -- (0.000,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.150,0.450) -- (0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.150,0.450) -- (0.300,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.150,0.450) -- (0.000,0.600);
  \draw[blue!50!black, line width=0.4pt] (0.300,0.000) rectangle (0.600,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.150) -- (0.300,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.150) -- (0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.150) -- (0.600,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.150) -- (0.300,0.300);
  \draw[blue!50!black, line width=0.4pt] (0.300,0.300) rectangle (0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.450) -- (0.300,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.450) -- (0.600,0.300);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.450) -- (0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.450,0.450) -- (0.300,0.600);
  \draw[blue!50!black, line width=0.4pt] (0.000,0.600) rectangle (0.600,1.200);
  \draw[blue!28!white, line width=0.28pt] (0.300,0.900) -- (0.000,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.300,0.900) -- (0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.300,0.900) -- (0.600,1.200);
  \draw[blue!28!white, line width=0.28pt] (0.300,0.900) -- (0.000,1.200);
  \draw[blue!50!black, line width=0.4pt] (0.600,-1.200) rectangle (1.200,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.900) -- (0.600,-1.200);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.900) -- (1.200,-1.200);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.900) -- (1.200,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.900) -- (0.600,-0.600);
  \draw[blue!50!black, line width=0.4pt] (0.600,-0.600) rectangle (1.200,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.300) -- (0.600,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.300) -- (1.200,-0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.300) -- (1.200,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.900,-0.300) -- (0.600,0.000);
  \draw[blue!50!black, line width=0.4pt] (0.600,0.000) rectangle (1.200,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.300) -- (0.600,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.300) -- (1.200,0.000);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.300) -- (1.200,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.300) -- (0.600,0.600);
  \draw[blue!50!black, line width=0.4pt] (0.600,0.600) rectangle (1.200,1.200);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.900) -- (0.600,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.900) -- (1.200,0.600);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.900) -- (1.200,1.200);
  \draw[blue!28!white, line width=0.28pt] (0.900,0.900) -- (0.600,1.200);
  \fill[red!75!black] (0.000, 0.0) circle (1.4pt);
  \fill[red!75!black] (0.240, 0.0) circle (1.4pt);
  \fill[red!75!black] (0.140, 0.0) circle (1.4pt);
  \fill[red!75!black] (0.080, 0.0) circle (1.4pt);
  \fill[red!75!black] (0.045, 0.0) circle (1.4pt);
  \fill[red!75!black] (0.022, 0.0) circle (1.4pt);
  \node[font=\tiny\bfseries, text=red!75!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.8pt] at (0.08, -0.24) {$K_0$};
  \draw[orange!72!black, line width=0.5pt] (-2.000,-2.000) -- (-1.200,-1.200);
  \draw[orange!72!black, line width=0.5pt] (-2.000,-2.000) -- (-0.600,-1.200);
  \draw[orange!72!black, line width=0.5pt] (-2.000,-2.000) -- (0.000,-1.200);
  \draw[red!55!black, line width=0.45pt] (-2.000,-2.000) -- (-2.428,-2.296);
  \draw[red!55!black, line width=0.45pt] (-2.000,-2.000) -- (-2.296,-2.428);
  \draw[orange!72!black, line width=0.5pt] (0.225,-2.000) -- (0.000,-1.200);
  \draw[orange!72!black, line width=0.5pt] (0.225,-2.000) -- (0.600,-1.200);
  \draw[orange!72!black, line width=0.5pt] (0.225,-2.000) -- (1.200,-1.200);
  \draw[red!55!black, line width=0.45pt] (0.225,-2.000) -- (0.190,-2.519);
  \draw[red!55!black, line width=0.45pt] (0.225,-2.000) -- (0.375,-2.498);
  \draw[orange!72!black, line width=0.5pt] (2.000,-1.257) -- (1.200,-1.200);
  \draw[orange!72!black, line width=0.5pt] (2.000,-1.257) -- (1.200,-0.600);
  \draw[orange!72!black, line width=0.5pt] (2.000,-1.257) -- (1.200,0.000);
  \draw[red!55!black, line width=0.45pt] (2.000,-1.257) -- (2.384,-1.608);
  \draw[red!55!black, line width=0.45pt] (2.000,-1.257) -- (2.483,-1.450);
  \draw[orange!72!black, line width=0.5pt] (2.000,0.700) -- (1.200,0.000);
  \draw[orange!72!black, line width=0.5pt] (2.000,0.700) -- (1.200,0.600);
  \draw[orange!72!black, line width=0.5pt] (2.000,0.700) -- (1.200,1.200);
  \draw[red!55!black, line width=0.45pt] (2.000,0.700) -- (2.514,0.781);
  \draw[red!55!black, line width=0.45pt] (2.000,0.700) -- (2.452,0.957);
  \draw[orange!72!black, line width=0.5pt] (0.700,2.000) -- (1.200,1.200);
  \draw[orange!72!black, line width=0.5pt] (0.700,2.000) -- (0.600,1.200);
  \draw[orange!72!black, line width=0.5pt] (0.700,2.000) -- (0.000,1.200);
  \draw[orange!72!black, line width=0.5pt] (0.700,2.000) -- (-0.600,1.200);
  \draw[red!55!black, line width=0.45pt] (0.700,2.000) -- (0.957,2.452);
  \draw[red!55!black, line width=0.45pt] (0.700,2.000) -- (0.781,2.514);
  \draw[orange!72!black, line width=0.5pt] (-1.257,2.000) -- (-0.600,1.200);
  \draw[orange!72!black, line width=0.5pt] (-1.257,2.000) -- (-1.200,1.200);
  \draw[orange!72!black, line width=0.5pt] (-1.257,2.000) -- (-1.200,0.600);
  \draw[red!55!black, line width=0.45pt] (-1.257,2.000) -- (-1.450,2.483);
  \draw[red!55!black, line width=0.45pt] (-1.257,2.000) -- (-1.608,2.384);
  \draw[orange!72!black, line width=0.5pt] (-2.000,0.225) -- (-1.200,0.600);
  \draw[orange!72!black, line width=0.5pt] (-2.000,0.225) -- (-1.200,0.000);
  \draw[orange!72!black, line width=0.5pt] (-2.000,0.225) -- (-1.200,-0.600);
  \draw[orange!72!black, line width=0.5pt] (-2.000,0.225) -- (-1.200,-1.200);
  \draw[red!55!black, line width=0.45pt] (-2.000,0.225) -- (-2.498,0.375);
  \draw[red!55!black, line width=0.45pt] (-2.000,0.225) -- (-2.519,0.190);
  \draw[blue!65!black, line width=0.9pt] (-1.20,-1.20) rectangle (1.20,1.20);
  \draw[red!65!black, line width=0.9pt] (-2.00,-2.00) rectangle (2.00,2.00);
  \fill[blue!65!black] (-1.200,-1.200) circle (1.3pt);
  \fill[blue!65!black] (-0.600,-1.200) circle (1.3pt);
  \fill[blue!65!black] (0.000,-1.200) circle (1.3pt);
  \fill[blue!65!black] (0.600,-1.200) circle (1.3pt);
  \fill[blue!65!black] (1.200,-1.200) circle (1.3pt);
  \fill[blue!65!black] (1.200,-0.600) circle (1.3pt);
  \fill[blue!65!black] (1.200,0.000) circle (1.3pt);
  \fill[blue!65!black] (1.200,0.600) circle (1.3pt);
  \fill[blue!65!black] (1.200,1.200) circle (1.3pt);
  \fill[blue!65!black] (0.600,1.200) circle (1.3pt);
  \fill[blue!65!black] (0.000,1.200) circle (1.3pt);
  \fill[blue!65!black] (-0.600,1.200) circle (1.3pt);
  \fill[blue!65!black] (-1.200,1.200) circle (1.3pt);
  \fill[blue!65!black] (-1.200,0.600) circle (1.3pt);
  \fill[blue!65!black] (-1.200,0.000) circle (1.3pt);
  \fill[blue!65!black] (-1.200,-0.600) circle (1.3pt);
  \fill[red!70!black] (-2.000,-2.000) circle (1.8pt);
  \fill[red!70!black] (0.225,-2.000) circle (1.8pt);
  \fill[red!70!black] (2.000,-1.257) circle (1.8pt);
  \fill[red!70!black] (2.000,0.700) circle (1.8pt);
  \fill[red!70!black] (0.700,2.000) circle (1.8pt);
  \fill[red!70!black] (-1.257,2.000) circle (1.8pt);
  \fill[red!70!black] (-2.000,0.225) circle (1.8pt);
  \node[font=\tiny\bfseries, text=blue!65!black, fill=white, inner sep=1pt] at (0.0, 0.96) {$T_{\mathrm{in}}$ ($\deg\le 8$)};
  \node[font=\tiny\bfseries, text=orange!75!black, fill=white, inner sep=1pt] at (0.0, -1.60) {Collar ($\deg\le 17$)};
  \node[font=\tiny\bfseries, text=red!70!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.2pt] at (0.55, 2.30) {$T_{\mathrm{out}} = T_7 \setminus \{v_0\} \to \infty$};
  \node[font=\scriptsize, text=black!80] at (0, -2.92) {Every countable $K$: non-Schottky ($\deg \le 17$)};
\end{scope}
\begin{scope}[shift={(12.20, 2.75)}]
  \node[font=\bfseries\small, anchor=center] at (0.0, 3.05) {(b) $8$-regular icosahedron packing (Thm.~\ref{thm:dichotomy}(b))};
  \begin{scope}
    \clip (0,0) circle (2.58);
    \fill[black!3!white] (0,0) circle (2.58);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (0.2241,1.6440) circle (0.8880);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (0.9808,0.4010) circle (0.5671);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (0.0558,0.4095) circle (0.3579);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (-0.1431,-1.0499) circle (0.5671);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (0.3267,-0.2531) circle (0.3579);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (1.3117,-1.0160) circle (0.8880);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (-0.3825,-0.1564) circle (0.3579);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (-1.5357,-0.6279) circle (0.8880);
    \filldraw[fill=green!18!white, draw=green!45!black, line width=0.55pt] (-0.8377,0.6489) circle (0.5671);
    \filldraw[fill=green!10!white, draw=green!45!black, line width=0.55pt] (11.2388,4.5954) circle (10.5153);
    \filldraw[fill=green!10!white, draw=green!45!black, line width=0.55pt] (-9.5991,7.4354) circle (10.5153);
    \filldraw[fill=green!10!white, draw=green!45!black, line width=0.55pt] (-1.6397,-12.0308) circle (10.5153);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3988,0.6652) circle (0.0180);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4058,0.6047) circle (0.0429);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4459,0.6645) circle (0.0291);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3545,0.6534) circle (0.0278);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3765,0.6938) circle (0.0182);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3173,0.7157) circle (0.0449);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4665,0.7393) circle (0.0485);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3879,0.7406) circle (0.0300);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4129,0.6990) circle (0.0186);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4126,-0.6729) circle (0.0182);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4612,-0.6327) circle (0.0449);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3886,-0.6337) circle (0.0278);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3208,-0.6538) circle (0.0429);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3525,-0.7184) circle (0.0291);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3767,-0.6779) circle (0.0180);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4474,-0.7063) circle (0.0300);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.3989,-0.7071) circle (0.0186);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (0.4071,-0.7736) circle (0.0485);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7984,0.0539) circle (0.0291);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7755,0.0127) circle (0.0180);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7266,0.0491) circle (0.0429);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7785,-0.0831) circle (0.0449);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7431,-0.0196) circle (0.0278);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.7891,-0.0209) circle (0.0182);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.8118,0.0081) circle (0.0186);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.8735,0.0343) circle (0.0485);
    \filldraw[fill=teal!24!white, draw=teal!60!black, line width=0.35pt] (-0.8354,-0.0343) circle (0.0300);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.4165,0.6491) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.3539,0.6853) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.4177,0.7235) circle (0.0167);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.4165,-0.6491) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.3539,-0.6853) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (0.4177,-0.7235) circle (0.0167);
    \draw[red!60!black, densely dotted, line width=0.45pt] (-0.7704,0.0362) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (-0.7704,-0.0362) circle (0.0158);
    \draw[red!60!black, densely dotted, line width=0.45pt] (-0.8354,0.0000) circle (0.0167);
    \draw[red!75!black, dashed, line width=0.95pt] (0.4165,0.7215) circle (0.3153);
    \node[font=\tiny\bfseries, text=red!75!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.8pt] at (0.95, 1.05) {$C_{1}$};
    \draw[red!75!black, dashed, line width=0.95pt] (0.4165,-0.7215) circle (0.3153);
    \node[font=\tiny\bfseries, text=red!75!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.8pt] at (0.95, -1.05) {$C_{2}$};
    \draw[red!75!black, dashed, line width=0.95pt] (-0.8331,0.0000) circle (0.3153);
    \node[font=\tiny\bfseries, text=red!75!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.8pt] at (-1.38, 0.35) {$C_{3}$};
  \end{scope}
  \draw[black!60, line width=0.65pt] (0,0) circle (2.58);
  \node[font=\scriptsize, text=black!80] at (0, -2.92) {Circles $C_1,C_2,C_3$ shown ($C_4$ outer) $\implies \deg = 8$, Cantor $\Lambda(\Gamma)$};
\end{scope}
\end{tikzpicture}
}
\caption{(a)~Bounded-degree ($\deg \le 17$) simple triangulation $T_K$ of $\Cbar \setminus K$ for an arbitrary nonempty countable compact set $K = K_0 \cup \{\infty\}$ (Theorem~\ref{thm:dichotomy}(a)): inner Whitney dyadic triangulation $T_{\mathrm{in}}$ on $[-L,L]^2 \setminus K_0$, conforming collar on $[-2L,2L]^2 \setminus (-L,L)^2$, and outer hyperbolic triangulation $T_{\mathrm{out}} = T_7 \setminus \{v_0\}$. (b)~Exact stereographic projection of the $4$-face icosahedron Schottky reflection group (Theorem~\ref{thm:dichotomy}(b)(ii)): $12$ base disks (green), orthogonal reflection circles $C_1, C_2, C_3$ (red dashed; $C_4$ lies outside the clipped frame), and first-generation reflected disks (teal), yielding an $8$-regular strongly transient triangulation accumulating on the Cantor limit set $\Lambda(\Gamma)$.}
\label{fig:dichotomy}
\end{figure}

\section{Positive uniformization theorems beyond Whyburn's theorem}\label{sec:positive}

\subsection{Generalized Whyburn theorem for null finite contact clusters}\label{subsec:gen_whyburn}

We prove Theorem~\ref{thm:gen_whyburn} via three modular lemmas: induced-subgraph circle packing for a single finite cluster, global filled hulls with Moore brick subdivision, and pinch-splitting of cactus pockets and outer annuli.

\begin{lemma}[Finite cluster realization preserving outer face]\label{lem:finite_cluster}
Let $K_\alpha = \bigcup_{i \in C_\alpha} \overline{U_i}$ be a finite connected cluster satisfying \textnormal{(1)--(2)}, let $F_{\mathrm{out}}$ be a distinguished complementary component of $\Cbar \setminus K_\alpha$, and let $W \subset \Cbar$ be any nonempty open set. Then there exist pairwise disjoint open round disks $\{B_i\}_{i \in C_\alpha}$ with $P_\alpha := \bigcup_{i \in C_\alpha} \overline{B_i} \subset W$ and an orientation-preserving homeomorphism $\psi_\alpha\colon \Cbar \to \Cbar$ with $\psi_\alpha(U_i) = B_i$ for all $i \in C_\alpha$ such that $\psi_\alpha(F_{\mathrm{out}})$ is the unique complementary component of $\Cbar \setminus P_\alpha$ containing $\Cbar \setminus W$.
\end{lemma}

\begin{proof}
If $|C_\alpha| = 1$, a single round disk in $W$ and the Sch\"onflies theorem suffice. For $|C_\alpha| \ge 2$, embed the finite contact graph $G[C_\alpha]$ as a simple planar graph on $\Cbar$ (one interior vertex $v_i \in U_i$, one simple arc inside $U_i \cup \{p_{ij}\} \cup U_j$ per tangency $p_{ij}$, disjoint off endpoints by (1)--(2)). To extend $G[C_\alpha]$ to a \emph{simple} finite planar triangulation $\widetilde{G}_\alpha$ containing $G[C_\alpha]$ as an \emph{induced} subgraph (introducing no parallel edges even at cut-vertices or bridges), perform the following stellation inside every complementary face $F$ of $G[C_\alpha]$ with prime-end boundary walk $(v_1, e_1, v_2, e_2, \dots, v_L, e_L)$ ($L \ge 2$, $v_s \neq v_{s+1}$):
\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=1.6em]
\item place one \emph{edge-buffer vertex} $u_s$ inside $F$ adjacent to $v_s$ and $v_{s+1}$ (distinct $u_s$ on the two sides of any bridge);
\item at each incidence corner $(u_{s-1}, v_s, u_s)$, place one \emph{corner-buffer vertex} $c_s$ adjacent to $u_{s-1}, v_s, u_s$;
\item place one central \emph{hub vertex} $w_F$ inside the simple $2L$-cycle $(u_1, c_2, u_2, c_3, \dots, u_L, c_1)$ and connect $w_F$ to all $2L$ vertices of this cycle.
\end{enumerate}
Every auxiliary vertex is adjacent to each $v \in C_\alpha$ at most once, no edge of $G[C_\alpha]$ is subdivided, and no chord is added between vertices of $C_\alpha$, so $\widetilde{G}_\alpha$ is a simple finite planar triangulation. By Koebe--Andreev--Thurston \cite{Koebe1936,Andreev1970,Thurston1980}, $\widetilde{G}_\alpha$ admits an orientation-preserving univalent circle packing on $\Cbar$; deleting the auxiliary disks $\{u_s, c_s, w_F\}$ leaves round disks $\{B_i^{(0)}\}_{i \in C_\alpha}$ with exact contact graph $G[C_\alpha]$. Picking a point $q_{\mathrm{out}}$ in the complementary component corresponding to $F_{\mathrm{out}}$ and applying a M\"obius map sending $q_{\mathrm{out}}$ outside $W$ and contracting its complement into $W$ produces $P_\alpha = \bigcup_{i \in C_\alpha} \overline{B_i} \subset W$ with the image of $F_{\mathrm{out}}$ containing $\Cbar \setminus W$. Since each complementary component of $K_\alpha$ is simply connected with locally connected boundary having at most two prime ends at each contact point (by~(2)), cutting each component along clean arcs into Jordan sectors (by the $B = \emptyset$ Carath\'eodory cut construction of Lemma~\ref{lem:pinch_split}(2), which does not invoke Lemma~\ref{lem:finite_cluster}) and applying Sch\"onflies yields the orientation-preserving homeomorphism $\psi_\alpha\colon \Cbar \xrightarrow{\sim} \Cbar$ with $\psi_\alpha(U_i) = B_i$.
\end{proof}

Assuming $|A| \ge 2$, fix an index $1 \in A$, a region $U_{i_0}$ with $\overline{U_{i_0}} \subset K_1$, a point $z_0 \in U_{i_0}$, and a small open ball $B(z_0, r_0) \subset U_{i_0}$. For each $\beta \in A \setminus \{1\}$, define its \emph{filled hull} $\widetilde{K}_\beta := \Fill_{z_0}(K_\beta)$ as the complement of the unique connected component of $\Cbar \setminus K_\beta$ containing $z_0$.

\begin{lemma}[Filled hulls and Moore brick subdivision]\label{lem:moore_bricks}
Under hypotheses \textnormal{(F1)--(F2)} of Theorem~\ref{thm:gen_whyburn}:
\begin{enumerate}[label=\normalfont(\arabic*)]
\item Every $\widetilde{K}_\beta$ \textnormal{($\beta \in A \setminus \{1\}$)} is a compact, connected, non-separating \textnormal{(cellular)} continuum with $\diam_\chi(\widetilde{K}_\beta) \to 0$.
\item For any closed Jordan brick $E \subset \Cbar \setminus B(z_0, r_0)$ and any subfamily $B \subset \{\beta \in A \setminus \{1\} : \widetilde{K}_\beta \subset \inter(E)\}$, every $\widetilde{K}_\beta$ \textnormal{($\beta \in B$)} has at most finitely many enclosing ancestors $\gamma \in A \setminus \{1\}$ with $\widetilde{K}_\beta \subsetneq \widetilde{K}_\gamma$ and lies in a unique inclusion-maximal filled hull of $B$. The collection $\mathcal{M}_E$ of inclusion-maximal hulls in $B$ is a null family of pairwise disjoint cellular continua in $\inter(E)$, and the Moore quotient $q_E\colon \Cbar \twoheadrightarrow \Cbar/\mathcal{M}_E \cong \Cbar$ is a homeomorphism off $\bigcup_{\mathcal{M}_E} \widetilde{K}$ mapping $\bigcup_{\mathcal{M}_E} \widetilde{K}$ onto a countable set $P_E \subset \inter(q_E(E))$.
\item If moreover $\diam_\chi(\widetilde{K}_\beta) < \varepsilon/4$ for all $\beta \in B$, then for any finite set of marked vertices on $\partial E$ there exists a finite subdivision of $E$ into closed Jordan sub-bricks $E_1, \dots, E_m$ of chordal diameter $< \varepsilon$ whose interior arcs lie strictly in $\inter(E) \setminus \bigcup_{\beta \in B} \widetilde{K}_\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Stereographic projection from $z_0$ is $L$-bi-Lipschitz on $\Cbar \setminus B(z_0, r_0)$ for some $L \ge 1$. Since $\partial\widetilde{K}_\beta \subseteq K_\beta$, Euclidean diameter satisfies $\diam_{\mathrm{Eucl}}(\widetilde{K}_\beta) = \diam_{\mathrm{Eucl}}(K_\beta)$, whence $\diam_\chi(\widetilde{K}_\beta) \le L^2\diam_\chi(K_\beta) \to 0$ by~(F2).

(2) Because $K_\beta \cap K_{\beta'} = \emptyset$ for $\beta \neq \beta'$, distinct hulls $\widetilde{K}_\beta, \widetilde{K}_{\beta'}$ are either disjoint or strictly nested. Any strictly ascending chain $\widetilde{K}_{\beta_1} \subsetneq \widetilde{K}_{\beta_2} \subsetneq \cdots$ has diameters bounded below by $\diam_\chi(\widetilde{K}_{\beta_1}) > 0$ and is therefore finite by~(1), yielding finite ancestor sets and pairwise disjoint maximal hulls $\mathcal{M}_E$. Moore's theorem \cite{Moore1925} produces the quotient $q_E\colon \Cbar \twoheadrightarrow \Cbar$ with countable $P_E \subset \inter(q_E(E))$.

(3) Since every fiber $q_E^{-1}(y)$ has chordal diameter $< \varepsilon/4$, compactness of $E$ provides $\eta > 0$ such that $\diam(Y) < \eta \implies \diam_\chi(q_E^{-1}(Y)) < \varepsilon$ for $Y \subset q_E(E)$. Identifying $q_E(E) \cong [0,1]^2$, choose horizontal and vertical grid lines in $(0,1) \setminus (\pi_x(P_E) \cup \pi_y(P_E))$ of spacing $< \eta/2$ avoiding the finitely many marked boundary vertices on $\partial[0,1]^2$. Pulling the resulting grid rectangles back via $q_E^{-1}$ yields closed Jordan sub-bricks of chordal diameter $< \varepsilon$ whose interior arcs avoid $\bigcup_{\beta \in B} \widetilde{K}_\beta$.
\end{proof}

\begin{lemma}[Pinch-splitting of pockets and outer annuli]\label{lem:pinch_split}
Let $E \subset \Cbar \setminus B(z_0, r_0)$ be a closed Jordan brick matched to a target closed Jordan brick $E'$ via an orientation-preserving boundary homeomorphism $h|_{\partial E}\colon \partial E \xrightarrow{\sim} \partial E'$. Let $B \subset \{\beta \in A \setminus \{1\} : \widetilde{K}_\beta \subset \inter(E)\}$, and let $\alpha \in B$ be inclusion-maximal in $B$. Let $P_\alpha \subset \inter(E')$ and $\varphi_\alpha := \psi_\alpha|_{K_\alpha}\colon K_\alpha \xrightarrow{\sim} P_\alpha$ be given by Lemma~\ref{lem:finite_cluster} preserving the outer face $F_{\mathrm{out}}$ containing $z_0$. Then:
\begin{enumerate}[label=\normalfont(\arabic*)]
\item Every remaining hull $\widetilde{K}_\beta$ \textnormal{($\beta \in B \setminus \{\alpha\}$)} lies strictly inside a single complementary component $D$ of $E \setminus K_\alpha$ \textnormal{(either the outer annulus $E \setminus \widetilde{K}_\alpha$ or one of the finitely many bounded simply connected pockets of $K_\alpha$)}.
\item Every complementary component $D$ of $E \setminus K_\alpha$ \textnormal{(and matching component $D'$ of $E' \setminus P_\alpha$)} can be cut by finitely many pairwise disjoint clean simple arcs in $D \setminus \bigcup_{\beta \in B \setminus \{\alpha\}} \widetilde{K}_\beta$---hitting at least one non-contact point on every open arc of $\partial K_\alpha \setminus \{\text{contact points}\}$, with at least two radial cuts across the outer annulus avoiding all marked vertices and contact points on $\partial E$---into matched closed Jordan bricks separating the at most two prime ends of every contact point into distinct bricks, together with an extension of $h|_{\partial E} \cup \varphi_\alpha|_{\partial K_\alpha}$ onto all newly created arcs.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $\beta \in B \setminus \{\alpha\}$, disjointness $K_\beta \cap K_\alpha = \emptyset$ and inclusion-maximality of $\widetilde{K}_\alpha$ force either $\widetilde{K}_\beta \cap \widetilde{K}_\alpha = \emptyset$ (so $\widetilde{K}_\beta \subset \inter(E \setminus \widetilde{K}_\alpha)$) or $\widetilde{K}_\beta \subset \inter(\widetilde{K}_\alpha) \setminus K_\alpha$ (so by connectedness $\widetilde{K}_\beta$ lies in a unique bounded pocket of $K_\alpha$).

(2) Fix a component $D$ of $E \setminus K_\alpha$, set $B_D := \{\beta \in B \setminus \{\alpha\} : \widetilde{K}_\beta \subset D\}$, and apply the Moore quotient $q_D\colon \Cbar \twoheadrightarrow \Cbar/\mathcal{M}_D \cong \Cbar$ to the maximal filled hulls in $B_D$ (countable $P_D := q_D(\bigcup_{\mathcal{M}_D}\widetilde{K}) \subset \inter(q_D(D))$). Since $\partial D$ is locally connected with at most two local sectors at each contact point (by~(2)), Carath\'eodory's theorem \cite{Caratheodory1913,Pommerenke1992} extends the inverse of a conformal uniformization of $q_D(D)$ continuously to the prime-end boundary:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Bounded pocket \textnormal{($q_D(D) \xrightarrow{\sim} \D$)}.} Choose an interior hub $o \in \D \setminus P_D$ and $N \ge 3$ marked non-contact prime-end points $b_1, \dots, b_N \in \partial\D$ in cyclic order (at least one on every open arc between consecutive contact points). Take pairwise disjoint (except at $o$) open convex triangular sectors $T_j \subset \D$ with vertices $o$ and $b_j$. Inside each $T_j$, pick $m_j \in T_j \setminus P_D$ avoiding the countably many lines through $o$ and $P_D$ and through $b_j$ and $P_D$. The $N$ broken-line arcs $\sigma_j := [o, m_j] \cup [m_j, b_j] \subset T_j \setminus P_D$ meet only at $o$, avoid $P_D$, and cut $\overline{\D}$ into $N$ closed Jordan sectors separating every contact point's prime ends.
\item \emph{Outer annulus \textnormal{($q_D(D) \xrightarrow{\sim} \mathbb{A} := \{r_0 < |z| < 1\}$)}.} Pick $N \ge 2$ marked non-contact prime-end points $a_j = r_0 e^{i\theta_j}$ ($1 \le j \le N$, cyclic order) on $\{|z| = r_0\}$ (at least one on every open arc between consecutive contact points) and matching non-vertex, non-contact outer points $b_j = e^{i\phi_j}$ on $\{|z| = 1\}$ with $|\phi_j - \theta_j| < \min(\eta, \arccos r_0)$, where $\eta < \frac{1}{3}\min_{j \neq j'} |\theta_j - \theta_{j'}|$. Then each open straight segment $(a_j, b_j)$ lies strictly inside the open angular wedge $W_j = \{r_0 < r < 1,\, |\theta - \theta_j| < \eta\}$ (since $t \mapsto |(1-t)a_j + t b_j|^2$ has positive derivative at $t=0$ whenever $\cos(\phi_j - \theta_j) > r_0$, and is therefore strictly increasing on $[0,1]$). Choose a small open disk $D_j \subset W_j$ centered at the midpoint of $[a_j, b_j]$ so that every broken segment $[a_j, m] \cup [m, b_j]$ ($m \in D_j$) stays strictly inside $W_j$, and pick $m_j \in D_j \setminus P_D$ avoiding the countably many lines through $a_j$ and $P_D$ and through $b_j$ and $P_D$. Then $\sigma_j := [a_j, m_j] \cup [m_j, b_j] \subset W_j \setminus P_D$ are pairwise disjoint, avoid $P_D$, and cut $\overline{\mathbb{A}}$ into $N$ closed Jordan bricks separating every contact point's prime ends.
\end{itemize}
Pulling back via $q_D^{-1}$ yields clean arcs (Figure~\ref{fig:positive}(a)) in $D \setminus \bigcup_{\beta \in B_D} \widetilde{K}_\beta$. In the target component $D' \subset E' \setminus P_\alpha$, transfer the endpoint ordering via $\varphi_\alpha$ and $h|_{\partial E}$, draw matching clean arcs in $D'$ (with $P_{D'} = \emptyset$), and extend $h$ homeomorphically across each new arc pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gen_whyburn}]
If $A = \emptyset$, $S = \Cbar$ is already a Schottky set; if $|A| = 1$, Lemma~\ref{lem:finite_cluster} gives the global homeomorphism directly.

\smallskip
\noindent\emph{Finite disconnected case \textnormal{($2 \le |A| < \infty$)}.} Fix $z_0 \in U_{i_0} \subset K_1$, realize $K_1 \xrightarrow{\sim} P_1$ via Lemma~\ref{lem:finite_cluster}, decompose each complementary component of $\Cbar \setminus K_1 \leftrightarrow \Cbar \setminus P_1$ by the pocket case of Lemma~\ref{lem:pinch_split} into matched closed Jordan bricks with $1$-skeleton boundary homeomorphism $h$, and place the remaining clusters $A \setminus \{1\}$ sequentially in non-increasing inclusion order of $\widetilde{K}_\beta$ (outermost first) using Lemmas~\ref{lem:finite_cluster} and~\ref{lem:pinch_split}. Once all clusters are placed, extending $h|_{\partial E_r}$ across each empty brick $E_r \xrightarrow{\sim} E'_r$ via Sch\"onflies produces the global orientation-preserving homeomorphism $f\colon \Cbar \xrightarrow{\sim} \Cbar$.

\smallskip
\noindent\emph{Countably infinite case \textnormal{($A = \N$)}.} We perform a back-and-forth brick construction.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Stage~$0$.} Realize $K_1 \xrightarrow{\sim} P_1$ ($\varphi_1\colon K_1 \xrightarrow{\sim} P_1$) via Lemma~\ref{lem:finite_cluster}, fix $B(z_0, r_0) \subset U_{i_0} \subset K_1$, and apply the pocket case of Lemma~\ref{lem:pinch_split} to each complementary component of $\Cbar \setminus K_1 \leftrightarrow \Cbar \setminus P_1$ to obtain matched finite complexes of closed Jordan bricks $\{E_r^{(0)}\} \leftrightarrow \{E'_r{}^{(0)}\}$ with $1$-skeleton homeomorphism $h_0\colon \Sigma_0 \xrightarrow{\sim} \Sigma'_0$ agreeing with $\varphi_1$ on $\partial K_1$ and avoiding $\bigcup_{\beta \ge 2} \widetilde{K}_\beta$.
\item \emph{Stage $n \to n+1$.} Inductively maintain: (i) a finite placed set $A_n \supset \{1, \dots, n\}$ closed upward under enclosing ancestors ($\beta \in A_n,\, \widetilde{K}_\beta \subsetneq \widetilde{K}_\gamma \implies \gamma \in A_n$); (ii) pairwise disjoint round circle packings $\{P_\alpha\}_{\alpha \in A_n}$ with homeomorphisms $\varphi_\alpha\colon K_\alpha \xrightarrow{\sim} P_\alpha$; and (iii) matched finite brick complexes $\{E_r^{(n)}\} \leftrightarrow \{E'_r{}^{(n)}\}$ decomposing $\Cbar \setminus \bigcup_{\alpha \in A_n} K_\alpha \leftrightarrow \Cbar \setminus \bigcup_{\alpha \in A_n} P_\alpha$ with orientation-preserving $1$-skeleton homeomorphism $h_n\colon \Sigma_n \xrightarrow{\sim} \Sigma'_n$ agreeing with $\varphi_\alpha$ on $\partial K_\alpha$, avoiding $\bigcup_{\beta \notin A_n} \widetilde{K}_\beta$, and having brick chordal diameter $< 2^{-n}$ in both domain and target (for $n \ge 1$).
\begin{enumerate}[label=\normalfont(\arabic*),leftmargin=1.4em]
\item \emph{Ancestor-closed outermost-first placement.} Set $S_{n+1} := A_n \cup \{n+1\} \cup \{\beta \notin A_n : \diam_\chi(\widetilde{K}_\beta) \ge 2^{-(n+3)}\}$ (finite by~(F2) and Lemma~\ref{lem:moore_bricks}(1)), and close upward under all enclosing ancestors:
\[
A_{n+1} \;:=\; S_{n+1} \;\cup\; \bigl\{\gamma \notin A_n : \exists\,\beta \in S_{n+1},\; \widetilde{K}_\beta \subsetneq \widetilde{K}_\gamma\bigr\},
\]
which remains finite by Lemma~\ref{lem:moore_bricks}(2). Order $A_{n+1} \setminus A_n = (\beta_1, \dots, \beta_s)$ in non-increasing inclusion order (outermost first: $\widetilde{K}_{\beta_p} \subsetneq \widetilde{K}_{\beta_q} \implies q < p$). When placing $\beta_p$, every enclosing ancestor is already placed, so $\widetilde{K}_{\beta_p}$ is inclusion-maximal among remaining unplaced hulls inside its unique brick $E$. Place $P_{\beta_p} \subset \inter(E')$ via Lemma~\ref{lem:finite_cluster} (preserving $F_{\mathrm{out}} \ni z_0$, with $\diam_\chi(P_{\beta_p}) < 2^{-(n+3)}$), split $E \setminus K_{\beta_p} \leftrightarrow E' \setminus P_{\beta_p}$ via Lemma~\ref{lem:pinch_split}, and extend $h$ onto the new arcs (marking each new boundary cut endpoint on the adjacent brick).
\item \emph{Edge subdivision.} Subdivide every shared boundary edge $e \leftrightarrow h(e)$ (avoiding contact points) so every edge segment has chordal diameter $< 2^{-(n+2)}$ in both domain and target.
\item \emph{Domain mesh $< 2^{-(n+1)}$.} Every unplaced $\widetilde{K}_\beta$ ($\beta \notin A_{n+1}$) now satisfies $\diam_\chi(\widetilde{K}_\beta) < 2^{-(n+3)}$. Apply Lemma~\ref{lem:moore_bricks}(3) ($\varepsilon = 2^{-(n+1)}$) to each domain brick $E$ (including all contact points on $\partial E$ among the marked vertices, and marking any new boundary vertices on adjacent bricks), mirror the combinatorial subdivision inside $E'$, and extend $h$ across all new interior edges.
\item \emph{Target mesh $< 2^{-(n+1)}$.} For each target brick $E'$ still having $\diam_\chi(E') \ge 2^{-(n+1)}$, impose a straight $p \times q$ grid subdivision of $E' \cong [0,1]^2$ (avoiding marked vertices and contact points on $\partial E'$) of mesh $< 2^{-(n+1)}$, and transfer any new boundary vertices back to $\partial E$ via $h^{-1}|_{\partial E'}$ (marking them on adjacent bricks). Choosing a Sch\"onflies identification $q_E(E) \cong [0,1]^2$ matching the transferred boundary vertices, mirror the $p \times q$ grid inside $[0,1]^2 \setminus P_E$ by placing all interior grid vertices in $(0,1)^2 \setminus P_E$ and routing each grid segment as a $2$-segment broken arc avoiding $P_E$ inside a narrow neighborhood of that straight segment (disjoint except at shared grid vertices), then pull back via $q_E^{-1}$ and extend $h$ across all new edges to obtain $h_{n+1}\colon \Sigma_{n+1} \xrightarrow{\sim} \Sigma'_{n+1}$.
\end{enumerate}
\end{itemize}

\smallskip
\noindent\emph{Convergence, bijectivity, and continuity.} Define $f|_{K_\alpha} := \varphi_\alpha$. For $x \in \Cbar \setminus \bigcup_{\alpha=1}^\infty K_\alpha$, let $\St_n(x)$ (respectively, $\St'_n(x)$) be the union of all Stage-$n$ domain (respectively, matching target) bricks containing $x$. Because Stage $n+1$ refines Stage~$n$ and every brick has diameter $< 2^{-n}$, $\{\St'_n(x)\}_{n \ge 1}$ is a decreasing sequence of compact connected sets of diameter $\le 2^{-(n-1)} \to 0$, intersecting in a unique point $f(x)$ (agreeing with $h_n(x)$ whenever $x \in \Sigma_n$).

For any $x \notin \bigcup_\beta K_\beta$ and fixed $\alpha \in A_m$, we have $\dist_\chi(x, K_\alpha) > 0$, so for $2^{-n} < \frac{1}{2}\dist_\chi(x, K_\alpha)$ no brick in $\St_n(x)$ meets $K_\alpha$, hence no brick in $\St'_n(x)$ meets $P_\alpha$, proving $f(x) \notin P_\alpha$. Defining $g$ symmetrically from target to domain ($\varphi_\alpha^{-1}$ on $P_\alpha$ and $\bigcap_n \St_n^{\mathrm{dom}}(y)$ outside $\bigcup P_\alpha$), shared boundary edges guarantee that $\St_n^{\mathrm{dom}}(y)$ is connected of diameter $\le 2^{-(n-1)} \to 0$, giving $g \circ f = \mathrm{id}$ and $f \circ g = \mathrm{id}$.

Continuity of $f$ is immediate at every $x \notin \bigcup_\alpha K_\alpha$, since $\inter(\St_n(x))$ is an open neighborhood of $x$ mapped into $\St'_n(x)$ (diameter $\le 2^{-(n-1)}$). At any $p \in \partial K_\alpha$ ($\alpha \in A_{n_0}$, including contact points $p \in \overline{U_i} \cap \overline{U_j}$), because no clean cut ever terminates at a contact point, for every $n \ge n_0$ the union $K_\alpha \cup \St_n(p)$ (consisting of $K_\alpha$ and the finitely many---at most two at a contact point---Stage-$n$ bricks abutting $p$) contains an open neighborhood of $p$ mapped into $\varphi_\alpha(B_\delta(p) \cap K_\alpha) \cup \St'_n(p)$, whose diameter around $\varphi_\alpha(p)$ shrinks to~$0$ as $\delta \to 0$ and $n \to \infty$. By symmetry $g = f^{-1}$ is continuous everywhere, so $f\colon \Cbar \xrightarrow{\sim} \Cbar$ is an orientation-preserving homeomorphism mapping $S$ onto the Schottky set $\Cbar \setminus \bigcup_{i \in I} B_i$.
\end{proof}

\needspace{5\baselineskip}
\subsection{Infinite contact flowers \texorpdfstring{$K_{1,\infty}$}{K\_\{1,infty\}}}\label{subsec:flower}

\begin{proof}[Proof of Theorem~\ref{thm:flower}]
\emph{Step 1: Normalize $U_0 = \D$.} By the Sch\"onflies theorem we may assume $U_0 = \D$, so $\{U_n\}_{n \ge 1}$ lie in $\Cbar \setminus \overline{\D}$ with pairwise disjoint closures, $\overline{U_n} \cap \overline{\D} = \{p_n\}$ (all $p_n \in S^1$ distinct by~(2)), and $\diam_\chi(U_n) \to 0$ by~(3).

\smallskip
\noindent\emph{Step 2: Inductive pinched Jordan neighborhoods $\{W_n\}_{n \ge 1}$.} We inductively construct open Jordan regions $W_n \subset \Cbar \setminus \overline{\D}$ such that for every $n \ge 1$:
\begin{itemize}[leftmargin=1.5em]
\item $\overline{U_n} \setminus \{p_n\} \subset W_n$ and $\overline{W_n} \cap \overline{\D} = \{p_n\}$;
\item $\overline{W_n} \cap \overline{W_j} = \emptyset$ ($1 \le j < n$) and $\overline{W_n} \cap \overline{U_k} = \emptyset$ ($k > n$);
\item $\diam_\chi(W_n) < 2\diam_\chi(U_n)$ (hence $\diam_\chi(W_n) \to 0$ by~(3)).
\end{itemize}
At step $n$, set $K_n := \overline{\D} \cup \bigcup_{j < n} \overline{W_j} \cup \bigcup_{k > n} \overline{U_k}$ and $\Omega_n := \Cbar \setminus K_n$. Because $\{\overline{W_j}\}_{j < n} \cup \{\overline{U_k}\}_{k > n}$ is a null family of pairwise disjoint closed Jordan disks each meeting $\overline{\D}$ at a distinct point of $S^1$, $K_n$ is a compact, connected, locally connected Peano continuum. Applying Moore's theorem \cite{Moore1925} to the null cell-like decomposition $\{\overline{W_j}\}_{j < n} \cup \{\overline{U_k}\}_{k > n}$ gives a quotient map $Q_n\colon \Cbar \twoheadrightarrow \Cbar$ mapping $\overline{\D}$ homeomorphically onto a closed Jordan disk $Q_n(\overline{\D})$ and $\Omega_n$ homeomorphically onto $\Cbar \setminus Q_n(\overline{\D})$, so $\Omega_n$ is connected and simply connected. Let $\psi_n\colon \D \xrightarrow{\sim} \Omega_n$ be a Riemann map; by Carath\'eodory's theorem \cite{Caratheodory1913,Pommerenke1992}, $\psi_n$ extends continuously to $\overline{\D} \to \overline{\Omega_n}$.

We claim that $\psi_n^{-1}(p_n) = \{\zeta_n\}$ is a singleton. Otherwise there exist distinct $\zeta_1 \neq \zeta_2 \in \partial\D$ with $\psi_n(\zeta_1) = \psi_n(\zeta_2) = p_n$. Joining $\zeta_1, \zeta_2$ by the hyperbolic geodesic $\gamma \subset \D$ yields a Jordan curve $J := \psi_n(\gamma) \cup \{p_n\}$ meeting $K_n$ only at $p_n$. Since $K_n \setminus \{p_n\}$ is connected ($S^1 \setminus \{p_n\}$ is connected and every $\overline{W_j}, \overline{U_k}$ attaches to $S^1 \setminus \{p_n\}$), it lies wholly in one component of $\Cbar \setminus J$. Hence one of the two open arcs of $\partial\D \setminus \{\zeta_1, \zeta_2\}$ maps under $\psi_n$ into $K_n \cap J = \{p_n\}$. By the Schwarz reflection principle, a holomorphic map on $\D$ extending continuously to $\overline{\D}$ cannot be constant on a non-degenerate open boundary arc without being constant on $\D$, a contradiction.

Set $A_n := \psi_n^{-1}(\overline{U_n} \setminus \{p_n\}) \subset \D$ and $\overline{A_n} := A_n \cup \{\zeta_n\} \subset \overline{\D}$. Extending $\psi_n^{-1}|_{\overline{U_n} \setminus \{p_n\}}$ by $p_n \mapsto \zeta_n$ yields a continuous bijection $\overline{U_n} \to \overline{A_n}$ (if $y_m \in \overline{U_n} \setminus \{p_n\} \to p_n$, any cluster point $z \in \overline{\D}$ of $\psi_n^{-1}(y_m)$ satisfies $\psi_n(z) = p_n$, hence $z = \zeta_n$), so $\overline{A_n}$ is a closed Jordan disk in $\overline{\D}$ meeting $\partial\D$ solely at $\{\zeta_n\}$. Its complement $G_n := \D \setminus \overline{A_n}$ is connected and simply connected with locally connected boundary $\partial G_n = \partial\D \cup \partial A_n$. Let $\eta_n\colon \D \xrightarrow{\sim} G_n$ be a Riemann map, extending continuously to $\overline{\D} \to \overline{G_n}$. For every $x \in \partial G_n \setminus \{\zeta_n\}$, $(\Cbar \setminus G_n) \setminus \{x\}$ is connected, so the same cross-cut and Schwarz reflection argument yields $|\eta_n^{-1}(x)| = 1$. Since $\partial G_n \setminus \{\zeta_n\} = (\partial A_n \setminus \{\zeta_n\}) \sqcup (\partial\D \setminus \{\zeta_n\})$ has exactly two connected components (each an open interval), $\eta_n^{-1}(\zeta_n) = \{\xi_-, \xi_+\}$ consists of two points, and the two open arcs $\alpha_n, \beta_n$ of $\partial\D \setminus \{\xi_-, \xi_+\}$ map homeomorphically onto $\partial A_n \setminus \{\zeta_n\}$ and $\partial\D \setminus \{\zeta_n\}$ respectively.

Pre-composing $\eta_n$ with a M\"obius automorphism of $\D$, assume $\xi_- = -1$, $\xi_+ = +1$, and $\alpha_n = \{e^{i\theta} : 0 < \theta < \pi\}$. For $s \in (0,1)$, let $\sigma_s \subset \D$ be the circular arc from $-1$ to $+1$ through $+is$, and let $L_s \subset \overline{\D}$ be the closed lens bounded by $\alpha_n$ and $\sigma_s$. As $s \uparrow 1$, $L_s$ shrinks uniformly onto $\overline{\alpha_n}$. By uniform continuity of $\psi_n \circ \eta_n\colon \overline{\D} \to \overline{\Omega_n}$, choose $s \in (0,1)$ so that every point of $(\psi_n \circ \eta_n)(L_s)$ lies within chordal distance $< \frac{1}{2}\diam_\chi(U_n)$ of $\partial U_n$. Then $C_n := \eta_n(\sigma_s) \cup \{\zeta_n\}$ is a Jordan curve in $\overline{\D}$ meeting $\partial\D$ solely at $\zeta_n$ and avoiding $\overline{A_n} \setminus \{\zeta_n\}$; its interior $H_n := A_n \cup \eta_n(\inter(L_s)) \subset \D$ maps homeomorphically via $\psi_n$ onto an open Jordan region $W_n := \psi_n(H_n) \subset \Omega_n$ satisfying $\overline{U_n} \setminus \{p_n\} \subset W_n$, $\overline{W_n} \cap K_n = \{p_n\}$, and $\diam_\chi(W_n) < \diam_\chi(U_n) + 2\cdot\frac{1}{2}\diam_\chi(U_n) = 2\diam_\chi(U_n)$.

\smallskip
\noindent\emph{Step 3: Round model, boundary fibers, and global prime-end matching.} Choose radii $r_n \to 0$ inductively so that the open round disks $V_n$ externally tangent to $\D$ at $p_n$ of radius $2r_n$ have pairwise disjoint closures with $\diam_\chi(V_n) \to 0$, and let $D_n \subset V_n$ be the round disk externally tangent to $\D$ at $p_n$ of radius $r_n$. Set $K_W := \overline{\D} \cup \bigcup_{n \ge 1} \overline{W_n}$, $K_V := \overline{\D} \cup \bigcup_{n \ge 1} \overline{V_n}$, $\Omega_W := \Cbar \setminus K_W$, and $\Omega_V := \Cbar \setminus K_V$. By the same Peano-continuum and Moore-quotient argument as in Step~2, both $\Omega_W$ and $\Omega_V$ are connected and simply connected with locally connected boundaries, so orientation-preserving Riemann maps $\phi_W\colon \D \xrightarrow{\sim} \Omega_W$ and $\phi_V\colon \D \xrightarrow{\sim} \Omega_V$ extend continuously to $\overline{\D}$.

For every $x \in (\partial\D \setminus \{p_m\}_{m \ge 1}) \cup \bigcup_{m \ge 1} (\partial W_m \setminus \{p_m\})$, $K_W \setminus \{x\}$ is connected, so the cross-cut and Schwarz reflection argument gives $|\phi_W^{-1}(x)| = 1$. For each $n \ge 1$, removing $p_n$ disconnects $K_W$ into exactly two connected components $C_n^{(1)} := \overline{W_n} \setminus \{p_n\}$ and $C_n^{(2)} := K_W \setminus \overline{W_n}$, both meeting $\partial\Omega_W \setminus \{p_n\}$. Hence $|\phi_W^{-1}(p_n)| = 1$ is impossible because $S^1 \setminus \{\text{pt}\}$ is connected whereas its continuous image $\partial\Omega_W \setminus \{p_n\}$ is disconnected. Conversely, if there existed three distinct preimages $\zeta_1, \zeta_2, \zeta_3 \in S^1$ with $\phi_W(\zeta_j) = p_n$, then the images $\gamma_j := \phi_W([0,\zeta_j])$ of the three radial spokes would cut $\Cbar$ into three disjoint open sectors $S_1, S_2, S_3$; each sector would have to intersect $K_W \setminus \{p_n\}$ (otherwise the corresponding open arc of $S^1 \setminus \{\zeta_1,\zeta_2,\zeta_3\}$ would map constantly to $p_n$, violating Schwarz reflection), yet the two connected components $C_n^{(1)}, C_n^{(2)}$ miss $\gamma_1 \cup \gamma_2 \cup \gamma_3$ and thus meet at most two sectors, a contradiction. Therefore $\phi_W^{-1}(p_n) = \{a_n, b_n\}$ consists of exactly two points, splitting $S^1 \setminus \{a_n, b_n\}$ into two open arcs mapping onto $\partial W_n \setminus \{p_n\}$ and $\partial\Omega_W \cap C_n^{(2)}$ respectively. Let $I_n = (a_n, b_n) \subset S^1$ (oriented counterclockwise from $a_n$ to $b_n$) be the open arc mapping onto $\partial W_n \setminus \{p_n\}$; the arcs $\{I_n\}_{n \ge 1}$ are pairwise disjoint. Symmetrically, $J_n := \phi_V^{-1}(\partial V_n \setminus \{p_n\}) = (a'_n, b'_n) \subset S^1$ are pairwise disjoint open arcs with $\phi_V^{-1}(p_n) = \{a'_n, b'_n\}$.

Define continuous monotone surjections $\pi_W, \pi_V\colon S^1 \twoheadrightarrow \partial\D$ by $\pi_W(\zeta) := \phi_W(\zeta)$ on $S^1 \setminus \bigcup_n I_n$ and $\pi_W(\overline{I_n}) := \{p_n\}$ (and identically for $\pi_V$ with $\overline{J_n} \mapsto \{p_n\}$). Because $\phi_W, \phi_V$ are orientation-preserving onto exterior domains of $\overline{\D}$, equipping $\partial\D$ with its exterior (clockwise) orientation makes both $\pi_W$ and $\pi_V$ orientation-preserving monotone surjections with identically indexed fibers (singletons over $x \notin \{p_n\}$ and counterclockwise closed arcs $\overline{I_n} \leftrightarrow \overline{J_n}$ over each $p_n$). Define $\gamma\colon S^1 \to S^1$ by $\gamma(\zeta) := \pi_V^{-1}(\pi_W(\zeta))$ on $S^1 \setminus \bigcup_n \overline{I_n}$ and mapping each $\overline{I_n} = [a_n, b_n]$ affinely in arc length onto $\overline{J_n} = [a'_n, b'_n]$ ($a_n \mapsto a'_n$, $b_n \mapsto b'_n$). Since $\pi_W$ and $\pi_V$ induce the exact same cyclic order on fibers, $\gamma$ is an orientation-preserving homeomorphism of $S^1$ satisfying $\phi_V \circ \gamma = \phi_W$ on $S^1 \setminus \bigcup_n I_n$.

\smallskip
\noindent\emph{Step 4: Global extension and continuity.} Extend $\gamma$ radially to a homeomorphism $\Gamma\colon \overline{\D} \xrightarrow{\sim} \overline{\D}$ and set $f|_{\Omega_W} := \phi_V \circ \Gamma \circ \phi_W^{-1}\colon \Omega_W \xrightarrow{\sim} \Omega_V$. By Step~3, $f$ extends continuously to $\overline{\Omega_W} \to \overline{\Omega_V}$, fixing $\partial\D$ pointwise and mapping each $\partial W_n \xrightarrow{\sim} \partial V_n$ orientation-preservingly with $f(p_n) = p_n$. On each pinched annulus $W_n \setminus \overline{U_n}$ (connected, simply connected, boundary $\partial W_n \cup \partial U_n$ meeting only at $p_n$), apply the Step~2 Riemann maps $\alpha_n\colon \D \xrightarrow{\sim} W_n \setminus \overline{U_n}$ and $\beta_n\colon \D \xrightarrow{\sim} V_n \setminus \overline{D_n}$ sending $\pm 1 \mapsto p_n$, upper semicircle onto $\partial W_n \setminus \{p_n\}$ (respectively, $\partial V_n \setminus \{p_n\}$), and lower semicircle onto $\partial U_n \setminus \{p_n\}$ (respectively, $\partial D_n \setminus \{p_n\}$). Extend the induced upper-semicircle homeomorphism by the identity on the lower semicircle and radially across $\overline{\D}$ to obtain $f_n\colon \overline{W_n} \setminus U_n \xrightarrow{\sim} \overline{V_n} \setminus D_n$ agreeing with $f|_{\partial W_n}$, fill $U_n \xrightarrow{\sim} D_n$ via Sch\"onflies, and set $f|_{\overline{\D}} := \mathrm{id}$.

The resulting bijection $f\colon \Cbar \to \Cbar$ maps $U_0 \mapsto \D$ and $U_n \mapsto D_n$. Continuity is immediate on $\D$, $\Omega_W$, and $\overline{W_n} \setminus \{p_n\}$. At any $x \in \partial\D$, any sequence $x_k \to x$ lying in $\overline{\D}$, $\overline{\Omega_W}$, or a fixed $\overline{W_m}$ maps to $f(x_k) \to f(x) = x$; if $x_k \in \overline{W_{n_k}}$ with $n_k \to \infty$, then $\chi(p_{n_k}, x) \le \diam_\chi(W_{n_k}) + \chi(x_k, x) \to 0$ and hence $\chi(f(x_k), x) \le \diam_\chi(V_{n_k}) + \chi(p_{n_k}, x) \to 0$. Being a continuous bijection of the compact Hausdorff space $\Cbar$, $f$ is a homeomorphism carrying $S$ onto a Schottky set (Figure~\ref{fig:positive}(b)).
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, >=Latex]
\begin{scope}[shift={(3.10, 2.55)}]
  \node[font=\bfseries\small, anchor=center] at (0.0, 2.70) {(a) Finite-cluster pinch-splitting (Thm.~\ref{thm:gen_whyburn})};
  \fill[black!4!white, rounded corners=6pt] (-2.65,-2.05) rectangle (2.65,2.15);
  \draw[black!75, line width=0.95pt, rounded corners=6pt] (-2.65,-2.05) rectangle (2.65,2.15);
  \node[font=\scriptsize\bfseries, anchor=north west] at (-2.52, 2.02) {Brick $E$};

  \def\rA{0.65}
  \coordinate (C1) at (0.00, 0.72);
  \coordinate (C2) at (-0.65, -0.405);
  \coordinate (C3) at (0.65, -0.405);
  \coordinate (C4) at (1.58, 0.13);
  \filldraw[fill=green!20!white, draw=green!45!black, line width=0.8pt] (C1) circle (\rA);
  \filldraw[fill=green!20!white, draw=green!45!black, line width=0.8pt] (C2) circle (\rA);
  \filldraw[fill=green!20!white, draw=green!45!black, line width=0.8pt] (C3) circle (\rA);
  \filldraw[fill=green!20!white, draw=green!45!black, line width=0.8pt] (C4) circle (0.423);

  \fill[red!75!black] (-0.325, 0.157) circle (1.8pt);
  \fill[red!75!black] (0.325, 0.157) circle (1.8pt);
  \fill[red!75!black] (0.00, -0.405) circle (1.8pt);
  \fill[red!75!black] (1.213, -0.080) circle (1.8pt);

  \draw[blue!70!black, line width=0.85pt, dashed] (0.00, 1.37) -- (0.18, 1.72) -- (0.00, 2.15);
  \draw[blue!70!black, line width=0.85pt, dashed] (0.85, 0.21) -- (1.05, 1.25) -- (1.10, 2.15);
  \draw[blue!70!black, line width=0.85pt, dashed] (-1.22, -0.72) -- (-1.90, -0.95) -- (-2.65, -0.82);
  \draw[blue!70!black, line width=0.85pt, dashed] (0.65, -1.055) -- (0.85, -1.55) -- (0.68, -2.05);
  \draw[blue!70!black, line width=0.85pt, dashed] (1.96, 0.30) -- (2.28, 0.50) -- (2.65, 0.40);

  \coordinate (Hub) at (0.00, -0.04);
  \fill[blue!70!black] (Hub) circle (1.5pt);
  \draw[blue!70!black, line width=0.7pt, dashed] (Hub) -- (0.00, 0.07);
  \draw[blue!70!black, line width=0.7pt, dashed] (Hub) -- (-0.11, -0.14);
  \draw[blue!70!black, line width=0.7pt, dashed] (Hub) -- (0.11, -0.14);

  \fill[black!55] (-1.65, 1.15) circle (0.11);
  \fill[black!55] (-1.75, 0.25) circle (0.09);
  \fill[black!55] (-0.95, -1.52) circle (0.10);
  \fill[black!55] (1.85, -1.35) circle (0.11);
  \fill[black!55] (1.82, 1.38) circle (0.10);
  \node[font=\tiny, text=black!65] at (-1.65, 1.42) {$\widetilde{K}_\beta$};
  \node[font=\tiny\bfseries, text=green!35!black] at (0.0, 0.78) {$K_\alpha$};
  \node[font=\tiny, text=blue!70!black] at (1.95, 1.88) {clean cuts};
  \node[font=\scriptsize, text=black!80] at (0, -2.42) {Cuts avoid $\widetilde{K}_\beta$ and separate prime ends of contacts};
\end{scope}

\begin{scope}[shift={(12.05, 2.55)}]
  \node[font=\bfseries\small, anchor=center] at (0.25, 2.70) {(b) Infinite contact flower $K_{1,\infty}$ (Thm.~\ref{thm:flower})};
  \begin{scope}[shift={(-1.75, 0.05)}]
    \filldraw[fill=blue!14!white, draw=blue!60!black, line width=0.8pt] (0,0) circle (0.85);
    \node[font=\scriptsize\bfseries, text=blue!55!black] at (0,0) {$U_0=\mathbb{D}$};
    \foreach \ang/\len/\wid in {22/0.58/0.20, 72/0.52/0.19, 128/0.50/0.18, 182/0.44/0.15, 226/0.37/0.13, 264/0.31/0.11, 294/0.24/0.085, 318/0.18/0.062, 336/0.13/0.045, 350/0.095/0.032} {
      \begin{scope}[rotate=\ang]
        \draw[orange!75!black, dashed, line width=0.52pt, fill=orange!10!white]
          (0.85, 0) .. controls (0.85+0.25*\len, 1.30*\wid) and (0.85+1.12*\len, 1.20*\wid) .. (0.85+1.18*\len, 0)
                    .. controls (0.85+1.12*\len, -1.20*\wid) and (0.85+0.25*\len, -1.30*\wid) .. (0.85, 0);
        \draw[green!45!black, line width=0.52pt, fill=green!22!white]
          (0.85, 0) .. controls (0.85+0.25*\len, 0.82*\wid) and (0.85+0.90*\len, 0.76*\wid) .. (0.85+0.93*\len, 0)
                    .. controls (0.85+0.90*\len, -0.76*\wid) and (0.85+0.25*\len, -0.82*\wid) .. (0.85, 0);
        \fill[red!75!black] (0.85, 0) circle (1.05pt);
      \end{scope}
    }
    \node[font=\tiny, text=orange!75!black] at (1.35, 0.92) {$W_n$};
    \node[font=\tiny, text=green!38!black] at (0.30, 1.54) {$U_n$};
  \end{scope}

  \draw[-{Latex[length=2.4mm]}, line width=1.1pt, black!75] (0.00, 0.05) -- (0.78, 0.05) node[midway, above, font=\scriptsize] {$f$};

  \begin{scope}[shift={(2.20, 0.05)}]
    \filldraw[fill=blue!14!white, draw=blue!60!black, line width=0.8pt] (0,0) circle (0.74);
    \node[font=\scriptsize\bfseries, text=blue!55!black] at (0,0) {$\mathbb{D}$};
    \foreach \ang/\rad in {22/0.21, 72/0.19, 128/0.18, 182/0.15, 226/0.13, 264/0.105, 294/0.082, 318/0.062, 336/0.044, 350/0.030} {
      \begin{scope}[rotate=\ang]
        \draw[orange!75!black, dashed, line width=0.48pt, fill=orange!10!white] (0.74+1.38*\rad, 0) circle (1.38*\rad);
        \draw[green!45!black, line width=0.52pt, fill=green!22!white] (0.74+\rad, 0) circle (\rad);
        \fill[red!75!black] (0.74, 0) circle (1.05pt);
      \end{scope}
    }
    \node[font=\tiny, text=orange!75!black] at (0.85, 1.24) {$V_n$};
    \node[font=\tiny, text=green!38!black] at (-1.05, 1.12) {$D_n$};
  \end{scope}
  \node[font=\scriptsize, text=black!80] at (0.35, -2.42) {Pinched neighborhoods $W_n \xrightarrow{\sim} V_n$ match prime ends};
\end{scope}
\end{tikzpicture}
}
\caption{(a)~Pinch-splitting an inclusion-maximal finite contact cluster $K_\alpha$ inside a Jordan brick $E$ (Lemma~\ref{lem:pinch_split}, Theorem~\ref{thm:gen_whyburn}): clean Moore-quotient cuts (blue dashed) avoid all remaining filled hulls $\widetilde{K}_\beta$ and separate the at most two prime ends of every contact point (red dots) into distinct bricks. (b)~Uniformizing an infinite contact flower $K_{1,\infty}$ (Theorem~\ref{thm:flower}): accumulating Jordan petals $U_n$ enclosed in pairwise disjoint pinched neighborhoods $W_n$ are mapped via prime-end cyclic-order matching onto round disks $D_n \subset V_n$.}
\label{fig:positive}
\end{figure}

\begin{remark}
Non-local-connectivity of the contact closure is not an obstruction to being topologically Schottky: a chain of tiny externally tangent round disks following the topologist's sine curve $y = \sin(1/x)$ ($x \in (0,1]$) already satisfies (1)--(3) and is itself a Schottky set whose accumulation set is the segment $\{0\} \times [-1,1]$.
\end{remark}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:chains}--\ref{thm:flower} resolve Ntalampekos's Problem~3.15 in the negative while charting a sharp structural map of topological Schottky uniformization:
\begin{itemize}[leftmargin=1.5em]
\item For \emph{finite contact clusters}, the Generalized Whyburn theorem (Theorem~\ref{thm:gen_whyburn}) and the parallel-chain threshold (Theorem~\ref{thm:chains}) show that vanishing cluster diameters $\diam_\chi(K_\alpha) \to 0$ is sufficient (and cannot be omitted), while unbounded-degree stars $K_{1,\infty}$ (Theorem~\ref{thm:flower}) show that infinite vertex degree alone poses no obstruction.
\item For \emph{infinite contact graphs with countable accumulation sets}, universal vertex-modulus finiteness and VEL-parabolicity (Theorem~\ref{thm:universal_obstructions}) govern the negative side across all graphs, and VEL-parabolicity is both necessary and sufficient for subdivided binary trees at a point end (Theorem~\ref{thm:binary_tree}) and for all finitely-ended arbitrary-degree planar triangulations and standard Apollonian gaskets (Theorem~\ref{thm:finitely_ended}).
\item For \emph{end-space topology}, Theorem~\ref{thm:dichotomy} draws a sharp dividing line between countable compact sets $K$ (where grafting a hyperbolic $T_7$ end onto an isolated point yields bounded-degree non-Schottky triangulations and gaskets for every countable compact $K$) and uncountable Cantor end-spaces (which explicitly realize VEL-hyperbolic binary trees and $8$-regular strongly transient triangulations with Apollonian gaskets).
\end{itemize}

The full topological characterization of all Schottky sets requested by Ntalampekos's Problem~1.2 \cite{Ntalampekos2026a} remains open, and two natural frontiers emerge directly from our results:

\begin{enumerate}[label=\normalfont\arabic*.,leftmargin=1.6em]
\item \emph{Sufficiency of vertex-modulus criteria for general countably-accumulating graphs.} Motivated by Theorems~\ref{thm:binary_tree}, \ref{thm:universal_obstructions}, and~\ref{thm:finitely_ended}, we propose the following conjecture for the countable-accumulation regime.

\begin{conjecture}\label{conj:countable_sufficiency}
Let $\mathcal{U} = \{U_i\}_{i \in I}$ be a null family of pairwise disjoint open Jordan regions in $\Cbar$ satisfying \textnormal{(1)--(3)} whose contact graph $G(\mathcal{U})$ is connected and has a countable compact accumulation set $K$ disjoint from $\bigcup_{i \in I} \overline{U_i}$. If $G(\mathcal{U})$ is VEL-parabolic and $\Mod_V(\Gamma_{\mathrm{ch}}(E,F)) < \infty$ for all disjoint compact $E, F \subset \Cbar$, then $S = \Cbar \setminus \bigcup_{i \in I} U_i$ is topologically Schottky.
\end{conjecture}

\item \emph{Prescribed boundary quotients onto non-degenerate continua.} By He--Schramm \cite[Theorem~1.2]{HeSchramm1995b}, every VEL-hyperbolic disk triangulation (such as $T_7$) admits a locally finite univalent circle packing whose carrier is any prescribed simply connected domain $A \subsetneq \Cbar$ with non-degenerate boundary, such as a slit sphere $\Cbar \setminus \gamma$ (normalized via a M\"obius transformation so $\infty \notin A$). Determining precisely which continuous quotient identifications $\pi\colon \partial\D \twoheadrightarrow J$ onto a non-degenerate arc or continuum $J$ match the prime-end boundary correspondence of a round circle packing---so that the resulting quotient set $S_J$ is sphere-homeomorphic to a Schottky set (alongside characterizing general Cantor end-space families beyond the existential examples of Theorem~\ref{thm:dichotomy}(b))---remains a compelling open problem.
\end{enumerate}

\appendix

\section{An elementary proof of the Ring Lemma and dual modulus arguments}\label{app:ring_lemma}

For completeness, we record a self-contained proof of the Rodin--Sullivan Ring Lemma \cite{RodinSullivan1987} and the resulting independent geometric and conformal-modulus proofs of Theorem~\ref{thm:gasket} and Proposition~\ref{prop:hex_cylinders}.

\begin{proposition}[Rodin--Sullivan Ring Lemma \cite{RodinSullivan1987}]\label{prop:ring_lemma}
For every integer $d \ge 3$, there exists a constant $c_d > 0$ such that whenever an open Euclidean disk $B_0$ of radius $r_0$ is surrounded in cyclic order around $\partial B_0$ by a closed chain of $d$ pairwise disjoint open disks $B_1, \dots, B_d$ tangent to $B_0$ and to $B_{i+1}$ \textnormal{(indices modulo $d$)}, their radii satisfy $r_i \ge c_d r_0$ for all $1 \le i \le d$.
\end{proposition}

\begin{proof}
Normalize $B_0 = \D$ ($r_0 = 1$). Suppose for contradiction that a sequence of $d$-flowers has $\min_i r_i^{(m)} \to 0$. Passing to a subsequence, assume $r_i^{(m)} \to r_i^* \in [0,\infty]$ and the tangency points $p_i^{(m)} \in \partial\D$ converge to $p_i^* \in \partial\D$. Setting $s_i^{(m)} := r_i^{(m)}/(1 + r_i^{(m)})$, the law of cosines gives $\sin(\alpha_i^{(m)}/2) = \sqrt{s_i^{(m)} s_{i+1}^{(m)}}$ for the central angle $\alpha_i^{(m)}$ between $p_i^{(m)}$ and $p_{i+1}^{(m)}$. Since $\sum_{i=1}^d \alpha_i^{(m)} = 2\pi$, at least two distinct indices have $r_i^* > 0$. Take a maximal contiguous cyclic block $a, \dots, b$ with $r_j^* = 0$; it is flanked by distinct indices $a-1 \neq b+1$ with $r_{a-1}^*, r_{b+1}^* > 0$ and $p_{a-1}^* = p_{b+1}^* =: p^*$. Choose $0 < \rho < \min(r_{a-1}^*, r_{b+1}^*)$ and set $q := (1+\rho)p^*$. For $i \in \{a-1, b+1\}$, letting $\theta_i^{(m)} \to 0$ be the angle between $p_i^{(m)}$ and $p^*$, the centers $z_i^{(m)} = (1 + r_i^{(m)})p_i^{(m)}$ satisfy
\[
|z_i^{(m)} - q|^2 - (r_i^{(m)})^2 \;=\; 2(1 + r_i^{(m)})(1 + \rho)\bigl(1 - \cos\theta_i^{(m)}\bigr) - 2r_i^{(m)}\rho + \rho^2.
\]
As $m \to \infty$, this expression converges to $\rho(\rho - 2r_i^*) < 0$ if $r_i^* < \infty$, and after dividing by $r_i^{(m)}$ converges to $-2\rho < 0$ if $r_i^* = \infty$. Hence for large $m$, $q \in B_{a-1}^{(m)} \cap B_{b+1}^{(m)}$, contradicting pairwise disjointness.
\end{proof}

\begin{proof}[Alternative proof of Theorem~\ref{thm:gasket} via Proposition~\ref{prop:ring_lemma}]
Suppose $f\colon \Cbar \to \Cbar$ maps $S_{\mathrm{gasket}}$ onto a Schottky set with round disks $B_v = B(z_v, r_v)$ for $v \in V(T_7)$, normalized so $f(\infty) = \infty$, $z_{v_0} = 0$, and $r_0 := r_{v_0} > 0$. Every $v \neq v_0$ satisfies $B_v \cap B(0, r_0) = \emptyset$, hence $|z_v| \ge r_0 + r_v > \max(r_0, r_v)$, and $|z_v| \to \infty$ as $v \to \infty$ in $T_7$. For $R > 2r_0$, define the finitely supported function
\[
h_R(v) \;:=\; \max\!\left(0,\; \min\!\left(1,\; 1 - \frac{\log(|z_v|/r_0)}{\log(R/r_0)}\right)\right) \quad (v \neq v_0), \qquad h_R(v_0) := 1.
\]
By Proposition~\ref{prop:ring_lemma} ($d = 7$), on the $7$ edges $v_0 \sim v$ we have $|z_v| = r_0 + r_v \le (1 + c_7^{-1})r_0$, so $|h_R(v_0) - h_R(v)| \le \frac{\log(1+c_7^{-1})}{\log(R/r_0)}$. On any edge $u \sim v$ with $u, v \neq v_0$ (without loss of generality $|z_u| \ge |z_v|$), either $|z_v| \ge R$ (so $h_R(u) = h_R(v) = 0$) or $|z_v| < R$, in which case $|z_u| \le |z_v| + r_u + r_v \le |z_v| + (1+c_7^{-1})r_v$ and $\log(1+t) \le t$ give
\[
|h_R(u) - h_R(v)| \;\le\; \frac{\log(|z_u|/|z_v|)}{\log(R/r_0)} \;\le\; \frac{1 + c_7^{-1}}{\log(R/r_0)}\cdot\frac{r_v}{|z_v|}.
\]
Every $v \neq v_0$ with $|z_v| < R$ satisfies $B_v \subset \{r_0 < |z| < 2R\}$ and $|z| < 2|z_v|$ on $B_v$, so disjointness yields
\[
\sum_{v \neq v_0,\, |z_v| < R} \frac{r_v^2}{|z_v|^2} \;\le\; \frac{4}{\pi}\int_{r_0 < |z| < 2R} \frac{dA(z)}{|z|^2} \;=\; 8\log\frac{2R}{r_0}.
\]
Because every vertex has degree~$7$, summing over $E(T_7)$ gives
\[
\sum_{\{u,v\} \in E(T_7)} (h_R(u) - h_R(v))^2 \;\le\; \frac{7\log^2(1+c_7^{-1}) + 56(1+c_7^{-1})^2\log(2R/r_0)}{\log^2(R/r_0)} \;\longrightarrow\; 0 \quad (R \to \infty),
\]
contradicting the discrete coarea lower bound~\eqref{eq:T7_coarea} ($\ge 1/14$).
\end{proof}

\begin{proof}[Alternative conformal-modulus proof of Proposition~\ref{prop:hex_cylinders}]
Suppose $f\colon \Cbar \to \Cbar$ maps $S$ onto a Schottky set, normalized by a M\"obius map so $f(U_A) = \{|z| < 1\}$ and $f(U_B) = \{|z| > R\}$ ($1 < R < \infty$). For each $n \ge 6$, consider the piecewise-linear center-triangle annulus $\widetilde{A}_n^{\mathrm{ctr}} \subset \{1 < |z| < R\}$ spanned by the interior layers $1 \le j \le L_n - 2$ of $H_n$ (each vertex in these layers has a full $6$-flower in $H_n$). Define the piecewise-affine potential $u$ on $\widetilde{A}_n^{\mathrm{ctr}}$ by $u(z_v) = \frac{j-1}{L_n - 3}$ on layer~$j$, interpolating linearly on each center triangle. By Proposition~\ref{prop:ring_lemma} ($d=6$), every center triangle $(v_1,v_2,v_3)$ in $\widetilde{A}_n^{\mathrm{ctr}}$ has pairwise radius ratios in $[c_6, c_6^{-1}]$; writing $r_1, r_2, r_3$ for the three disk radii, the law of cosines and Heron's formula give (trivially when $\alpha_{v_1} \ge \pi/2$, where $\cot\alpha_{v_1} \le 0$)
\[
\cot\alpha_{v_1} \;=\; \frac{r_1(r_1+r_2+r_3) - r_2 r_3}{2\sqrt{r_1 r_2 r_3(r_1+r_2+r_3)}} \;\le\; \frac{1}{2}\sqrt{\frac{r_1(r_1+r_2+r_3)}{r_2 r_3}} \;\le\; K_6 \;:=\; \frac{1}{2}\sqrt{c_6^{-2} + 2c_6^{-1}}.
\] By the cotangent formula for Dirichlet energy of piecewise-linear functions,
\[
\frac{1}{\Mod(\widetilde{A}_n^{\mathrm{ctr}})} \;\le\; \iint_{\widetilde{A}_n^{\mathrm{ctr}}} |\nabla u|^2\,dA \;\le\; \frac{2K_6 W_n}{L_n - 3} \;=\; \frac{2K_6}{n}.
\]
By monotonicity of conformal modulus, $\frac{1}{2\pi}\log R = \Mod(\{1 < |z| < R\}) \ge \Mod(\widetilde{A}_n^{\mathrm{ctr}}) \ge \frac{n}{2K_6} \to \infty$ as $n \to \infty$, a contradiction.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}